\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=27mm,right=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{palatino}
\input{glyphtounicode}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{needspace,setspace,enumitem,booktabs,tabularx,array}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Wilson rigidity and Fano fourfolds with minimal middle cohomology},
  pdfauthor={Nuno Filipe Cardoso},
  pdfsubject={Projective space recognition, minimal rational curves and Fano fourfolds},
  pdfkeywords={Fano fourfold, Wilson question, anticanonical conic, middle cohomology, cohomology ring}
}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {-3.25ex\@plus -1ex\@minus -.2ex}%
  {-\fontdimen2\font}%
  {\normalfont\normalsize\bfseries}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\introprooftarget}{}
\newcommand{\linkintroto}[1]{\def\introprooftarget{proof:#1}}
\newtheoremstyle{introstatement}{\topsep}{\topsep}{\itshape}{}%
  {\bfseries}{.}{.5em}%
  {\thmname{#1}\thmnumber{ \hyperlink{\introprooftarget}{#2}}\thmnote{ \textnormal{(#3)}}}
\theoremstyle{introstatement}
\newtheorem{introtheorem}{Theorem}[section]

\makeatletter
\newenvironment{mainproof}[2]
  {\begin{proof}[\normalfont\itshape\Hy@raisedlink{\hypertarget{proof:#2}{}}Proof of #1~\ref{#2}]}
  {\end{proof}}
\makeatother
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\ch}{ch}

\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Sym}{Sym}

\newcommand{\Db}{D^{\mathrm b}}

\numberwithin{equation}{section}

\title{\shortstack[c]{Wilson rigidity and Fano fourfolds\\with minimal middle cohomology}}
\author{Nuno Filipe Cardoso}
\date{}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
\looseness=-1
We prove that a connected compact K\"ahler fourfold with \(b_4=1\)
and \(\kappa<4\) is projective space, answering Wilson's question
in dimension four from the middle Betti number alone. The proof
excludes the index-one Fano candidate of anticanonical volume
\(225\). On a general rational curve of anticanonical degree two, the
discriminant of the evaluation map has degree at most three by
incidence and ramification estimates. The discriminant is a
nonzero effective divisor of even class, which forces degree at
least four. Independently, in any Kodaira dimension, a connected
compact K\"ahler fourfold with \(b_4=1\) embedded in \(\PP^8\) is
\(\PP^4\) with hyperplane bundle \(\OO(1)\) or \(\OO(2)\).
We classify the \(36\) deformation families of smooth Fano
fourfolds with \(b_4=b_2\). In Picard number at least two this
is equivalent to \(h^{2,2}=\rho\). The integral fourth intersection
form and \(b_3\) determine the family. The classification gives
criteria for rationality, full exceptional collections and
generic semisimplicity of big even quantum cohomology.
\end{abstract}

\pagestyle{plain}
\setcounter{tocdepth}{1}
\begingroup
\normalsize
\setstretch{1.035}
\setlength{\parskip}{0pt}
\hypersetup{linktoc=page}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.5em}}
\makeatother
\tableofcontents
\endgroup

\Needspace{10\baselineskip}
\section{Introduction}\label{sec:introduction}

\subsection{Wilson's question and the middle Betti number}

How much cohomology is needed to recognize complex projective space?
In 1986 Wilson asked whether a smooth complex projective variety \(X\)
of even dimension \(n\) must be isomorphic to \(\PP^n\) if it has the
same rational Betti numbers as \(\PP^n\) and is outside the
general-type case, that is, \(\kappa(X)<n\)~\cite[p.~16]{Wilson}.
Here \(b_j(X)=\dim_\Q H^j(X,\Q)\). The required pattern is one in
every even degree from \(0\) to \(2n\) and zero in odd degrees. Smooth odd-dimensional quadrics of dimension at least
three have these same Betti numbers and are Fano
\cite[p.~15]{Wilson}. These examples account for the
even-dimensional restriction in Wilson's question. The restriction on Kodaira dimension also
matters. Prasad and Yeung constructed compact complex ball quotients
with the Betti numbers of \(\PP^4\) and ample canonical
bundle~\cite[\S5]{PY}.

Recognition from the integral cohomology ring uses more information.
Fujita proved in dimension four that a Fano manifold with
the integral cohomology ring of \(\PP^4\) is projective
space~\cite[Theorem~1]{Fujita}. Libgober and Wood proved that a
compact K\"ahler fourfold homotopy equivalent to \(\PP^4\) is
biholomorphic to it~\cite[Theorem~1]{LibgoberWood}. In the
integral-ring setting, a generator of \(H^2(X,\Z)\) must have
square generating \(H^4(X,\Z)\). The Betti numbers alone leave
the divisibility of that square undetermined.

\Needspace{7\baselineskip}
\linkintroto{thm:rigidity}
\begin{introtheorem}[Wilson rigidity]\label{thm:rigidity}
Let \(X\) be a connected compact K\"ahler fourfold. If \(b_4(X)=1\)
and \(\kappa(X)<4\), then \(X\simeq\PP^4\).
\end{introtheorem}

In particular, for a smooth Fano fourfold,
\[
                 b_4(X)=1\quad\Longleftrightarrow\quad X\simeq\PP^4.
\]
The hypothesis \(b_4=1\) already gives projectivity, all the even
Betti numbers of \(\PP^4\), and \(b_1=b_7=0\)
(Lemma~\ref{lem:rank-one-middle-lattice}). Wilson's original
Betti-number hypothesis also required \(b_3=b_5=0\).

\subsection{The volume-\texorpdfstring{\(225\)}{225} case}

\paragraph{Wilson's reduction.}
Wilson proved that a fourfold under his hypotheses is Fano and
that any counterexample has Picard number one and index one.
The latter means that \(H=-K_X\) generates \(\Pic(X)\). Writing
\(h=c_1(H)\), he obtained \(h^2=15u\) and \(c_2(X)=10u\)
modulo torsion, where \(u\) generates the middle lattice and
\(\int_X u^2=1\). In particular the anticanonical volume
\(\int_X h^4\) is \(225\). He also proved that such a fourfold
has at most six independent holomorphic vector fields and would
be rational if it had a nonzero one~\cite[pp.~16--21]{Wilson}.
Galkin, Katzarkov, Mellit and Shinder ruled out a full exceptional
collection on a fourfold with Wilson's invariants
\cite[\S2]{GKMS}. In the index-one case, Yang
\cite[Lemma~2.2]{Yang} restricts the fourth self-intersection
\(d\) of the ample generator to \(2,4,5\), citing
\cite[Theorem~9.1.6(v)]{IskovskikhProkhorov}. The argument
does not explain why this restriction holds for a Fano fourfold.
The numerical conditions above still allow \(d=225\).
We exclude this case by studying conics on the fourfold.

\Needspace{11\baselineskip}
\paragraph{Reduction from \(b_4=1\).}
With the weaker hypothesis, the individual numbers
\(\int_X c_1c_3\) and \(\int_X c_4\) depend on \(b_3(X)\).
The combination of Riemann--Roch and the signature formula
in Section~\ref{sec:numerical} eliminates their difference,
so we can constrain \(c_1^2\) and \(c_2\) without knowing
\(b_3(X)\). Chern class inequalities and integrality then give
the numerical alternatives. Exactly one of \(K_X\) and \(-K_X\)
is ample, and modulo torsion we have
\[
   (c_1^2,c_2)=(15u,10u)\quad\text{or}\quad(25u,10u).
\]
If \(\kappa(X)<4\), then \(-K_X\) is ample. Its volume is \(225\)
or \(625\), since \(\int_Xu^2=1\). Hwang proved that \(625\)
is the sharp upper bound for Picard-number-one Fano fourfolds,
with equality only for \(\PP^4\)~\cite[Theorem~1]{Hwang2003}.
This leaves the same
candidate as in Wilson's reduction, with \(b_3\) still unspecified.

\paragraph{Conics through a general point.}
On the volume-\(225\) candidate, \(h^2=15u\) makes the
\(H^2\)-degree of every surface a multiple of \(15\).
Section~\ref{sec:least-degree} uses this divisibility on the
tangent images of a covering family of least anticanonical degree.
Vanishing of anticanonical sections excludes degrees three and
four, and the integral tangent polarization excludes degree five.
The remaining degree is two, and Section~\ref{sec:embedded-conics}
shows that a general member is free and embedded. We call these
curves conics.

\paragraph{The marked cover.}
Evaluation sends a conic with a marked point to that point.
The map is generically finite of degree \(d_{\mathrm{ev}}\),
the number of conics through a general point. Let \(T\to X\)
be the finite part of its Stein factorization. The determinant
of its trace pairing defines the discriminant divisor
\(\Delta_{\mathrm{ev}}\), with multiplicities. Over a general conic \(C\) of the
chosen family, the cover has a distinguished component given
by varying the mark on \(C\). The remaining components record
the other conics meeting \(C\), together with their marks.
Lemma~\ref{lem:evaluation-degree} shows that evaluation has
at least three sheets on the volume-\(225\) candidate.
One sheet would give a foliation, which the Bott obstruction
(Lemma~\ref{lem:foliation-Picard-one}) excludes. With two
sheets the residual cover over \(C\)
would have degree one and hence be unramified, although the
nonzero discriminant meets \(C\).

\paragraph{The two degree bounds.}
Push forward the surfaces of the residual universal families
to an effective cycle \(\Sigma\). The degree \(Q=H^2\cdot\Sigma\) weights each swept surface by
the number of marks on its general ruling conic. Section~\ref{sec:conic-incidence} obtains two
independent anticanonical sections vanishing to order four
along \(C\). Their vanishing along the neighbouring conics
forces their divisors to intersect along the swept surfaces
with degree at least \(4Q\). The total degree is \(225\), so
\(Q=15r\) with \(1\leq r\leq3\).

\paragraph{The conic ramification estimate.}
For a smooth Fano variety of dimension at least two with a covering
family of free embedded anticanonical conics,
Proposition~\ref{prop:conic-ramification} gives
\[
 \Delta_{\mathrm{ev}}\cdot C
      \leq-\ch_2(X)\cdot\Sigma-\tfrac32\delta_{\mathrm{res}},
 \qquad Q+\delta_{\mathrm{res}}\equiv0\pmod4 .
\]
Here \(\delta_{\mathrm{res}}\) sums the orders of the nodal smoothing
parameters in the residual families over a general \(C\).
When \(H\) generates \(\Pic(X)\) and \(d_{\mathrm{ev}}>1\),
the discriminant is a nonzero effective divisor of even class.
Since \(H\cdot C=2\), its degree along \(C\) is at least four.

On the volume-\(225\) candidate, \(Q=15r\) with \(1\leq r\leq3\).
The congruence gives \(\delta_{\mathrm{res}}\equiv r\pmod4\)
and \(\delta_{\mathrm{res}}\geq r\). Using \(\ch_2(X)=-h^2/6\)
yields the contradiction
\[
  4\ \leq\ \Delta_{\mathrm{ev}}\cdot C
    \ \leq\ \frac{Q}{6}-\frac{3}{2}\delta_{\mathrm{res}}
    \ \leq\ r\ \leq\ 3 .
\]
Section~\ref{sec:proof-rigidity} combines the bounds on the
same test conic \(C\).

\Needspace{16\baselineskip}
\subsection{Recognition by an embedding in \texorpdfstring{\(\PP^8\)}{projective eight-space}}

A very ample embedding followed by general linear projection
when needed puts any smooth projective fourfold in \(\PP^9\).
For fourfolds with \(b_4=1\), we can determine exactly when
the ambient dimension drops to eight. In \(\PP^8\), the codimension
is four, so the top Chern number of the normal bundle is the
self-intersection of the fourfold. Yang studied this question for simply
connected fourfolds with all the rational Betti numbers of
\(\PP^4\), using self-intersection of the normal
bundle~\cite[Theorem~1.1 and \S1.4]{Yang}.

\Needspace{10\baselineskip}
\linkintroto{thm:embedding}
\begin{introtheorem}[Recognition in projective eight-space]\label{thm:embedding}
Let \(X\) be a connected compact K\"ahler fourfold with \(b_4(X)=1\),
and let \(i\colon X\hookrightarrow\PP^8\) be a holomorphic
embedding. Then \(X\simeq\PP^4\) and the hyperplane bundle is
either \(\OO_{\PP^4}(1)\) or \(\OO_{\PP^4}(2)\).
In the first case the image is a linear subspace. In the second
case \(i\) is a projection of the quadratic Veronese embedding
from a \(5\)-plane disjoint from its secant variety.
Both cases occur. Every other connected compact K\"ahler
fourfold with \(b_4=1\) has minimum projective embedding
dimension nine.
\end{introtheorem}

The proof in Section~\ref{sec:embedding} starts from the
numerical alternatives of Section~\ref{sec:numerical} and
treats both ample signs of the canonical class. This proof is
independent of Theorem~\ref{thm:rigidity}. Under the
full Betti-number hypothesis, Yeung had identified \(225\)
and \(625\) as the possibilities for \(c_1^4\) and proved
ball uniformization when \(K_X\) is ample and \(K_X^4=625\)
\cite[Theorem~1.2]{Yeung2010}. Proposition~\ref{prop:numerical-alternatives}
gives the same conclusions under \(b_4=1\).
For an embedding in \(\PP^8\), the top Chern number of the
normal bundle equals the square of the embedding degree.
Positivity of that bundle first bounds the hyperplane class
at volume \(225\), then the self-intersection formula excludes
both signs. Hirzebruch proportionality gives the obstruction
for ball quotients. Finally the secant varieties of the Veronese
embeddings determine the two possible hyperplane bundles on
\(\PP^4\).

If a fourfold with \(b_4=1\) is the smooth zero locus of
a regular section of an ample bundle of rank \(r\geq1\)
on a smooth projective variety, either \(\kappa(X)<4\) or an
embedding of \(X\) in \(\PP^8\) also determines the ambient pair. Corollary~\ref{cor:linear-zero-locus}
identifies the zero locus as a linear \(\PP^4\) in
\(\PP^{4+r}\), cut out by a section of \(\OO(1)^{\oplus r}\).

\subsection{The equality \texorpdfstring{\(b_4=b_2\)}{b4 = b2}}

For a smooth Fano fourfold, \(b_2(X)=\rho(X)\), the Picard number.
Multiplication by an ample class injects \(H^2(X,\Q)\) into
\(H^4(X,\Q)\), so \(b_4(X)\geq b_2(X)\). The equality case
extends the rank-one problem and already includes many familiar
varieties. For example, on \(\PP^1\times B\) with \(B\) a smooth
Picard-number-one Fano threefold, both Betti numbers equal two.

\Needspace{7\baselineskip}
\linkintroto{thm:census}
\begin{introtheorem}[The geometric census]\label{thm:census}
The smooth complex Fano fourfolds \(X\) with \(b_4(X)=b_2(X)\)
form exactly \(36\) deformation families. Their Picard numbers
are \(1,2,3\), with respectively \(1,32,3\) families.
Table~\ref{tab:intro-census} lists the models, and
Appendix~\ref{app:models} describes them.
\end{introtheorem}

In the table, \(B\) is a smooth Fano threefold of Picard number one,
\(H\) is the ample generator of \(\Pic(B)\), and \(i(B)\) is the Fano
index of \(B\), so that \(-K_B=i(B)H\). We write
\(Q^3\) for the smooth quadric threefold, \(V_d\) for an index-two
Fano threefold of degree \(d\), and \(F_g\) for a prime Fano
threefold of genus \(g\). Appendix~\ref{app:models} gives the bundle
descriptions and their deformation families.

\begin{table}[!htbp]
\centering
\begin{tabularx}{\linewidth}{@{}rXr@{}}
\toprule
\(\rho\) & Model & Families\\
\midrule
\(1\) & \(\PP^4\) & \(1\)\\
\(2\) & \(\PP_B(\OO_B\oplus\OO_B(aH))\), \(0\leq a<i(B)\) & \(27\)\\
\(2\) & Blowup of \(\PP^4\) along a plane & \(1\)\\
\(2\) & Blowup of \(\PP^4\) along a projected Veronese surface,
        also a bundle over \(V_5\) & \(1\)\\
\(2\) & Complete symplectic flag variety, with bundle projections
        to \(\PP^3\) and \(Q^3\) & \(1\)\\
\(2\) & Null-correlation pullback over \(Q^3\), using a double
        cover \(Q^3\to\PP^3\) & \(1\)\\
\(2\) & Spinor-bundle projectivization over \(V_4\) & \(1\)\\
\(3\) & Blowup of a plane in the quotient section onto \(\OO(a)\)
        of \(\PP_{\PP^3}(\OO\oplus\OO(a))\), \(a=0,2,3\) & \(3\)\\
\bottomrule
\end{tabularx}
\caption{Smooth Fano fourfolds with \(b_4=b_2\).}
\label{tab:intro-census}
\end{table}

Theorem~\ref{thm:rigidity} gives \(\PP^4\) in Picard number
one. The census in higher Picard number is independent of
that theorem. In higher Picard number the key geometric input is the
Hodge equality \(h^{2,2}(X)=\rho(X)\), which follows from
\(b_4=b_2\). The real \((2,2)\)-space then has intersection
signature \((1,\rho(X)-1)\). For example, the pullback of an
ample class on a surface base would have a nonzero isotropic
square perpendicular to a positive class, which the signature
forbids. Section~\ref{sec:census} uses this constraint to
analyze the contractions. The constructions in
Table~\ref{tab:intro-census} have antecedents in the work
of Mu\~noz, Occhetta and Sol\'a Conde and of Secci
\cite{MOC,Secci}. The contraction analysis proves exhaustion.
The integral invariants in Section~\ref{sec:rings} separate
the deformation families.

For a smooth Fano fourfold with Picard number at least two,
Theorem~\ref{thm:hodge} shows that \(h^{2,2}=\rho\) is
equivalent to \(b_4=b_2\). It follows that
\(h^{2,2}\geq\rho+1\) when \(\rho\geq4\), and equality is
attained at each Picard number from \(4\) to \(10\).

For two smooth Fano fourfolds with \(b_4=b_2\), the
integral quartic form \(D\mapsto\int_XD^4\), up to integral
basis change and sign, together with \(b_3\) determines whether
they belong to the same Fano deformation family.
Theorem~\ref{thm:ring} proves that this criterion is also
equivalent to diffeomorphism, homeomorphism, homotopy equivalence,
and isomorphism of the integral cohomology rings.

For Fano fourfolds with \(b_4=b_2\), rationality is equivalent
to \(b_3\in\{0,4,6,14\}\). The criterion holds for every smooth
member of the \(24\) rational and \(12\) irrational families
(Corollary~\ref{cor:rationality}). For a rank-two projectivization
over a threefold \(B\), rationality reduces to that of
\(B\times\PP^1\). The pointwise assertion for eight of the irrational
families uses Rudd's first-stabilization theorem
\cite[Theorem~1.2]{Rudd}. Remark~\ref{rem:irrationality-sources}
gives the corresponding very general assertion independently.
For Fano fourfolds with \(h^{2,2}=\rho\), admitting a full exceptional
collection and having generically semisimple big even quantum
cohomology are each equivalent to \(b_4=b_2\) and \(b_3=0\).
These conditions pick out precisely \(18\) families
(Corollary~\ref{cor:dubrovin}). In particular, the equivalence
between a full exceptional collection and generic semisimplicity
in Dubrovin's conjecture holds on this class.

Two numerical possibilities are left by these arguments.
With \(b_4=1\) and \(K_X\) ample, the numerical reduction allows
\(K_X^4=225\). For a Fano fourfold with \(h^{2,2}=\rho=1\),
the Hodge argument leaves the possibility \(h^{3,1}>0\).

Section~\ref{sec:numerical} gives the numerical alternatives
used in the two recognition theorems. Sections~\ref{sec:least-degree}--\ref{sec:proof-rigidity}
prove Wilson rigidity. The construction of residual conics and
the ramification estimate apply in any dimension at least two
under the covering-conic hypotheses stated there.
Section~\ref{sec:embedding} proves embedding recognition.
Section~\ref{sec:census} classifies the contractions, and
Section~\ref{sec:hodge} treats the Hodge equality.
Section~\ref{sec:rings} separates the models by their integral
invariants and completes the census. Section~\ref{sec:applications}
uses it to study rationality and quantum cohomology. The appendices
give the models and integral ring calculations.

\subsection{Conventions}

Varieties are over \(\C\), and \(b_j(X)=\dim_\Q H^j(X,\Q)\).
We write \(c_i(X)=c_i(T_X)\) and \(\ch_j(X)=\ch_j(T_X)\).
Top-degree products denote their integrals.
A contraction is a projective surjection with connected fibres onto a
normal projective variety. It is elementary if its relative Picard
number is one. The bundle \(\PP_B(E)\) parametrizes one-dimensional
quotients, with tautological quotient \(\OO_{\PP_B(E)}(1)\).
For a vector space \(V\), \(\PP(V)\) parametrizes lines.
The signature of the full middle cup-product form is
\(\sigma(X)\). In the volume-\(225\) Fano argument \(H=-K_X\)
and \(h=c_1(H)\). In the embedding argument \(h\) is the
hyperplane class. The census specifies the polarizations
of bases and blowdown targets locally.
Fano deformation equivalence means equivalence through a chain of
smooth projective families of Fano varieties over connected bases.

\section{The middle lattice and the canonical class}
\label{sec:numerical}

The condition \(b_4=1\) gives an integral restriction as well as a
rational one. The square of any ample class is an integral multiple
of a class of square one. Its fourth power is therefore a perfect
square. We use this restriction to determine the possible squares
of the canonical class while leaving \(b_3\) unspecified.

\subsection{Projectivity and the rank-one lattice}

\begin{lemma}[Rank-one middle lattice]\label{lem:rank-one-middle-lattice}
Let \(X\) be a connected compact K\"ahler manifold of complex
dimension \(2m\geq2\), with \(b_{2m}(X)=1\). Then \(X\) is projective,
with Picard number one and \(b_1(X)=0\). For any ample line bundle
\(H\), its class \(h=c_1(H)\) generates the even rational cohomology
algebra. Choose the generator \(u\) of \(H^{2m}(X,\Z)\) modulo
torsion so that \(h^m=au\) with \(a\) a positive integer. Then
\[
 \int_X u^2=1,\qquad \int_X h^{2m}=a^2 .
\]
\end{lemma}

\begin{proof}
For a K\"ahler class \(\omega\), hard Lefschetz gives an injection
\[
 H^{2j}(X,\R)\ \xrightarrow{\ \omega^{m-j}\ }\ H^{2m}(X,\R)
 \qquad (0\leq j\leq m).
\]
Thus the even groups through the middle have dimension one, with
generators \(\omega^j\). Duality gives the same description in the
remaining even degrees. In particular, \(H^2(X,\R)=\R\omega\).
The positive ray contains a rational class, so Kodaira's embedding
theorem makes \(X\) projective. It has Picard number one. The powers
of the class of any ample line bundle now generate the even
cohomology over \(\Q\).

A nonzero holomorphic one-form \(\alpha\) would give a square-zero
class \([\sqrt{-1}\alpha\wedge\bar\alpha]\) with positive pairing
against \(\omega^{2m-1}\). The class would therefore be a nonzero
multiple of \(\omega\), whose square is nonzero. Hodge decomposition
gives \(b_1(X)=0\).

By Poincar\'e duality, the middle pairing on the free integral
cohomology is unimodular. Its sign is positive because
\(\int_X h^{2m}>0\). In rank one its generator has square one, so
\(h^m=au\) gives \(\int_X h^{2m}=a^2\).
\end{proof}

\subsection{The numerical alternatives}

For a compact complex fourfold \(W\), let \(\sigma(W)\) be the
signature of its middle pairing and write \(c_j=c_j(T_W)\). Put
\[
 P(W)=\int_W(-c_1^4+4c_1^2c_2+3c_2^2),\qquad
 E(W)=\int_W(c_1c_3-c_4).
\]
The advantage of these combinations is that Riemann--Roch and the
signature theorem both involve \(E(W)\), so it can be eliminated
before either of its Chern numbers is known. The two formulas are
\begin{equation}\label{eq:numerical-todd-signature}
 P(W)+E(W)=720\chi(W,\OO_W),\qquad
 P(W)-14E(W)=45\sigma(W).
\end{equation}
The first identity is Hirzebruch--Riemann--Roch for \(\OO_W\).
The second follows by substituting \(p_1=c_1^2-2c_2\) and
\(p_2=c_2^2-2c_1c_3+2c_4\) into \(7p_2-p_1^2\).
Eliminating \(E(W)\) gives the Todd--signature identity
\begin{equation}\label{eq:todd-signature}
 P(W)=672\chi(W,\OO_W)+3\sigma(W).
\end{equation}

\Needspace{10\baselineskip}
\begin{proposition}[Numerical alternatives]\label{prop:numerical-alternatives}
Let \(X\) be a connected compact K\"ahler fourfold with \(b_4(X)=1\).
Then \(X\) is projective, \(b_2(X)=1\), and \(b_1(X)=0\).
Let \(u\) generate the free part of \(H^4(X,\Z)\), chosen so
that a K\"ahler square is a positive multiple of \(u\). Write
\(c_1^2=du\) and \(c_2=qu\) modulo torsion. Then
\[
 \int_X u^2=1,\qquad \chi(X,\OO_X)=1,\qquad
 (d,q)\in\{(15,10),(25,10)\},
\]
and \(\int_X c_1c_3=50-2b_3(X)\), \(\int_X c_4=5-2b_3(X)\).
Exactly one of \(K_X\) and \(-K_X\) is ample. For \(d=25\),
the ample anticanonical case gives \(X\simeq\PP^4\) and the ample
canonical case gives a compact ball quotient. For \(d=15\),
the first Chern class of the ample one of \(K_X\) and \(-K_X\)
is primitive in \(H^2(X,\Z)\) modulo torsion.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:rank-one-middle-lattice} gives projectivity,
\(b_2=1\), \(b_1=0\) and a positive middle lattice of square one.
The powers of an ample class span the even cohomology, so
\(h^{2,0}=h^{4,0}=0\) and
\(\chi(X,\OO_X)=1-h^{3,0}(X)\leq1\). Set \(b=b_3(X)\).
The topological Euler characteristic is \(5-2b\) by duality,
hence \(\int_X c_4=5-2b\). Hodge symmetry makes \(b\) even.

\smallskip
\noindent\emph{The sign of the canonical class.}
Here \(P(X)=-d^2+4dq+3q^2\) and \(\sigma(X)=1\).
If \(c_1=0\) in real cohomology, the signature equation in
\eqref{eq:numerical-todd-signature} gives
\[
 3q^2+14(5-2b)=45.
\]
Since \(b\) is even, reduction modulo eight gives
\(3q^2\equiv7\pmod 8\), which is impossible. The nonzero class
\(c_1\) lies on the line spanned by the ample class. Its sign
determines which of \(-K_X\) and \(K_X\) is ample. Moreover
\(c_1^2\) is a positive multiple of \(u\), so \(d\geq1\).

\smallskip
\noindent\emph{Bounds in the two ample cases.}
If \(-K_X\) is ample, Kodaira vanishing gives \(\chi(X,\OO_X)=1\).
Since \(X\) is a Fano fourfold with \(b_2=1\), its tangent bundle
is slope-stable by Peternell--Wi\'sniewski
\cite[Corollary~2.10]{PeternellWisniewski}. The Bogomolov discriminant
\(8c_2-3c_1^2\) has nonnegative intersection against an ample
square, so \(8q\geq3d\). The expression \(-d^2+4dq+3q^2\)
is increasing in \(q\geq0\). Thus \eqref{eq:todd-signature} gives
\[
 675=-d^2+4dq+3q^2\geq\frac{59}{64}d^2,
\]
and \(d\leq27\).

If \(K_X\) is ample, Miyaoka--Yau gives \(q\geq2d/5\)
\cite[Theorem~1.1]{GrebKebekusPeternellTaji2019}. Substitution gives
\[
 672\chi(X,\OO_X)+3=-d^2+4dq+3q^2
       \ \geq\ \frac{27}{25}d^2 .
\]
If \(\chi(X,\OO_X)\leq0\), the left-hand side is at most three,
forcing \(d=1\). Then \(q\geq1\) by integrality and
\(P(X)=-1+4q+3q^2\geq6\), a contradiction. Consequently
\(\chi(X,\OO_X)=1\), and the same bound now gives \(d\leq25\).

\smallskip
\noindent\emph{The integral possibilities.}
In both cases \eqref{eq:todd-signature} can be written
\[
 (2d+3q)^2=7d^2+2025,\qquad 1\leq d\leq27,\qquad q\geq0.
\]
Modulo five the right-hand side is \(2d^2\). Since two is a
nonsquare modulo five, \(5\mid d\), and then \(5\mid q\).
Set \(d=5t\). After dividing the equation by \(25\), the right-hand side
\(7t^2+81\) takes the values \(88,109,144,193,256\) for \(1\leq t\leq5\).
Only \(144\) and \(256\) are squares. Substitution gives
\((d,q)=(15,10)\) or \((25,10)\).

When \(d=25\) and \(-K_X\) is ample, the anticanonical volume
is \(d^2=625\). The equality case of Hwang's theorem gives
\(X\simeq\PP^4\) \cite[Theorem~1, p.~225]{Hwang2003}. When \(d=25\)
and \(K_X\) is ample, \(q=2d/5\), so equality holds in
Miyaoka--Yau. Since \(X\) is smooth with \(K_X\) ample, the
equality case of Yau's theorem gives the complex ball as the
universal cover of \(X\) \cite{Yau1978}.
Equation~\eqref{eq:numerical-todd-signature} gives \(E(X)=45\),
hence \(\int_Xc_1c_3=50-2b\). Finally, if the first Chern class
of the ample one of \(K_X\) and \(-K_X\) is divisible by an
integer \(r>0\) modulo torsion, squaring in the middle lattice
shows \(r^2\mid d\). For \(d=15\) this forces \(r=1\).
\end{proof}

\subsection{The Fano candidate of volume \(225\)}\label{subsec:volume225-data}

For the recognition theorem with \(\kappa(X)<4\), the proposition
forces \(-K_X\) to be ample and settles the volume-\(625\) case.
The remaining possibility has anticanonical volume \(225\).
Its anticanonical bundle generates the Picard group, as follows
from primitivity and the Fano Picard group calculation.

\phantomsection\label{par:fano-picard}
\paragraph{The Fano Picard group.}
On a smooth Fano variety the exponential sequence and Kodaira
vanishing identify \(\Pic(X)\) with \(H^2(X,\Z)\). A torsion
line bundle of exact order \(r>1\) would give a connected finite
\'etale cover of degree \(r\). Both varieties would be Fano,
with holomorphic Euler characteristic one. Multiplicativity
under the cover would give \(1=r\). Thus the Picard group is
torsion-free \cite[p.~16]{Wilson}.

\smallskip
A \emph{volume-\(225\) candidate} means a connected smooth complex
Fano fourfold with \(b_4(X)=1\) and \((-K_X)^4=225\). For such
a candidate we use \(H=-K_X\) and \(h=c_1(H)\).

\begin{proposition}[Anticanonical volume \(225\)]
\label{prop:volume225-package}
Let \(X\) be a volume-\(225\) candidate. Then \(\Pic(X)=\Z H\)
and, modulo torsion, \(h^2=15u\) for the positive generator
\(u\) of the middle lattice of Proposition~\ref{prop:numerical-alternatives}.
In rational cohomology,
\[
 \ch_2(X)=-\frac{h^2}{6}.
\]
For every integer \(m\geq0\),
\[
 h^0(X,mH)=1+\frac{25}{8}m(m+1)(3m^2+3m+2).
\]
In particular \(h^0(X,H)=51\).
\end{proposition}

\begin{proof}
Since \(h^4=225\), the numerical alternatives
give \(d=15\). Primitivity then gives \(\Pic(X)=\Z H\).

The identities \(h^2=15u\) and \(c_2=10u\) give
\(\ch_2(X)=\tfrac12h^2-c_2=-h^2/6\). Riemann--Roch gives
\[
 \chi(X,mH)=1+\frac{225m^4+450m^3+375m^2+150m}{24}.
\]
For \(m\geq0\), Kodaira vanishing applies to
\(mH=K_X+(m+1)H\) and identifies this Euler characteristic with
\(h^0(X,mH)\).
\end{proof}

The identity \(h^2=15u\) gives
\begin{equation}\label{eq:surface-divisibility}
                   H^2\cdot Z\in15\Z_{>0}
   \qquad\text{for every integral surface \(Z\subset X\).}
\end{equation}
This divisibility will also constrain degrees on families of
rational curves by pullback and integration along their fibres.

\section{The least anticanonical degree}
\label{sec:least-degree}

Throughout this section, \(X\) is a volume-\(225\) candidate
as in Section~\ref{subsec:volume225-data}. Proposition~\ref{prop:volume225-package} gives
\[
 \Pic(X)=\Z H,\qquad h^0(X,H)=51,\qquad
 h^2=15u\ \text{modulo torsion},\qquad
 \ch_2(X)=-\frac{h^2}{6}.
\]
Our aim is to show that a covering family of least \(H\)-degree
has degree two. The lattice relation makes degrees on the
tangent image divisible. For degree three, this gives a bound
on the number of quartic equations of the tangent curve.
For degree four, it makes a plane section of the tangent surface
sweep too large a surface in \(X\).

\subsection{The pointed family and its polarization}
\label{subsec:pointed-minimal-setup}

Choose an irreducible component \(\mathcal K\) of the normalized
space of rational curves \(\operatorname{RatCurves}^{\mathrm n}(X)\)
whose universal family dominates \(X\)
\cite[Chapter~II, \S2]{KollarRationalCurves}.
Such components exist because \(X\) is Fano. Choose \(\mathcal K\)
of least \(H\)-degree \(k\) among covering components.
For a general \(x\in X\), denote the family of members with a
mark over \(x\) by \(\mathcal K_x\). Working with marks
distinguishes the branches when a curve has more than one point
of its normalization over \(x\).

A reducible limit of degree \(k\) over \(x\) would give a
positive-degree component of smaller degree through \(x\).
This also holds when the mark lies on a contracted component,
by following the tree to an adjacent positive-degree component
with image containing \(x\). A multiple cover would likewise
give an image of smaller degree. The images of noncovering
families of smaller degree can be avoided by choosing \(x\)
general, since the spaces of stable maps of bounded degree have
finitely many components. Either kind of limit would therefore
contradict the minimal choice of \(k\). Thus \(\mathcal K\) is
locally unsplit, meaning that \(\mathcal K_x\) is proper for a
general \(x\).

For a component \(S\) of \(\mathcal K_x\), write \(\pi:U\to S\)
for its universal \(\PP^1\)-bundle, \(f:U\to X\) for evaluation,
and \(\sigma:S\to U\) for the section mapping to \(x\). The
space \(S\) is smooth and projective of dimension \(k-2\)
\cite[\S2]{AraujoCastravet}. Kebekus's theorems give immersion
at the mark and finiteness of the tangent morphism
\(\tau_x:S\to\PP(T_xX)\)
\cite[Theorems~3.3--3.4]{Kebekus}.
Hwang--Mok give its birationality onto the image \(\Gamma\)
\cite[Theorem~1 and Corollary~1]{HwangMokTangent}.
The union of these tangent images is the variety of minimal
rational tangents (VMRT) of \(\mathcal K\) at \(x\). Here \(\PP(T_xX)\)
parametrizes lines in \(T_xX\).
In particular \(0\leq\dim S=k-2\leq3\), so \(2\leq k\leq5\).

The section of the universal curve, together with the fact
that it maps to a point, gives a convenient integral formula
for the pullback of a line bundle.

\begin{lemma}[Pointed-family polarization]
\label{lem:pointed-family-polarization}
Let \(p:V\to B\) be a \(\PP^1\)-bundle over a smooth connected base
with a section \(s\), and let \(g:V\to Y\) be a morphism that maps
\(s(B)\) to a point. For a line bundle \(L\) on \(Y\) put
\(\ell=c_1(L)\) and let \(d\) be the degree of \(g^*L\) on a fibre.
Set \(a=c_1(s^*\Omega^1_{V/B})\) and \(z=[s(B)]+p^*a\).
Then in integral cohomology
\[
 g^*\ell=dz,\qquad p_*g^*(\ell^j)=d^j a^{j-1}\quad (j\geq1).
\]
\end{lemma}

\begin{proof}
The normal line of the section is dual to \(s^*\Omega^1_{V/B}\).
Thus \(z\) restricts to zero on the section and has fibre degree one.
By the projective bundle formula, every class in \(H^2(V,\Z)\)
is a sum of a multiple of \(z\) and a pullback from \(B\).
The fibre degree of \(g^*\ell\) is \(d\), and its restriction to
the section is zero because \(g\circ s\) is constant.
Hence \(g^*\ell=dz\). Self-intersection of the section gives
\([s(B)]^2=-[s(B)]p^*a\), so \(z^2=zp^*a\). The pushforward
identity follows from \(p_*z=1\).
\end{proof}

Let \(A_x=\tau_x^*\OO_{\PP(T_xX)}(1)\), and use the same symbol
for its cohomology class. Since the differential at the mark
identifies \(\sigma^*T_{U/S}\) with the tangent line selected by
\(\tau_x\), the class \(c_1(\sigma^*\Omega^1_{U/S})\) is \(A_x\)
\cite[\S2.2]{AraujoCastravet}. Lemma~\ref{lem:pointed-family-polarization}
with \(L=H\) now gives the first identity below. Applying it to
\(h^2=15u\) gives the second, where \(u\) is lifted integrally.
\begin{equation}\label{eq:minimal-push}
 \pi_*f^*(h^j)=k^j A_x^{j-1}\quad (j\geq1),\qquad
 k^2 A_x=15\pi_*f^*u\quad\text{modulo torsion}.
\end{equation}
We will use the first identity to compute degrees swept out
by the curves and the second to constrain \(A_x\).
The first Chern class formula for polarized minimal families
\cite[Proposition~1.1]{AraujoCastravet}, with \(\dim S=k-2\)
and \(\ch_2(X)=-h^2/6\), gives
\begin{equation}\label{eq:minimal-chern}
 c_1(T_S)=\pi_*f^*\ch_2(X)+\frac{k-2}{2}A_x
  =\left(-\frac{k^2}{6}+\frac{k-2}{2}\right)A_x .
\end{equation}

\subsection{Jets and intersection degrees}

We use cubic and quartic for curves of \(H\)-degree three and four,
respectively. A section of \(H\) whose vanishing order at a mark
exceeds the \(H\)-degree of the curve must vanish on the curve.
At a fixed \(x\), put \(V_j(x)=H^0(X,H\otimes\mathfrak m_x^j)\).
Jets through order three have dimension \(1+4+10+20=35\)
on a smooth fourfold. Since \(h^0(X,H)=51\), we have
\(\dim V_4(x)\geq16\). A trivialization of \(H|_x\)
identifies the degree-\(j\) term of a section in \(V_j(x)\)
with a homogeneous form on \(T_xX\).

The degree of every integral surface is a positive multiple
of \(15\) by \eqref{eq:surface-divisibility}.
Since \(\Pic(X)=\Z H\) and \(H\) is ample, every
nonzero effective divisor has class a positive multiple of \(H\).
Thus two independent sections of \(H\) have distinct prime,
reduced zero divisors. Their intersection has \(H^2\)-degree
\(225\). Any surface contained in both divisors contributes
its degree multiplied by the local intersection multiplicity.

\subsection{Cubic curves}

\begin{lemma}\label{lem:exclude-minimal-cubic}
On a volume-\(225\) candidate, a covering
family of least anticanonical degree cannot have degree three.
\end{lemma}

\begin{proof}
Suppose \(k=3\), and let \(x\) be general. Write \(B_i\) for the
curve components of the marked family \(\mathcal K_x\) and
\(\Gamma_i=\tau_x(B_i)\) for their tangent images. Let
\(\mathcal C_x=\bigcup_i\Gamma_i\) be the reduced tangent curve.
For the polarization \(A_i\) on \(B_i\),
\eqref{eq:minimal-chern} gives \(K_{B_i}\equiv A_i\).
The tangent morphism is birational on \(B_i\), so
\[
 D_i=\deg\Gamma_i=\deg A_i=2g(B_i)-2>0.
\]
By \eqref{eq:minimal-push}, \(15\mid9D_i\). Since \(D_i\) is
even, it is a positive multiple of ten.

\subsubsection[The swept surface and fifth-order vanishing]
 {The swept surface and fifth-order vanishing.}
Fix \(B_i\) and denote its universal bundle and evaluation by
\(\pi_i:U_i\to B_i\) and \(f_i:U_i\to X\).
The image of \(f_i\) is an integral surface \(\Sigma\).
We first show that \(f_i\) is birational onto it, since the
degree computed on \(U_i\) must be the degree of the surface
itself.

The general unmarked cubic is free, and its unmarked family
has dimension \(4+3-3=4\). A birational parametrization has
only finitely many marks whose image is also the image of
another point of its normalization. The locus of such marks
has dimension at most four in the total marked family.
Over a general \(x\) its fibre therefore has dimension at
most zero. In particular the general point of \(B_i\) represents
a cubic with a unique mark over \(x\).

On a resolution \(\widetilde\Sigma\to\Sigma\), denote by \(L\)
the pullback of \(H|_\Sigma\) and by \(F\) the numerical class
of a general strict transform of a cubic in the family.
The strict transforms form a flat family after shrinking
\(B_i\), by taking the closure of the lifted family and
restricting to its flat locus. All transforms over this
open subset have the same numerical class. Since \(L^2\geq15\)
and \(L\cdot F=3\), the Hodge index inequality gives
\[
 0\leq F^2\leq\frac{(L\cdot F)^2}{L^2}\leq\frac{9}{15}<1.
\]
Here the first inequality comes from intersecting two distinct
members. Hence \(F^2=0\). Any two distinct transforms over the
open subset are disjoint, since a meeting would have positive
local intersection multiplicity. Exactly one cubic in this
open family passes through a general point of \(\Sigma\).
Combined with uniqueness
of the mark and birationality of each normalization, this
gives the required birationality of \(f_i\). Applying
\eqref{eq:minimal-push} to \(B_i\) gives
\[
 H^2\cdot\Sigma=\int_{U_i} f_i^*h^2=9D_i\geq90.
\]

Take a section in \(V_5(x)\). It vanishes on a general cubic
\(g:\PP^1\to X\) of this ruling by degree. Its differential
along that zero locus is consequently a section of
\(g^*(H\otimes\Omega_X^1)\). Freeness of \(g\) gives degree at
most three for every summand of this bundle. Since the
differential vanishes to order at least four at the mark,
it vanishes along the cubic. Thus the section vanishes to
order at least two along the general point of \(\Sigma\).

If there were two independent sections in \(V_5(x)\), their
local equations at the generic point of \(\Sigma\) would
belong to \(\mathfrak m^2\) in the two-dimensional regular
local ring \((R,\mathfrak m)\) there. Modulo \(\mathfrak m^3\),
each equation spans a space of dimension at most one over
the residue field. Since \(R/\mathfrak m^3\) has length six,
the intersection multiplicity is at least four. This
contributes at least \(4\cdot90>225\) to the intersection
degree. Thus
\begin{equation}\label{eq:cubic-jet-kernel}
 \dim V_5(x)\leq1.
\end{equation}

\subsubsection[Quartic equations of the tangent curve]
 {Quartic equations of the tangent curve.}
Every section in \(V_4(x)\) vanishes on the pointed cubics
by degree. Its fourth-order term therefore vanishes on their
tangent directions at \(x\). Taking this term gives an injection
\[
 V_4(x)/V_5(x)\ \hookrightarrow\
 H^0(\PP^3,\mathcal I_{\mathcal C_x}(4)).
\]
By \eqref{eq:cubic-jet-kernel}, the space on the left has
dimension at least \(15\). We show that the space on the
right has dimension at most ten.

The general member of \(\mathcal K\) is standard
with splitting \(\OO(2)\oplus\OO(1)\oplus\OO^{\oplus2}\)
by local unsplitness and minimality
\cite[\S2.1]{AraujoCastravet}. Thus the number of degree-one
summands is one. For a standard component with this splitting
on a Fano fourfold of Picard number one, Hwang's dichotomy
at a general point is that its tangent curve spans \(\PP^3\)
and has no line component, or is a union of at least three
lines \cite[Proposition~7, p.~230]{Hwang2003}.
Here every component \(\Gamma_i\) has degree at least ten,
so the curve spans \(\PP^3\).

If a component \(D\) is nonplanar, a general plane section
\(Z=D\cap(\ell=0)\) is a reduced set of at least ten points in
linear general position \cite[\S2]{HarrisInterpolation}.
For \(0\leq j\leq4\), choose any \(2j+1\) of these points.
To separate one of them from the others by a degree-\(j\) form,
pair the \(2j\) remaining points and take the product of the
lines through the pairs. Linear general position ensures
none of those lines contains the chosen point. Thus the
degree-\(j\) Hilbert function of \(Z\) is at least \(2j+1\).
Write \(h_D,h_Z\) for the Hilbert functions of the homogeneous
coordinate rings. Multiplication by \(\ell\) is injective
on the coordinate ring of the integral curve \(D\), and the
quotient maps onto the coordinate ring of the plane section.
It follows that
\[
 h_D(4)\geq\sum_{j=0}^4 h_Z(j)\geq\sum_{j=0}^4(2j+1)=25.
\]
There are \(35\) quartic forms on \(\PP^3\), so at most ten
vanish identically on \(D\).

If all components are planar, nondegeneracy gives two distinct
planes containing components. Since each such component has
degree greater than four, a quartic vanishing on it vanishes
on its whole plane. Quartic equations of \(\mathcal C_x\)
are therefore divisible by both plane equations, leaving a
space of dimension at most ten. In both cases the upper bound
contradicts the injection from a space of dimension at least
\(15\).
\end{proof}

\subsection{Quartic curves}

\begin{lemma}\label{lem:exclude-minimal-quartic}
On a volume-\(225\) candidate, a covering
family of least anticanonical degree cannot have degree four.
\end{lemma}

\begin{proof}
Suppose \(k=4\). At a general \(x\), fix a component \(S\)
of \(\mathcal K_x\) with universal bundle \(\pi:U\to S\),
evaluation \(f:U\to X\), and tangent polarization \(A_x\).
The divisibility in \eqref{eq:minimal-push} gives
\(A_x=15(\pi_*f^*u-A_x)\) modulo torsion. Since \(A_x\)
is ample, it follows that
\begin{equation}\label{eq:quartic-polarization}
 A_x^2\geq225,\qquad A_x\cdot C\geq15
 \quad\text{for every integral curve } C\subset S.
\end{equation}
We will cut the tangent surface \(\Gamma=\tau_x(S)\) by
a plane so that two anticanonical sections vanish on the
corresponding quartics. To compute the degree of the swept
surface, we first control the degree of evaluation.

\subsubsection[Birationality of the swept divisor]
 {Birationality of the swept divisor.}
The projectivized tangent cone of \(f(U)\) at \(x\) contains
\(\Gamma\), a surface. Since \(\dim U=3\), the image is a
prime divisor \(D_x\sim dH\), \(d>0\). Let \(M\) be its
multiplicity at \(x\), and \(m\) the generic degree of
\(f:U\to D_x\). The tangent cone has degree \(M\), and
\(\deg\Gamma=A_x^2\) by birationality of the tangent morphism.
The projection formula and \(\pi_*f^*h^3=64A_x^2\) give
\begin{equation}\label{eq:quartic-sweep}
 M\geq A_x^2,\qquad 225md=64A_x^2.
\end{equation}

To bound \(M\), move the point \(x\) while following the
chosen component of the pointed family. By local unsplitness
and smoothness of the pointed families, marked evaluation
for the minimal family is smooth and proper over a dense
open subset of \(X\). The connected components of its
fibres are indexed by a finite \'etale scheme over this
open set, so after an \'etale base change the component
through our chosen \(S\) extends over nearby points \(y\).
Take the reduced image of the corresponding universal curves
in the product of \(X\) with this parameter base. It has
codimension one in the smooth product and so is a Cartier
divisor. Shrinking the base gives a flat family of prime
divisors \(D_y\sim dH\), with \(d\) constant by flatness.
We may choose \(x\) there and assume that
the multiplicity of \(D_y\) at \(y\) is the constant \(M\).

The divisor line bundle, twisted by the pullback of
\(\OO_X(-dH)\), is trivial on the \(X\)-fibres. By base change
it is pulled back from the parameter base. Trivializing this
line locally gives holomorphic lifts \(s_y\in H^0(X,dH)\)
of the equations of \(D_y\). In local coordinates and a local frame
of \(dH\), the first term of \(s_y(\zeta)\) is the homogeneous
polynomial \(P_{M,y}(\zeta-y)\) of degree \(M\).
To lower the order by one, differentiate the moving equation
with respect to \(y\) at \(y=x\), keeping \(\zeta\) fixed.
Differentiating the coefficients contributes
only in degrees at least \(M\), and the derivative of
\(\zeta-y\) contributes \(-\partial_v P_{M,x}(\zeta-x)\)
in degree \(M-1\) for a tangent vector \(v\in T_xX\).
The \'etale parameter space supplies all \(v\in T_xX\).
Since \(P_{M,x}\) is a nonzero form of positive degree in
characteristic zero, some such derivative is nonzero. This produces
a section of \(dH\) vanishing to order exactly \(M-1\) at \(x\).

If \(M-1>4d\), this derivative section vanishes on every
quartic through \(x\) in the family sweeping \(D_x\),
by the degree of \(dH\) on
its normalization. It then vanishes on \(D_x\). Since
\(D_x\sim dH\), it must be a scalar multiple of \(s_x\),
whose order at \(x\) is \(M\). Thus \(M\leq4d+1\).
For \(m\geq2\), \eqref{eq:quartic-sweep} gives
\(M\geq(450/64)d>4d+1\). Consequently \(m=1\).

\Needspace{5\baselineskip}
\subsubsection[A plane with two vanishing fourth-order terms]
 {A plane with two vanishing fourth-order terms.}
Choose a general \(s\in S\) whose ruling meets the open subset
over which \(f:U\to D_x\) is an isomorphism. The planes
\(P_\ell=(\ell=0)\subset\PP(T_xX)\) containing \(\tau_x(s)\)
are parametrized by a projective plane \(P\subset\PP(T_x^*X)\).
Over \(P\) let \(\mathcal Q=(T_x^*X\otimes\OO_P)/\OO_P(-1)\).
Its fibre at \([\ell]\) is the space of linear forms modulo
\(\ell\). For a \(16\)-dimensional subspace \(W\subset V_4(x)\),
restriction of the fourth-order terms to these planes gives
\[
 W\otimes\OO_P\longrightarrow\Sym^4\mathcal Q .
\]
The target has rank \(15\), the number of degree-four monomials
in three variables. At \([\ell]\) the kernel of restriction
of all quartic forms consists of the multiples of \(\ell\)
by cubics. This gives the presentation
\[
 0\longrightarrow \OO_P(-1)^{\oplus20}
   \longrightarrow \OO_P^{\oplus35}
   \longrightarrow \Sym^4\mathcal Q\longrightarrow 0.
\]
Writing \(\lambda=c_1(\OO_P(1))\), it gives
\(c_1=20\lambda\) and \(c_2=210\lambda^2\).
If the map from \(W\otimes\OO_P\) were surjective everywhere,
its kernel would be a line bundle of first Chern class
\(-20\lambda\), giving instead \(c_2=400\lambda^2\).
Thus the rank drops at some \([\ell]\) and there are two
independent sections of \(W\) whose fourth-order terms
vanish on \(P_\ell\).

Since \(\deg\Gamma=A_x^2\geq225\), \(\Gamma\) is contained
in no plane. The pullback of \(P_\ell\) therefore has a curve
component \(C\) through \(s\). The surface \(\pi^{-1}(C)\)
meets the isomorphism locus of \(f\), so it maps birationally to
its image surface \(\Sigma\). Its degree is
\[
 H^2\cdot\Sigma
    =16A_x\cdot C\geq240
\]
by \eqref{eq:minimal-push} and \eqref{eq:quartic-polarization}.
Let \(g:\PP^1\to X\) normalize a general quartic parametrized
by \(C\), with \(g(p)=x\) at the marked point. For either
section \(\sigma\), the terms of order less than four vanish
at \(x\), and the quartic term vanishes on the tangent direction
of \(g\) at \(p\). Hence \(g^*\sigma\) vanishes to order at least
five at \(p\). Since \(g^*H\) has degree four, \(g^*\sigma=0\).
The quartics sweep out \(\Sigma\), so both sections vanish on it. Their
intersection would contain a surface of degree at least
\(240\), beyond its total degree \(225\).
\end{proof}

\subsection{Degree-five curves}

\begin{lemma}\label{lem:exclude-minimal-quintic}
On a volume-\(225\) candidate, a covering
family of least anticanonical degree cannot have degree five.
\end{lemma}

\begin{proof}
For \(k=5\), the pointed parameter space \(S\) through a
general point has dimension three. The finite birational
tangent morphism then identifies \(S\) with \(\PP(T_xX)\)
by normality, and \(A_x\) is its primitive hyperplane class.
Equation~\eqref{eq:minimal-push} would make \(25A_x\) divisible
by \(15\) in the integral group \(H^2(S,\Z)\), which is
impossible.
\end{proof}

\begin{proposition}\label{prop:covering-conics}
Let \(X\) be a volume-\(225\) candidate as in
Section~\ref{subsec:volume225-data}. The least anticanonical degree
of a covering family of rational curves on \(X\) is two.
\end{proposition}

\begin{proof}
The pointed family gives \(2\leq k\leq5\).
Lemmas~\ref{lem:exclude-minimal-cubic}--\ref{lem:exclude-minimal-quintic}
leave \(k=2\).
\end{proof}

\Needspace{8\baselineskip}
\section{Embeddedness of the general conic}
\label{sec:embedded-conics}

Let \(X\) be a volume-\(225\) candidate and fix an irreducible covering
component \(\mathcal K\) of rational curves of \(H\)-degree two,
as furnished by Proposition~\ref{prop:covering-conics}.
A general normalization in this family is an immersion.
To prove that it also separates points, we will show that the
anticanonical sections give the complete degree-two linear
system on its source. If the system had rank at most two, first
jets at a general mark would recover each restriction. We use
this to propagate vanishing along conic directions, losing one
order at each sweep. The brackets of the conic directions ensure
that three transverse sweeps take a curve germ to an open set.
The embedding lets us use the conic itself as a test curve
for marked evaluation in the next section.

\subsection{The conic directions and their Lie brackets}

For a general normalization \(g:\PP^1\to X\), the bundle
\(g^*T_X\) is globally generated of degree two. Its differential
is a nonzero map from \(\OO(2)\), so one summand of \(g^*T_X\)
has degree at least two. The splitting and its normal quotient
are therefore
\[
 g^*T_X\simeq\OO(2)\oplus\OO^{\oplus3},\qquad
 N_g:=g^*T_X/T_{\PP^1}\simeq\OO^{\oplus3}.
\]
The differential is an isomorphism onto the degree-two summand,
hence nowhere zero. Since normal deformations evaluate
isomorphically at each mark, evaluation from the marked
family is \'etale there. After restricting to a dense open
subset of \(X\), marked evaluation is finite \'etale. Its local
sheets give line fields tangent to the conics. We call these
line fields the web of conics. Two sheets giving the same
line field on an open set would have the same local integral
curves and hence the same marked algebraic curves. The span
of the fields descends algebraically, since it is invariant
under the permutations of the sheets.

The argument needs to sweep along a conic direction transverse
to a submanifold. The following obstruction ensures that all
the conic directions cannot stay inside a submanifold of
smaller dimension along a whole germ.

\begin{lemma}[Bott foliation obstruction]
\label{lem:foliation-Picard-one}
Let \(Y\) be a smooth Fano variety of Picard number one.
The general member of an irreducible covering component
of the space of rational curves on \(Y\) cannot be tangent
to a proper algebraic foliation.
\end{lemma}

\begin{proof}
Saturate the foliation \(\mathcal F\subset T_Y\), so
\(N=T_Y/\mathcal F\) is torsion-free and is a vector bundle on
an open set \(Y^\circ\) whose complement has codimension
at least two. Over the open set of free members, evaluation
of the marked family is smooth at every mark. Its inverse
image of \(Y\setminus Y^\circ\) has codimension at least two.
Forgetting the mark has one-dimensional fibres, so its
image cannot dominate the unmarked family. Hence the
normalization of a general member lies entirely in
\(Y^\circ\).

If that curve is tangent to \(\mathcal F\), the Bott partial
connection on \(N|_{Y^\circ}\) restricts to a holomorphic
connection on the entire normalization. In particular its
determinant has degree zero on the curve. The determinant line bundle \((\det N)^{**}\) on \(Y\)
must then be trivial, since \(\Pic(Y)\) is free of rank one
by the \hyperref[par:fano-picard]{Fano Picard group calculation}
and its ample generator has positive degree on the curve.

For \(r=\operatorname{rk}N>0\), the exterior power of
\(T_Y|_{Y^\circ}\to N|_{Y^\circ}\) now gives a nonzero section
of \(\Omega^r_Y\) on \(Y^\circ\). It extends across
codimension two, contradicting the vanishing of holomorphic
\(r\)-forms on a Fano variety.
\end{proof}

\begin{lemma}\label{lem:web-brackets}
Let \(X\) be a volume-\(225\) candidate. For an irreducible covering
component \(\mathcal K\) of \(H\)-degree two, the line fields
of its conic web generate \(T_X\) under Lie brackets at a general
point.
\end{lemma}

\begin{proof}
The algebraic span of the line fields and their iterated
brackets is involutive at the generic point. Saturating
it in \(T_X\) yields an algebraic foliation tangent to the
general conic. Since \(\Pic(X)=\Z H\), the Bott obstruction
forces this foliation to have rank four.
\end{proof}

\subsection{Restriction of anticanonical sections}

\begin{proposition}\label{prop:embedded-conics}
Let \(X\) be a volume-\(225\) candidate. Let \(g:\PP^1\to X\) be the
normalization of a general member of an irreducible covering
component of \(H\)-degree two. Then
\[
 H^0(X,H)\longrightarrow H^0(\PP^1,g^*H)
\]
is surjective. In particular \(g\) is a closed immersion with
trivial normal bundle.
\end{proposition}

\begin{proof}
Let \(q:U\to B\) be the universal family over a smooth
open subset of the unmarked parameter space, with evaluation
\(f:U\to X\). The base \(B\) has dimension three, since the
normal bundle of a general parametrization is trivial of
rank three. On a dense open of \(B\), the image of
\(H^0(X,H)\otimes\OO_B\) in the rank-three bundle
\(q_*(f^*H)\) is a subbundle \(R\) of constant rank \(r\).
It has positive rank by dominance of evaluation.
Suppose \(r\leq2\).

\smallskip
\noindent\emph{Vanishing along one fibre.}
At a general mark, first jets along the fibre are injective
on \(R\). For \(r=2\), the Wronskian is nonzero because the
two sections are independent and the characteristic is zero.
For \(r=1\), evaluation suffices at a general mark.
The exceptional marks lie in a proper closed subset of the
marked family. Shrink the open subset of \(X\) so every
sheet has injective first jets and the brackets generate
the tangent bundle there.

Use coordinates \((t,y)\) on a local sheet of evaluation,
with \(t\) along its curve and \(y\) on the base \(B\).
In a local frame \(e_1,\ldots,e_r\) of \(R\), a pulled-back
anticanonical section has the form
\[
 F(t,y)=\sum_{\nu=1}^r a_\nu(y)e_\nu(t,y).
\]
If it has order at least \(m\) at \((0,0)\), then \(F(0,y)\)
and \(\partial_tF(0,y)\) both vanish to order at least \(m-1\)
in \(y\). The matrix of first jets of the \(e_\nu\) has a
holomorphic left inverse near \(y=0\). It follows that all
the \(a_\nu(y)\) vanish to order at least \(m-1\) at \(y=0\).
Thus \(F\) vanishes to order at least \(m-1\) along
the fibre germ \(y=0\), in the ideal of that germ.

\smallskip
\noindent\emph{Starting section.}
Take third jets of \(R\) at a general
\(b\in B\). Their space has dimension \(20r\leq40\), since
a three-dimensional base has \(20\) monomials of degree at
most three. Proposition~\ref{prop:volume225-package} gives
\(h^0(X,H)=51\), so some nonzero section maps to zero in
these jets. Its coefficients \(a_\nu\) vanish to fourth
order at \(b\), giving fourth-order vanishing along a
one-dimensional conic germ.

\smallskip
\noindent\emph{Propagation through the web.}
Suppose the section vanishes to order at least \(m\) along
a smooth germ of dimension \(d<4\) in this open subset.
If every sheet were tangent to the germ throughout, their
brackets would be tangent as well, contrary to
Lemma~\ref{lem:web-brackets}. Choose a point with a transverse
sheet. In the coordinates of that sheet, projection to \(y\)
identifies a small piece of the germ with a smooth
\(d\)-dimensional submanifold of \(B\). The union of the
fibre germs over this submanifold is smooth of dimension
\(d+1\). The first-jet map is injective at every mark in the chosen open
set. Recenter \(t\) at each point of the original germ and apply
the preceding calculation to its fibre. The section has order
at least \(m-1\) at every point of the union. In coordinates
normal to the smooth union, all Taylor coefficients of smaller
normal degree therefore vanish along it. Thus the section
belongs to the \((m-1)\)-st power of its ideal.

Each sweep thus increases the dimension by one and costs at
most one order of vanishing. Starting from \((d,m)=(1,4)\),
we obtain successively \((2,3)\), \((3,2)\) and \((4,1)\).
The section vanishes on an open set of \(X\), a contradiction.

\smallskip
\noindent\emph{Separation of points.}
The restriction now has rank three and \(g^*H\simeq\OO(2)\).
For distinct points \(p,q\in\PP^1\), choose a section of
\(\OO(2)\) vanishing at \(p\) and nonzero at \(q\) and lift it
to \(X\). If \(g(p)=g(q)\), the pullback of any section
vanishing at \(p\) would also vanish at \(q\). Thus \(g\)
is injective. Its differential is nowhere zero and it is
proper, so it is a closed immersion.
\end{proof}

\section{Residual families of conics}
\label{sec:residual-families}

To organize the conics meeting a fixed embedded conic \(C\),
we pull marked evaluation back to \(C\). Each point of the
pullback records both the conic and the point where it
meets \(C\). The marks on \(C\) itself give a distinguished
component. The remaining components parametrize the families
whose swept surfaces and ramification we use below.

\subsection{The finite cover and its discriminant}\label{subsec:evaluation-cover}

In this section and Section~\ref{sec:conic-ramification}, \(X\) is
a smooth complex Fano variety of dimension \(n\geq2\) with the
covering component of conics specified below. Put \(H=-K_X\)
and \(h=c_1(H)\).
Let \(M\) be an irreducible covering component of the coarse
space of unmarked genus-zero stable maps whose general
member is a free embedded curve of \(H\)-degree two. Let \(W\)
be the normalization of the closure of its general marked locus
in the projective coarse space of pointed stable maps
\cite{FultonPandharipande}. Write \(B\)
for the free embedded locus in \(M\). On \(B\), unmarked maps are
identified with their image curves. For a volume-\(225\) candidate,
\(M\) is the closure of the embedded maps from the rational-curve
component of Section~\ref{sec:embedded-conics}.

On a free embedded conic \(g:\PP^1\to X\), global generation
and the degree-two tangent summand give
\(g^*T_X\simeq\OO(2)\oplus\OO^{\oplus(n-1)}\). Thus its normal
bundle is trivial. The free embedded locus of \(M\) is
smooth of dimension \(n-1\), and marked evaluation is
\'etale at all its marks, since sections of the normal
bundle evaluate isomorphically at each point. The evaluation
of \(W\) is proper and generically finite. Its Stein
factorization is
\[
 W\longrightarrow T\xrightarrow{\pi}X .
\]
Here \(T\) is normal and integral, \(\pi\) is finite and the
first map is birational. The first map is an isomorphism
over an open set containing the codimension-one points of \(T\).
Its exceptional image in \(T\) maps to a locus of
codimension at least two in \(X\), because \(\pi\) is finite.
Thus a conic avoiding this locus can be lifted over \(T\)
while retaining the marked maps carried by \(W\).

Let \(d_{\mathrm{ev}}=\deg\pi\). The trace pairing gives a
divisor directly on the smooth target \(X\) and records
ramification with multiplicity even though \(T\) is only normal.
The trace pairing of the finite
algebra \(\pi_*\OO_T\) has nonzero determinant at the generic
point, because the extension of function fields is separable.
On the locally free locus its determinant is a section of
\((\det\pi_*\OO_T)^{-2}\). The complement has codimension
at least two, since the algebra is torsion-free and the
local rings in codimension one are discrete valuation rings.
The reflexive determinant line extends over \(X\) by smoothness,
and the section extends by normality. Its zero divisor is the
trace discriminant \(\Delta_{\mathrm{ev}}\). It is effective
with class \(-2c_1(\det\pi_*\OO_T)\).

In codimension one the trace discriminant detects ramification
of \(\pi\). If \(\Delta_{\mathrm{ev}}=0\), purity would make
\(\pi\) \'etale. Then \(T\) would also be smooth and Fano, and
multiplicativity of the holomorphic Euler characteristic
would give
\[
 1=\chi(\OO_T)=d_{\mathrm{ev}}\chi(\OO_X)=d_{\mathrm{ev}}.
\]
In particular, the discriminant is nonzero whenever
\(d_{\mathrm{ev}}>1\).

\subsection{Boundary maps and the choice of test conic}\label{subsec:test-conic}

Write \(\mathcal M_{0,1}^{\circ}\) for the trivial-stabilizer locus of the
full Deligne--Mumford stack of pointed stable maps. The universal
family restricts to this locus
\cite[Theorem~3.14 and Corollary~4.6]{BehrendManin}.
The trivial-inertia criterion implies that \(\mathcal M_{0,1}^{\circ}\)
is an algebraic space \cite[Tag~045H]{StacksProject}.
We use the full space because a limiting map can lie on
more than one component. Over the test conic we need each
map to lie in \(\mathcal M_{0,1}^{\circ}\) and its mark to lie on a
positive-degree component.

The unmarked domain of a degree-two stable map is either
irreducible or a union of two degree-one components.
Indeed, a contracted component would have valence at least
three in the tree of the unmarked domain, which would
require at least three positive-degree branches. With one
mark the only possible contracted component is the marked
bridge between the two degree-one components. On an
irreducible domain a nontrivial automorphism can only be
the involution of a double cover, and it can fix the mark
only at a ramification point. For two degree-one components,
a mark on a positive-degree component prevents their
exchange, and each degree-one map is birational onto
its image.

Thus over a fixed unmarked map the exceptional marks,
meaning those on a contracted bridge or with nontrivial
stabilizer, are finite in number. They occur only on the
boundary of the free embedded locus. That boundary has
dimension at most \(n-2\) in \(M\). Its exceptional marks
therefore have image of codimension at least two in \(X\).

A general free embedded conic avoids any prescribed closed
subset of codimension at least two. On the free marked
locus, evaluation is \'etale, so the preimage of that
subset has dimension at most \(n-2\). Its projection to
the unmarked family cannot dominate the latter, whose
dimension is \(n-1\). A general conic also meets a
prescribed reduced divisor transversely in the divisor's
smooth locus. Indeed, the preimage of that smooth locus
under \'etale evaluation is smooth of dimension \(n-1\).
Its components that dominate the unmarked family project
generically \'etale to it, by equality of dimensions and
characteristic zero. This means precisely that the conic
direction is transverse at a general mark over the divisor.
The other components, and the loci where this projection
fails to be \'etale, have nondense image in the unmarked
family.

\subsection{The distinguished and residual components}\label{subsec:residual-components}

Let \(D\) be an irreducible branch divisor of \(\pi:T\to X\).
Each component of \(\pi^{-1}(D)_{\mathrm{red}}\) maps
generically \'etale onto \(D\), since the map is finite and
the characteristic is zero. At a general point of that
component, \(T\) is smooth by normality.
Take local coordinates \(u,x_2,\ldots,x_n\) on \(X\),
with \(u=0\) the branch divisor. Lifting the tangential
parameters and taking an analytic root of the unit in the
pullback of \(u\) gives local coordinates in which \(\pi\)
has the form
\[
 (t,x_2,\ldots,x_n)\longmapsto(t^e,x_2,\ldots,x_n).
\]
The complement of the free embedded locus in \(W\) has
dimension at most \(n-1\). Removing its image from \(X\)
leaves a dense open set over which all marked maps are free
and embedded.

Choose a general free embedded conic \(C\) in \(B\). It avoids
the image of the exceptional locus of \(W\to T\), the images of
the exceptional marks, and the loci on the branch divisors where
the local form above fails. These excluded loci have codimension
at least two in \(X\). Choose \(C\) to meet each branch divisor
transversely in its smooth locus and to meet this dense open set.
Then \(T\times_X C\) is a smooth finite cover of \(C\).
At each transverse intersection the cover has local equation
\(u=t^e\), with unchanged ramification index.

Varying the mark on the fixed conic \(C\) defines a section
\(C\to T\times_X C\). Evaluation is \'etale along these
marks, because \(C\) is free and embedded. The section
is an open and closed degree-one component of the smooth
cover. We call it the distinguished component.

Let \(F_i\to C\) be the other connected components of the cover.
Over \(C\), the map \(W\times_X C\to T\times_X C\) is an
isomorphism. The maps at the chosen marks have trivial
stabilizers, so the residual curves carry the universal
pointed maps. For each \(i\), the universal family \(p_i:S_i\to F_i\) with
mark \(z_i\) gives the commutative diagram
\[
\begin{array}{ccc}
 S_i & \xrightarrow{\ f_i\ } & X\\
 {\scriptstyle z_i}\uparrow && \uparrow{\scriptstyle i_C}\\
 F_i & \longrightarrow & C
\end{array}
\qquad p_i z_i=\mathrm{id}_{F_i},
\]
where \(i_C\) is the inclusion. The family \(p_i\) has nodal
genus-zero fibres. A singular
fibre has two degree-one components and the mark lies on
one of them.

By the choice of \(C\), the generic map on every \(F_i\)
is free and embedded. It differs from the distinguished
map. A fixed conic different from \(C\) meets \(C\) in
only finitely many points. Thus forgetting the mark
takes \(F_i\) generically finitely onto a curve of
unmarked parameters. The varying conics in this family
sweep out a surface. The marked swept cycle and its degree are
\begin{equation}\label{eq:marked-swept-cycle}
 \Sigma=\sum_i(f_i)_*[S_i],\qquad
 Q=H^2\cdot\Sigma=\sum_i Q_i,\qquad Q_i=\int_{S_i} f_i^*h^2 .
\end{equation}
The pushforwards retain the degrees of the evaluations
onto their swept surfaces. Section~\ref{sec:conic-incidence}
bounds \(Q\) on the volume-\(225\) candidate, and
Section~\ref{sec:conic-ramification} estimates ramification
using the same cycle and residual families.

\subsection{The degree on the volume-\(225\) fourfold}

\begin{lemma}[Degree on the volume-\(225\) fourfold]\label{lem:evaluation-degree}
Let \(X\) be a volume-\(225\) candidate. For the free embedded conics
of Proposition~\ref{prop:embedded-conics}, one has
\(d_{\mathrm{ev}}\geq3\).
\end{lemma}

\begin{proof}
We have \(\Pic(X)=\Z H\). If \(d_{\mathrm{ev}}=1\), there is only one local conic
direction over a general point. A line field is involutive,
contrary to Lemma~\ref{lem:web-brackets}. If
\(d_{\mathrm{ev}}=2\), take the test conic \(C\) of
Section~\ref{subsec:residual-components}. The degree-one distinguished component
leaves a residual cover of degree one, which is an
isomorphism because \(C\) is smooth. The whole cover over
\(C\) would be unramified. But \(\Delta_{\mathrm{ev}}\)
is a nonzero effective divisor, and every such divisor
meets \(C\) since \(\Pic(X)=\Z H\) and \(H\) is ample.
At a transverse intersection the local model exhibits
ramification on the cover over \(C\), a contradiction.
\end{proof}

\section{Incidence of neighbouring conics}
\label{sec:conic-incidence}

Let \(X\) be a volume-\(225\) candidate, with the component of
free embedded conics given by Propositions~\ref{prop:covering-conics}
and~\ref{prop:embedded-conics}. Use the notation of
Section~\ref{sec:residual-families}. By Lemma~\ref{lem:evaluation-degree},
\(d_{\mathrm{ev}}\geq3\). Fix a general test conic \(C\)
as in Section~\ref{subsec:residual-components}.

We will find two anticanonical sections vanishing to order
four along \(C\). Their divisors also vanish along the swept
surfaces, to orders that increase with the number of marks
on a ruling conic. This bounds the degree \(Q\) of the marked
cycle \(\Sigma\) in \eqref{eq:marked-swept-cycle}.
We use \(\Pic(X)=\Z H\) and \(h^0(X,H)=51\) from
Proposition~\ref{prop:volume225-package}, and the surface degree
divisibility \eqref{eq:surface-divisibility}.

\subsection{Swept surfaces and normal directions}

\begin{lemma}[Uniqueness of the ruling]\label{lem:conic-unique-ruling}
Through a general point of an integral surface swept by conics
from the chosen covering component, there is just one moving
conic of that component contained in the surface.
\end{lemma}

\begin{proof}
Let \(Z\) be the swept surface and let \(A\) be the pullback
of \(H\) to a resolution of \(Z\). Then \(A\) is nef and
\(A^2=H^2\cdot Z\geq15\) by \eqref{eq:surface-divisibility}.
In any moving family on the surface, the strict transforms
form a flat family over an open parameter set and have the
same numerical class there. Intersecting two distinct members
therefore shows that the class has nonnegative square.
If two distinct moving conics passed through a general
point, let \(L,L'\) be the classes of their strict transforms.
We can take the point in the isomorphism locus of the
resolution, so \(LL'\geq1\). We also have \(AL=AL'=2\).
The Hodge index inequality applied to \(L+L'\) gives
\[
              16=(A(L+L'))^2\geq A^2(L+L')^2\geq30,
\]
a contradiction.
\end{proof}

Over the free embedded locus, the universal family maps to \(X\)
by evaluation and to \(B\) by forgetting the mark. Evaluation
is \'etale along the fibre over \([C]\), so the differential
of the second map identifies
\begin{equation}\label{eq:test-conic-normal}
                      N_{C/X}\simeq T_{[C]}B\otimes\OO_C .
\end{equation}
At a general mark on \(C\), project the tangent lines of the
neighbouring conics to the normal space in \eqref{eq:test-conic-normal}.
Let
\begin{equation}\label{eq:projected-tangent-curve}
 \Gamma_C\subset\PP(T_{[C]}B)\simeq\PP^2
\end{equation}
be the reduced closure of the resulting points as the marks vary.
It is the union of the closures of the images of the direction
maps from the residual curves \(F_i\).

\begin{lemma}[Projected tangent curves]\label{lem:conic-projected-curves}
At a general point of \(X\), the bracket of generators of any
two distinct conic directions is nonzero modulo their span.
In particular the projected-direction map from each residual
curve \(F_i\) is nonconstant.
\end{lemma}

\begin{proof}
Work on the open set where evaluation is finite \'etale and
the tangent lines of its sheets are pairwise distinct.
Suppose two of these line fields span an integrable plane
field on an open set. Take a small arc of a general conic of the
first sheet and sweep it by the leaves of the second sheet.
The arc and the second leaves have independent tangent
directions, so the sweep is a smooth surface germ. It lies in an
algebraic swept surface, since the neighbouring marked conics
above the arc form a germ in a residual curve over the first
conic. By integrability the sweep is open in a leaf of the plane
field. Through its points, germs of both conics lie in the
algebraic surface, so the whole conics lie there. They both
move in the surface, contrary to
Lemma~\ref{lem:conic-unique-ruling}. Modulo the span of the
two lines, rescaling their generators rescales the bracket
by the product of the scaling functions. Its vanishing is a closed condition
on the finite \'etale cover labelling ordered pairs of sheets.
The argument rules it out generically on each component.

For the second assertion, use product coordinates \((s,b)\)
for the distinguished sheet along \(C\). The conic direction
is \(\partial_s\), and \(b\) are coordinates on \(B\). Write
\(v(s)\) for the normal part of a neighbouring field on \(C\)
in this frame. The derivative of its projected line is represented
by \(\partial_s v\) modulo \(v\). This is the normal part of
the bracket modulo the neighbouring normal direction, so it is
nonzero at a general mark by the first assertion. Each \(F_i\)
dominates \(C\) and is unramified at a general mark. Its
projected image is therefore a curve.
\end{proof}

\begin{lemma}\label{lem:conic-normal-span}
For a general \(C\), the curve \(\Gamma_C\) spans \(\PP^2\).
\end{lemma}

\begin{proof}
If the projected directions spanned at most a line in the normal
plane, the conic directions would lie in a rank-three subbundle
containing all their iterated brackets. We construct that subbundle
to contradict Lemma~\ref{lem:web-brackets}.

Independence of projected lines is witnessed by a nonzero minor
on finitely many marked neighbours in the algebraic family.
Thus the dimension of their span is constant for a general conic.
Suppose the lines span a vector space of dimension at most two
for a general conic. Near a general point write \(q_i\) for the
submersion to the unmarked parameters of sheet \(i\), obtained
by inverting that sheet of evaluation. Write \(\xi_j\) for a
generator of the direction of sheet \(j\). In product coordinates
\((s,b)\) for \(q_i\), the vectors \(dq_i(\xi_j(s,b))\) for all
\(s,j\) on a general leaf lie in a common two-dimensional space.
They span two dimensions because the projected lines vary
along that leaf by Lemma~\ref{lem:conic-projected-curves}.

Choose two independent sample vectors at fixed values of \(s\).
As \(b\) varies, the samples span a rank-two subbundle \(W_i\)
on the parameter chart. The wedge of any projected field with
the two samples vanishes along the general leaves and hence
throughout the chart, so the projected field lies in \(W_i\).
Thus \(E_i=(dq_i)^{-1}(W_i)\)
is a rank-three subbundle of \(T_X\) containing all the sheet
directions. It is preserved by brackets with \(\xi_i\).
Indeed, in the product chart \(\xi_i\) is vertical, so
bracketing differentiates the coefficients of the horizontal
part of a field along the leaf and keeps that part in \(W_i\).

For \(i\ne j\), the three vectors
\(\xi_i,\xi_j,[\xi_i,\xi_j]\) are independent by
Lemma~\ref{lem:conic-projected-curves}. They belong to both
\(E_i\) and \(E_j\), so these rank-three bundles coincide.
Their common bundle contains the web and is preserved by
brackets with each generator. By the Jacobi identity it
contains all iterated brackets of the web, contradicting
Lemma~\ref{lem:web-brackets}.
\end{proof}

\subsection{Anticanonical sections along a conic}

Write \(V_j(C)=H^0(X,H\otimes\mathcal I_C^j)\).
The order-\(j\) normal term gives an injection of
\(V_j(C)/V_{j+1}(C)\) into
\(H^0(C,H|_C\otimes\Sym^jN_{C/X}^{\vee})\).
Since \(N_{C/X}\) is trivial of rank three by
\eqref{eq:test-conic-normal} and \(H|_C\simeq\OO_{\PP^1}(2)\),
this gives
\begin{equation}\label{eq:third-order-sections}
 \dim(V_j(C)/V_{j+1}(C))\leq3\binom{j+2}{2},
 \qquad
 \dim V_3(C)\geq51-(3+9+18)=21.
\end{equation}
Write \(\OO_C(j)\) for the line bundle of degree \(j\) on
\(C\simeq\PP^1\). In a trivialization of \(N_{C/X}\), the
third-order normal term is a ternary cubic \(P(s,u)\)
with coefficients in \(H^0(C,\OO_C(2))\). A section in
\(V_3(C)\) vanishes to order at least three at a mark of a
regular neighbouring conic, so it vanishes on that conic by degree.
Its cubic term therefore vanishes on the projected
neighbouring directions at their respective marks.

\begin{lemma}\label{lem:conic-fourth-order}
For a general \(C\) in the chosen family, \(\dim V_4(C)\geq2\).
\end{lemma}

\begin{proof}
The space of cubic normal terms has dimension at most eight at
each of two general marks. The terms zero at both marks span
a space of dimension at most three. Thus the cubic normal term
map has rank at most \(8+8+3=19\), leaving a kernel of dimension
at least two by \eqref{eq:third-order-sections}.

\smallskip
\noindent\emph{Two conditions at one mark.}
Since \(d_{\mathrm{ev}}\geq3\), there are at least two
neighbouring sheets at a general mark in addition to the
distinguished sheet of \(C\). We use both neighbours even
when their projected directions coincide.

Take local coordinates \((s,u)\) along and normal to \(C\),
and choose a linear normal coordinate \(t\) nonzero on
both projected directions. The sweep of each neighbour
as its mark moves on \(C\) is a graph over \((s,t)\). Indeed,
the two parameters of the sweep have independent derivatives
in these coordinates at the mark. If the graph germs agreed,
both moving families would sweep the same integral surface.
At a nearby general point \(y\) of the graph, the two moving
conics would then coincide by Lemma~\ref{lem:conic-unique-ruling}.
With their marks at \(y\), they would define the same pointed map
in two distinct local \'etale sheets. This proves that the
graphs are distinct, including when the two projected directions
coincide. In the chart of the blowup
of \(C\) with \(u=t(1,w)\), their strict transforms have
equations \(w=w_i(s,t)\).

For a general slice \(s=a\) these are two distinct sections
over the \(t\)-disc. The algebra of their scheme-theoretic
union embeds into the direct sum of the two section algebras,
so it is finite and torsion-free of generic rank two over the
disc. The union is therefore flat with a length-two special
fibre \(Z_a\) at \(t=0\) in the normal plane
\(\PP(N_{C/X,a})\). It is either two distinct points or a
double point with a specified tangent direction. If \(G\)
represents a section of \(V_3(C)\), the function
\(t^{-3}G(a,t,tw)\) is holomorphic and vanishes on each graph,
hence on their scheme-theoretic union. Its restriction to
\(t=0\) is \(P(a,1,w)\), which vanishes on \(Z_a\).
On the affine chart, the constant function and a linear
function separating the two points or detecting the tangent
direction span the algebra of \(Z_a\). Homogenizing to degree
three shows that \(Z_a\) imposes two independent conditions
on cubics. Thus the attainable cubic terms at \(a\) have dimension
at most \(10-2=8\).

\smallskip
\noindent\emph{The count at two marks.}
Choose two distinct general marks \(a,b\). The cubic terms
evaluated at \(a,b\) have combined dimension at most \(16\).
A cubic term vanishing at both marks can be written
\[
                       P(s,u)=q_{a,b}(s)P_0(u),
\]
where \(q_{a,b}\) generates \(H^0(C,\OO_C(2)(-a-b))\) and
\(P_0\) is a constant ternary cubic. Away from \(a,b\),
vanishing on neighbouring directions forces \(P_0\) to vanish
on \(\Gamma_C\). This reduced plane curve spans \(\PP^2\) by
Lemma~\ref{lem:conic-normal-span}, so its equation has degree
at least two. Its space of cubic equations has dimension at
most three. Thus the image of \(V_3(C)\) in the space of
cubic terms has dimension at most \(8+8+3=19\).
The kernel is \(V_4(C)\), whose dimension is at least \(21-19=2\).
\end{proof}

\subsection{The marked incidence degree}

\begin{proposition}\label{prop:conic-incidence-degree}
Let \(X\) be a volume-\(225\) candidate.
For a general conic \(C\) in an irreducible covering component
with free embedded general member of \(H\)-degree two, let
\(Q_i=\int_{S_i} f_i^*c_1(H)^2\) for its residual families.
Then the total degree satisfies
\[
                      Q=\sum_i Q_i=15r,\qquad 1\leq r\leq3.
\]
\end{proposition}

\begin{proof}
\emph{The multiplicity of a swept surface.}
Group the residual families by their distinct integral swept surfaces
\(\Sigma_j\). By Lemma~\ref{lem:conic-unique-ruling}, the unmarked
parameter curves of the families sweeping a given surface
describe one ruling. Its universal evaluation is birational
onto \(\Sigma_j\), because a general point lies on just one
ruling conic and the general ruling conic is embedded.
Each residual universal family is generically the pullback
of this ruling along the map forgetting the mark. Consequently
its evaluation degree is the degree of that map. On a general
ruling conic these degrees count the distinct points where it
meets \(C\), since each embedded conic with a specified mark
gives one point of the residual cover. With \(m_j\) the
number of such marks on a general ruling conic of \(\Sigma_j\),
the marked cycle is \(\Sigma=\sum_j m_j[\Sigma_j]\), and
\[
                     Q=\sum_j m_j\,H^2\cdot\Sigma_j .
\]

\smallskip
\noindent\emph{Vanishing along the ruling.}
Fix a section in \(V_4(C)\) and a general ruling conic \(L\) of
\(\Sigma_j\). Once the section vanishes to order at least
\(k\) along \(L\), its next normal term belongs to
\(H^0(L,H|_L\otimes\Sym^kN_{L/X}^{\vee})\). At each mark on
\(C\cap L\) the original section vanishes to order at least four
at the point. In local coordinates adapted to \(L\), taking the
degree-\(k\) normal coefficient therefore leaves a zero of order
at least \(4-k\) along \(L\). The coefficient is a tuple of
sections of \(\OO_{\PP^1}(2)\), since \(N_{L/X}\) is trivial.
It is zero if the total order \(m_j(4-k)\) exceeds two.
Applying this successively from \(k=0\) gives vanishing along
\(L\) to order at least two for one mark, three for two
marks, and four for at least three marks. At a general smooth
point of \(\Sigma_j\), a ruling conic supplies the same order
of vanishing at the point. In local coordinates adapted to
\(\Sigma_j\), the lower normal coefficients therefore vanish at
all such points, giving the stated order along \(\Sigma_j\).

\smallskip
\noindent\emph{The intersection bound.}
Take two independent sections of \(V_4(C)\) by
Lemma~\ref{lem:conic-fourth-order}. Their divisors are distinct,
prime and reduced, since \(\Pic(X)=\Z H\), and their intersection
has \(H^2\)-degree \(225\). At the generic point of a swept
surface, the local ring \((R,\mathfrak m)\) is regular of
dimension two. If both equations lie in \(\mathfrak m^a\), their
multiples modulo \(\mathfrak m^{2a-1}\) each have length at most
\(\operatorname{length}(R/\mathfrak m^{a-1})\). The intersection
multiplicity is therefore at least
\[
 \operatorname{length}(R/\mathfrak m^{2a-1})
     -2\operatorname{length}(R/\mathfrak m^{a-1})=a^2 .
\]
A surface with at least three marks would thus contribute
at least \(16\cdot15>225\). For one or two marks, the lower
bounds \(4\) and \(9\) are both at least \(4m_j\).
Summing now gives \(4Q\leq225\). There is at least one residual
component and every \(H^2\cdot\Sigma_j\) is a positive multiple
of \(15\), so \(Q=15r\) with \(1\leq r\leq3\).
\end{proof}

\section{Ramification of the conic evaluation}
\label{sec:conic-ramification}

Let \(X\) be a smooth complex Fano variety of dimension
\(n\geq2\), put \(H=-K_X\) and \(h=c_1(H)\), and fix an
irreducible covering component whose general member is a free
embedded conic of \(H\)-degree two. For a general conic \(C\),
Section~\ref{subsec:residual-components} gives the residual covers
\(F_i\to C\) of the finite Stein factor of marked evaluation.
The aim is to bound the same trace discriminant
\(\Delta_{\mathrm{ev}}\) along \(C\) using the marked swept
cycle of \eqref{eq:marked-swept-cycle} and the nodes of
the universal families over the \(F_i\).

There are two steps. On each \(F_i\) we compute how much the
cotangent map of marked evaluation fails to be an isomorphism.
The local different of the normalized cover then bounds its
ramification by this cotangent length. The same nodal
calculation gives a congruence for the swept degree.

\subsection{The cotangent length on a residual curve}

Write \(p:S\to F\), \(f:S\to X\), and \(z:F\to S\) for
one of the residual families. The calculation applies to
pointed genus-zero stable maps over a smooth connected
projective curve \(F\) with free embedded general member
of \(H\)-degree two.
We assume that a singular fibre has two degree-one components
and that every pointed map has trivial stabilizer, with its
mark in the smooth locus of the fibre. These conditions hold
for the residual families by the choice of \(C\) in
Sections~\ref{subsec:test-conic} and~\ref{subsec:residual-components}.

Let \(\mathcal M_{0,1}^{\circ}\) be the trivial-stabilizer locus of the full
pointed stable-map space, \(\varphi:F\to\mathcal M_{0,1}^{\circ}\) the
classifying map, and \(j=f\circ z:F\to X\) the evaluation
at the mark. Put
\[
 Q_F=\int_S f^*h^2,\qquad w=\deg j^*H,\qquad
 \eta=\deg z^*\OO_S(z)=z^2,\qquad
 \theta_F=\operatorname{length}(\varphi^*\Omega_{\mathcal M_{0,1}^{\circ}/X}).
\]
The relative cotangent sheaf pulls back to a torsion sheaf
because the general marked map is free and evaluation is
\'etale there. Write \(\delta_F\) for the weighted number of
nodes in the family. A node with local equation \(xy=t^m\),
where \(t\) is a parameter on \(F\), contributes \(m\).

\begin{lemma}[Nodal congruence and cotangent length]
\label{lem:conic-determinant-degree}
Let \(p:S\to F\) be the pointed genus-zero family above over
a smooth connected projective curve. Assume the general marked
map is a free embedded anticanonical conic, singular fibres have
two degree-one components, and all maps have trivial stabilizers
with their marks in the smooth loci of the fibres. Then
\begin{equation}\label{eq:conic-nodal-congruence}
                     Q_F+\delta_F=4(w-\eta)
\end{equation}
and
\[
       \theta_F=-\int_S f^*\ch_2(X)-\frac32\delta_F .
\]
\end{lemma}

\begin{proof}
\emph{The numerical contribution of a node.}
Write \(h_S=f^*h\) and \(K=c_1(\omega_p)\).
The line bundle \(f^*H\otimes\omega_p\) has degree zero
on every component of every fibre. The degrees are \(2,-2\)
on a smooth fibre and \(1,-1\) on either component of a
split fibre. A line bundle of multidegree zero on a rational
tree is trivial. Hence pushforward and base change give a
line bundle \(L_F\) on \(F\) with
\[
       f^*H\otimes\omega_p=p^*L_F,\qquad \deg L_F=w-\eta.
\]
The degree formula follows on restriction to the mark, where
the relative dualizing line is the dual of the normal line
of the section.

The family \(p\) is projective and a local complete
intersection morphism. At a node \(xy=t^m\), the regular
sequence \(x,y\) defines the relative singular scheme \(Z_p\),
with length \(m\) at that node. Its Koszul resolution makes
\(\OO_{Z_p}\) perfect even when \(S\) is singular, with
\(\ch_2(\OO_{Z_p})\cap[S]=[Z_p]\).
The relative cotangent complex
\(L_p\) is presented there by the injective relation
\(y\,dx+x\,dy\). Sending \(dx,dy\) to \(x,-y\) times a
generator of \(\omega_p\) identifies the cokernel of this
relation with the ideal \((x,y)\) times \(\omega_p\), by the
Koszul complex of \(x,y\). Thus in \(K\)-theory
\([L_p]=[\omega_p]-[\OO_{Z_p}]\). Dualizing and taking Chern
characters through degree two gives
\[
 \ch(L_p^\vee)=1-K+\tfrac12K^2-[Z_p],\qquad
 \operatorname{td}(L_p^\vee)
     =1-\tfrac12K+\tfrac1{12}(K^2+[Z_p]).
\]
Grothendieck--Riemann--Roch for \(p\)
\cite[Theorem~18.3(4)]{FultonIntersectionTheory} applied
to \(\mathbf Rp_*\OO_S=\OO_F\) gives
\(\int_S K^2=-\delta_F\). Since \(h_S=-K+p^*c_1(L_F)\)
and \(K\) has fibre degree \(-2\), squaring this identity
for \(h_S\) gives \eqref{eq:conic-nodal-congruence}.

\Needspace{5\baselineskip}
\smallskip
\noindent\emph{The determinant for evaluation at the mark.}
Let \(E^\bullet\) be the absolute perfect obstruction
theory of \(\mathcal M_{0,1}^{\circ}\) and \(E_F=\mathbf L\varphi^*E^\bullet\).
The two-term complex \(E_F\) is generically concentrated in
degree zero, by freeness of the general map. Its differential
is therefore injective as a map of sheaves on the smooth
curve \(F\). Its cokernel is \(\varphi^*\Omega_{\mathcal M_{0,1}^{\circ}}\)
because an obstruction theory induces an isomorphism on
\(h^0\) \cite[Definition~4.4]{BehrendFantechi}. The cotangent
map \(j^*\Omega_X\to\varphi^*\Omega_{\mathcal M_{0,1}^{\circ}}\) is generically
an isomorphism and its source is locally free, so it too is
injective as a map of sheaves. Its cokernel is the torsion
sheaf defining \(\theta_F\). Hence
\[
             \theta_F=-\deg\det\bigl([E_F^\vee]-[j^*T_X]\bigr),
\]
with the determinant taken on \(K\)-classes on \(F\).

Write \(p_!\) for derived pushforward on \(K\)-classes.
The pointed construction of de Jong and Starr gives the
following triangle on the pulled-back universal curve
\cite[proceedings manuscript, \S6, p.~15]{deJongStarrVirtual}.
\[
 L_p(z)\longrightarrow L_{(p,f,z)}
 \longrightarrow f^*\Omega_X[1]\longrightarrow L_p(z)[1].
\]
Derived base change along the flat universal curve, followed
by dualizing and shifting, gives
\[
             [E_F^\vee]=p_!\bigl([f^*T_X]-[L_p^\vee(-z)]\bigr).
\]
The restriction sequence
\[
 0\longrightarrow f^*T_X(-z)\longrightarrow f^*T_X
   \longrightarrow z_*j^*T_X\longrightarrow0
\]
shows that subtracting the evaluation tangent contribution
replaces \(f^*T_X\) by \(f^*T_X(-z)\). Thus, with \(A=[f^*T_X]-[L_p^\vee]\) on \(S\),
\[
           [E_F^\vee]-[j^*T_X]=p_!\bigl(A\otimes\OO_S(-z)\bigr).
\]
Here \(\ch_1(A)=h_S+K=p^*c_1(L_F)\).
The exact sequence of the section gives
\(\mathbf Rp_*\OO_S(-z)=0\), since
\(\mathbf Rp_*\OO_S\to\mathbf Rp_*\OO_z\) is the identity
on \(\OO_F\). Riemann--Roch thus gives
\[
             p_*\bigl(e^{-[z]}\operatorname{td}(L_p^\vee)\bigr)=0.
\]
The rank term and the pullback first Chern class of \(A\)
therefore contribute zero by the projection formula. Only
\(\ch_2(A)\) contributes to the determinant degree. Using
the node calculation above,
\[
 \deg\det p_!\bigl(A\otimes\OO_S(-z)\bigr)
    =\int_S\ch_2(A)
    =\int_S f^*\ch_2(X)-\tfrac12\int_S K^2+\delta_F
    =\int_S f^*\ch_2(X)+\tfrac32\delta_F.
\]
This gives the stated cotangent length.
\end{proof}

\subsection{The different after normalization}

The cotangent length is computed on the pointed moduli space.
The ramification indices belong to the smooth covers
\(F_i\to C\). At a boundary point the image of the residual
curves in the pointed space can have several branches.
The comparison uses the different of the normalization.

\begin{lemma}\label{lem:different-normalization}
Let \(R\) be a discrete valuation ring and \(A\) a finite flat
\(R\)-algebra with separable generic algebra. Write \(\widetilde A\)
for its normalization in the generic algebra, assumed finite
over \(R\). Then
\[
   \operatorname{Fitt}_0^A(\Omega_{A/R})\widetilde A
                     \subseteq\mathfrak D_{\widetilde A/R}.
\]
\end{lemma}

\begin{proof}
Flatness embeds \(A\) in its finite separable generic algebra,
so \(A\) is reduced. For a lattice \(B\) in the generic algebra
write \(B^\vee\) for its trace dual. The inclusions
\(D_K\subseteq D_N\subseteq D_D\) of the K\"ahler, Noether and
Dedekind differents \cite[Appendix~A]{EisenbudUlrich}
give \(J A^\vee\subseteq A\) for
\(J=\operatorname{Fitt}_0^A(\Omega_{A/R})\).
Since \(A\subseteq\widetilde A\), the trace duals satisfy
\(\widetilde A^\vee\subseteq A^\vee\). Thus
\(J\widetilde A^\vee\subseteq A\subseteq\widetilde A\).
By the definition of the Dedekind different as the inverse
of \(\widetilde A^\vee\), this gives the claimed inclusion.
\end{proof}

Let \(Z\) be the reduced image of \(\coprod_i F_i\)
in \(\mathcal M_{0,1}^{\circ}\times_X C\). The map from the disjoint union
onto \(Z\) is proper with finite fibres, since each \(F_i\)
is finite over \(C\). The map \(Z\to C\) is proper by
descent along this surjection, and has finite fibres.
Thus \(Z\) is finite over \(C\). Over the free embedded
locus the marked moduli space is smooth and agrees with
the normalization of the chosen marked component. It follows
that the disjoint union maps birationally onto \(Z\) and is
its normalization. Every component of \(Z\) dominates \(C\),
so its reduced coordinate algebra over a local discrete
valuation ring of \(C\) is torsion-free and hence flat.

The closed immersion of \(Z\) into the pullback of
\(\mathcal M_{0,1}^{\circ}\) gives a surjection of relative cotangent
sheaves to \(\Omega_{Z/C}\). After pulling back to \(F_i\),
the surjection gives the first inclusion below and
Lemma~\ref{lem:different-normalization} gives the second.
Here we use base change for zeroth Fitting ideals.
\[
 \operatorname{Fitt}_0^{\OO_{F_i}}
      (\varphi_i^*\Omega_{\mathcal M_{0,1}^{\circ}/X})
 \ \subseteq\
 \operatorname{Fitt}_0^{\OO_{F_i}}
      (\Omega_{Z/C}|_{F_i})
 \ \subseteq\ \mathfrak D_{F_i/C}.
\]
Here \(\Omega_{Z/C}|_{F_i}\) denotes its pullback to \(F_i\).
At \(b\in F_i\) with ramification index \(e_b\), the
completed equation \(u=t^{e_b}\) gives a different generated
by \(e_b t^{e_b-1}\). The order of the zeroth Fitting ideal
of a torsion sheaf on a smooth curve equals its length at
that point. Since the inclusion of ideals reverses their
orders, we obtain
\begin{equation}\label{eq:conic-ramification-bound}
 \operatorname{length}_{\mathcal O_{F_i,b}}
   \bigl(\varphi_i^*\Omega_{\mathcal M_{0,1}^{\circ}/X}\bigr)_b\geq e_b-1 .
\end{equation}

\subsection{The discriminant estimate}

\begin{proposition}[Conic ramification estimate]\label{prop:conic-ramification}
Let \(X\) be a smooth complex Fano variety of dimension at least
two, and fix a covering component of unmarked stable maps whose
general member is a free embedded anticanonical conic. For a
general member \(C\), let \(\Delta_{\mathrm{ev}}\) be the trace
discriminant of the finite Stein factor of marked evaluation.
For the residual families over \(C\) put
\[
 \Sigma=\sum_i(f_i)_*[S_i],\qquad
 \delta_{\mathrm{res}}=\sum_i\delta_{F_i},\qquad
 Q=H^2\cdot\Sigma,\qquad H=-K_X .
\]
Then
\[
 \Delta_{\mathrm{ev}}\cdot C
   \leq -\ch_2(X)\cdot\Sigma-\tfrac32\delta_{\mathrm{res}},
 \qquad Q+\delta_{\mathrm{res}}\equiv0\pmod4 .
\]
If \(\Pic(X)=\Z H\) and the degree \(d_{\mathrm{ev}}\) of marked
evaluation is greater than one, then \(\Delta_{\mathrm{ev}}\cdot C\geq4\).
\end{proposition}

\begin{proof}
The test conic meets the branch divisors transversely where
the local form of the finite cover is \(u=t^{e_b}\).
For \(e_b>1\), in the basis \(1,t,\ldots,t^{e_b-1}\) the
trace pairing has first diagonal entry \(e_b\). The other
nonzero entries pair \(t^j\) with \(t^{e_b-j}\) and equal
\(e_bu\). Its determinant has order \(e_b-1\) in \(u\),
which is the contribution of \(b\) to
\(\Delta_{\mathrm{ev}}\cdot C\). Unramified points contribute
zero.
The distinguished component is unramified, so by
\eqref{eq:conic-ramification-bound},
\[
             \Delta_{\mathrm{ev}}\cdot C
               =\sum_{i,b}(e_b-1)\leq\sum_i\theta_{F_i}.
\]
Summing Lemma~\ref{lem:conic-determinant-degree} over the
residual components gives both the upper bound and the
congruence.

For the lower bound, the trace discriminant is effective and
its class in \(\Pic(X)\) is divisible by two. When
\(d_{\mathrm{ev}}>1\), it is nonzero by the purity argument
in Section~\ref{subsec:evaluation-cover}. If \(H\)
generates \(\Pic(X)\), write \(\Delta_{\mathrm{ev}}\sim2\ell H\)
with \(\ell\geq1\). Then
\(\Delta_{\mathrm{ev}}\cdot C=4\ell\), since \(H\cdot C=2\).
\end{proof}

Section~\ref{sec:proof-rigidity} combines the upper bound
and congruence with the incidence estimate for the same cycle
\(\Sigma\).

\subsection{Examples and an application}

The following examples illustrate the nodal contribution
and the sharpness of the upper bound.

\begin{remark}[Nodal fibres on a del Pezzo surface]\label{rem:conic-test-nodes}
Let \(X\to\PP^1\) be a del Pezzo conic bundle whose singular
fibres are \(k\) reduced nodal fibres. Take a smooth general
multisection \(F\) of degree \(e\) and use it to mark the
pulled-back family. It avoids the nodes and meets the singular
fibres transversely. Each fibre is an embedded Cartier divisor
with trivial normal line, so the fibre parameter is a
local coordinate on its Hilbert scheme. The universal
embedded family near a smooth mark is the corresponding open
set of \(X\), and marked evaluation is a local isomorphism.
Thus \(\theta_F=0\). The Euler characteristic and Noether's
formula give \(c_2(X)=4+k\) and \(K_X^2=8-k\), so
\[
    \int_S f^*\ch_2(X)=-\tfrac32 ek,\qquad
    \delta_F=ek,\qquad Q_F+\delta_F=8e .
\]
The line bundle \(f^*H\otimes\omega_p\) is pulled back
from \(\OO_{\PP^1}(2)\) along \(F\to\PP^1\), so \(w-\eta=2e\).
These values give both identities of
Lemma~\ref{lem:conic-determinant-degree}.
\end{remark}

\begin{remark}[Equality on the quintic del Pezzo threefold]\label{rem:conic-test-v5}
Let \(M\) be the ample generator on \(V_5\), so \(H=-K_{V_5}=2M\)
and \(M^3=5\). A general line \(C\) is a free anticanonical
conic, and marked evaluation has degree three
\cite[Theorem~I and Corollary~2.1]{FurushimaNakayama}.
Projection from \(C\) identifies the blowup of \(V_5\) along
\(C\) with the blowup of \(Q^3\) along a twisted cubic \(F\).
The exceptional ruling over \(F\) parametrizes the neighbouring
lines on \(V_5\). Its intersection with the divisor over \(C\)
gives the double cover \(F\to C\) recording the mark
\cite[Lemma~1.1 and Corollary~1.2]{FurushimaNakayama}.

On the common blowup write \(G\) for the divisor over \(C\)
and \(G_F\) for the divisor over \(F\). The quadric hyperplane
pulls back to \(M-G\), with \(M\) denoting its own pullback
from \(V_5\). The canonical formulas give
\(-2M+G=-3(M-G)+G_F\), hence \(G_F\sim M-2G\).
Its pushforward is the swept cycle of class \(M\) with
multiplicity one. As \(M\cdot c_2(V_5)=12\), we get
\(\ch_2(V_5)\cdot M=-2\). The maps have smooth domains
because their \(M\)-degree is one. Thus \(\delta_F=0\) and
Lemma~\ref{lem:conic-determinant-degree} gives \(\theta_F=2\).
The double cover \(F\to C\) of rational curves has ramification
degree two. Hence \(\Delta_{\mathrm{ev}}\cdot C=2\), attaining
the upper bound in Proposition~\ref{prop:conic-ramification}.
The lower bound of four there requires \(H\) to generate the
Picard group. Here \(H=2M\).
Also \(Q_F=20\) and \(w=4\) give \(\eta=-1\).
\end{remark}

\begin{corollary}[Weakly \(2\)-Fano varieties]
Let \(X\) be a smooth Fano variety of dimension at least two
and Picard number one with \(\ch_2(X)\cdot S\geq0\) for every
integral surface \(S\subset X\). It admits no covering family
of free embedded anticanonical conics.
\end{corollary}

\begin{proof}
The estimate
forces \(\Delta_{\mathrm{ev}}\cdot C=0\). Since every nonzero
effective divisor meets \(C\) in Picard number one, this forces
\(\Delta_{\mathrm{ev}}=0\) and hence \(d_{\mathrm{ev}}=1\)
by purity. The tangent lines of the unique general sheet
define an algebraic rank-one foliation tangent to the
general conic, contrary to Lemma~\ref{lem:foliation-Picard-one}.
\end{proof}

\Needspace{23\baselineskip}
\section{Proof of the rank-one recognition theorem}\label{sec:proof-rigidity}

\begin{mainproof}{Theorem}{thm:rigidity}
Let \(X\) be a connected compact K\"ahler fourfold with \(b_4(X)=1\)
and \(\kappa(X)<4\). By Proposition~\ref{prop:numerical-alternatives},
\(X\) is projective and either \(K_X\) or \(-K_X\) is ample.
The Kodaira-dimension assumption forces the anticanonical
case. For \(H=-K_X\), the possibilities are \(H^4=625\) and
\(H^4=225\). In the first case
Proposition~\ref{prop:numerical-alternatives} identifies \(X\)
with \(\PP^4\).

Suppose \(H^4=225\). With \(h=c_1(H)\), we have
\(\Pic(X)=\Z H\) and \(\ch_2(X)=-h^2/6\) by
Proposition~\ref{prop:volume225-package}.
Propositions~\ref{prop:covering-conics} and~\ref{prop:embedded-conics}
give a covering family whose general member is a free embedded
conic. Fix one general member \(C\) of this family for both
estimates, as in Sections~\ref{subsec:test-conic}
and~\ref{subsec:residual-components} and
Lemmas~\ref{lem:conic-normal-span} and~\ref{lem:conic-fourth-order}. In both estimates
\(\Sigma=\sum_i(f_i)_*[S_i]\) and \(Q=H^2\cdot\Sigma\)
come from the residual families over \(C\), as in
\eqref{eq:marked-swept-cycle}. Write \(\delta_{\mathrm{res}}\)
for their weighted sum of nodes.

The incidence bound of Proposition~\ref{prop:conic-incidence-degree}
gives \(Q=15r\) with \(r\in\{1,2,3\}\). The congruence of
Proposition~\ref{prop:conic-ramification} now gives
\(\delta_{\mathrm{res}}\equiv -15r\equiv r\pmod4\).
Since \(\delta_{\mathrm{res}}\) is nonnegative and \(1\leq r\leq3\),
it follows that \(\delta_{\mathrm{res}}\geq r\).

The marked evaluation has degree at least three by
Lemma~\ref{lem:evaluation-degree}. Since \(\Pic(X)=\Z H\),
Proposition~\ref{prop:conic-ramification} bounds the trace
discriminant from below by four along \(C\). Its upper bound,
using \(\ch_2(X)=-h^2/6\), gives the incompatible inequalities
\[
  4\leq\Delta_{\mathrm{ev}}\cdot C
    \leq\frac{Q}{6}-\frac32\delta_{\mathrm{res}}
    \leq\frac{15r}{6}-\frac{3r}{2}=r\leq3 .
\]
Thus the volume-\(225\) case is impossible and \(X\simeq\PP^4\).
\end{mainproof}

\section{Recognition in projective eight-space}
\label{sec:embedding}

Yang used the self-intersection of the normal bundle to study
simply connected fourfolds with the rational homology of
\(\PP^4\) embedded in \(\PP^8\) \cite[\S1.4]{Yang}.
We use the same self-intersection formula under \(b_4=1\).
At \(c_1(T_X)^4=225\), positivity of the normal bundle first
fixes the hyperplane class. At \(c_1(T_X)^4=625\), the
Chern classes of a compact ball quotient give an obstruction
for the ample-canonical sign. Once the variety is recognized,
the secant variety determines which linear systems can embed
it in \(\PP^8\).

\begin{mainproof}{Theorem}{thm:embedding}
Let \(X\) be a connected compact K\"ahler fourfold with
\(b_4(X)=1\), and let \(i:X\hookrightarrow\PP^8\) be a
holomorphic embedding. Write
\(h=c_1(i^*\OO_{\PP^8}(1))\) and \(d_h=\int_Xh^4\).
By Proposition~\ref{prop:numerical-alternatives}, the fourth
power of \(c_1(T_X)\) is \(225\) or \(625\), and either
\(K_X\) or \(-K_X\) is ample.

The Euler sequence and the tangent sequence give
\(c(N)=(1+h)^9/c(T_X)\) for \(N=N_{X/\PP^8}\).
If \(h_{\mathrm{amb}}\) is the ambient hyperplane class, then
\([X]=d_h h_{\mathrm{amb}}^4\) and \(i^*[X]=c_4(N)\)
by self-intersection. Integrating gives
\begin{equation}\label{eq:eight-space-normal}
 d_h^2=\int_Xc_4(N)
      =\int_X\left[\frac{(1+h)^9}{c(T_X)}\right]_4 ,
\end{equation}
where \([-]_4\) denotes the term of complex codimension four.

\smallskip
\noindent\emph{Fourth power \(225\).}
Let \(a\) be the first Chern class of the ample one of
\(K_X\) and \(-K_X\), so \(c_1(T_X)=\varepsilon a\) for
\(\varepsilon\in\{1,-1\}\). The numerical alternatives give
\(c_2(X)=2a^2/3\) in rational cohomology. Since \(a\) is
primitive modulo torsion, \(h=ma\) there for an integer
\(m\geq1\).

The normal bundle is generated by global sections as a
quotient of \(T_{\PP^8}|_X\). The Schur classes
\(c_2(N)^2-c_1(N)c_3(N)\) and \(c_1(N)c_3(N)-c_4(N)\)
pull back from Schubert classes under its classifying map.
Their degrees are nonnegative by taking general translates,
so \(\int_Xc_4(N)\leq\int_Xc_2(N)^2\).
Expanding \(c(N)\) to degree two gives
\[
       c_2(N)=\bigl(36m^2-9\varepsilon m+\tfrac13\bigr)a^2 .
\]
The coefficient is positive for \(m\geq1\). Substituting
\(d_h=225m^4\) in \eqref{eq:eight-space-normal} and taking
square roots gives
\[
                 15m^4\leq36m^2-9\varepsilon m+\tfrac13 .
\]
For \(m\geq2\) the left-hand side is at least \(60m^2\),
whereas the right-hand side is at most \(36m^2+9m+1/3<60m^2\).
Thus \(h=a\) in rational cohomology.

Put \(b=b_3(X)\) and \(s_j=[c(T_X)^{-1}]_j\).
The Chern numbers of Proposition~\ref{prop:numerical-alternatives}
give
\[
  s_1=-\varepsilon a,\qquad s_2=\tfrac13a^2,\qquad
  \int_X as_3=\varepsilon(25+2b),\qquad
  \int_X s_4=-30-2b .
\]
Here the last two identities use
\(\int_X c_1c_3=50-2b\) and \(\int_Xc_4=5-2b\),
so \(b_3\) is still allowed to vary. The right-hand side of
\eqref{eq:eight-space-normal} at \(h=a\) is
\[
  126\cdot225+84\int_X a^3s_1+36\int_X a^2s_2
             +9\int_Xas_3+\int_Xs_4
       =31020-18675\varepsilon+(18\varepsilon-2)b .
\]
Equating this to \(225^2\) gives \(16b=38280\) for
\(\varepsilon=1\) and \(20b=-930\) for \(\varepsilon=-1\).
The first contradicts integrality of \(b\), and the second
contradicts its nonnegativity.

\smallskip
\noindent\emph{Fourth power \(625\).}
If \(-K_X\) is ample, Proposition~\ref{prop:numerical-alternatives}
identifies \(X\) with \(\PP^4\). If \(K_X\) is ample, the same
proposition gives a compact ball quotient. Write \(k=c_1(K_X)\)
and \(w=k/5\). Hirzebruch proportionality with the compact dual
\(\PP^4\) gives \(c(T_X)=(1-w)^5\) through degree four in
rational cohomology \cite{HirzebruchProportionality}.
Indeed, the even cohomology is generated by \(w\) and the
ratios \(\int_Xc_j(T_X)c_1(T_X)^{4-j}/\int_Xc_1(T_X)^4\)
determine the coefficients of \(w^j\).

Let \(a_0\) be the positive generator of the free part of
\(H^2(X,\Z)\). If \(k=ra_0\) modulo torsion, then
\(r^2\mid25\), since \(k^2=25u\) in the middle lattice.
Thus \(r=1\) or \(5\). If \(h=ma_0\) modulo torsion,
then \(h=tw\) in rational cohomology with \(t=5m/r\) a
positive integer. As \(\int_Xw^4=1\),
\eqref{eq:eight-space-normal} divided by \(t^4\) reads
\[
 t^4=126+\frac{420}{t}+\frac{540}{t^2}
              +\frac{315}{t^3}+\frac{70}{t^4}.
\]
The left-hand side increases for \(t>0\) and the right-hand
side decreases. At \(t=4\) the left-hand side is smaller
and at \(t=5\) it is larger. Hence no integer \(t\) works.

\smallskip
\noindent\emph{The embeddings of \(\PP^4\) and the bound in
dimension nine.}
We have proved \(X\simeq\PP^4\). Write \(i^*\OO_{\PP^8}(1)\)
as \(\OO_{\PP^4}(e)\), with \(e\geq1\). The defining linear
system makes \(i\) a projection of the complete Veronese
embedding onto its image span \(\PP^s\), \(s\leq8\).
A linear projection is a closed embedding exactly when its
centre misses the secant variety. The secant variety includes
tangent lines, and this criterion is precisely separation
of pairs of points and tangent directions.

For \(e\geq2\), let \(V=\C^5\). The map
\((x,y)\mapsto x^e+y^e\) has image closure the affine cone
over the secant variety. Its differential at independent
\(x,y\) has image \(x^{e-1}V+y^{e-1}V\).
For \(e\geq3\), the two summands meet trivially because an
element in their intersection would be divisible by
\(x^{e-1}y^{e-1}\) of degree greater than \(e\). The
affine differential has generic rank ten, so the projective
secant variety has dimension nine. By the projective dimension
theorem, every centre projecting to \(\PP^s\) with \(s\leq8\)
meets it. For \(e=2\) the summands meet in the line
\(\C xy\), giving a secant variety of dimension eight in
\(\PP^{14}\). A general \(5\)-plane misses it and every
linear space of dimension at least six meets it. This gives
exactly the projections with \(s=8\). For \(e=1\) the image
is a linear \(\PP^4\).

Finally, any very ample embedding of a smooth fourfold in
\(\PP^N\) has secant variety of dimension at most nine, by
counting pairs of points and the point on their secant line.
If \(N>9\), a general centre of dimension \(N-10\) misses
it and projects the fourfold isomorphically into \(\PP^9\).
The recognition just proved excludes an embedding in
\(\PP^8\) for every other fourfold in the theorem, so nine
is the minimum.
\end{mainproof}

The two recognition theorems also determine the ambient variety
when the fourfold is the zero scheme of a regular section
of an ample bundle. The key is that the restriction of the
determinant of the bundle to a line in the zero scheme
gives the ambient index bound.

\begin{corollary}[The linear zero locus]\label{cor:linear-zero-locus}
Let \(Y\) be a smooth connected projective variety of dimension
\(4+r\), and let \(E\) be an ample vector bundle of rank \(r\geq1\)
on \(Y\). Suppose \(X\) is the nonempty smooth zero scheme of
a regular section of \(E\), with \(b_4(X)=1\).
If \(\kappa(X)<4\) or if \(X\) embeds holomorphically in \(\PP^8\),
then
\[
 (Y,E,X)\simeq
 \bigl(\PP^{4+r},\OO_{\PP^{4+r}}(1)^{\oplus r},\PP^4_{\mathrm{lin}}\bigr).
\]
\end{corollary}

\begin{proof}
Sommese's integral Lefschetz theorem
\cite[Proposition~1.16]{Sommese1978} gives
\(H^j(Y,X;\Z)=0\) for \(j\leq4\). Thus \(X\) is connected,
and Theorem~\ref{thm:rigidity} or Theorem~\ref{thm:embedding}
gives \(X\simeq\PP^4\). The same vanishing makes restriction
an isomorphism in integral cohomology through degree three.
Hodge decomposition and the exponential sequence therefore
identify \(\Pic(Y)\) with \(\Pic(X)\). The generator \(A\)
restricting to \(\OO_X(1)\) is ample, since an ample line
bundle on \(Y\) is a positive power of \(A\).

Write \(\det E=A^{\otimes a}\). On a line in \(X\) the
restriction of \(E\) splits as a sum of \(r\) positive-degree
line bundles, so \(a\geq r\). Adjunction and the restriction
isomorphism give \(-K_Y=(5+a)A\) in additive notation.
The index bound is \(5+a\leq(4+r)+1\), so equality holds.
The equality case gives \(Y\simeq\PP^{4+r}\) and
\(A\simeq\OO(1)\) \cite{KobayashiOchiai1973}.
The embedding of \(X\) in \(Y\) is linear because
\(A|_X\simeq\OO_{\PP^4}(1)\).

Ampleness and \(\det E=\OO_Y(r)\) give splitting type
\((1,\ldots,1)\) on every line in \(Y\).
Blow up one point of \(Y\). Projection from that point
makes the blowup a \(\PP^1\)-bundle over \(\PP^{3+r}\), whose
fibres map isomorphically to the lines through the point.
The pullback of \(E(-1)\) is trivial on every fibre, so
cohomology and base change identify it with the pullback
of a bundle on the base. The exceptional divisor is a
section of the \(\PP^1\)-bundle and is mapped to the chosen
point in \(Y\). Restriction to it shows that the bundle on
the base is trivial. Pushing forward by the blowdown gives
\(E(-1)\simeq\OO_Y^{\oplus r}\).
\end{proof}

\section{The geometric census}\label{sec:census}

For a smooth Fano fourfold, \(b_2=\rho\), and hard Lefschetz
gives \(h^{2,2}\geq\rho\). Thus \(b_4=b_2\) implies
\(h^{2,2}=\rho\). The contraction analysis starts from this
Hodge equality and gives the Picard number bound and the possible
rays in Picard number two. We impose \(b_4=b_2\) when
identifying the Picard-number-two models in
Section~\ref{subsec:rank-two-models}. Section~\ref{sec:hodge}
uses the earlier contraction results to deduce \(b_4=b_2\)
from the Hodge equality in Picard number at least two.

For a smooth projective fourfold \(W\) with \(h^{2,2}(W)=\rho(W)\),
write \(V(W)=H^4(W,\R)\cap H^{2,2}(W)\). Multiplication by
an ample class \(\ell\) maps the real divisor space
isomorphically onto \(V(W)\) by hard Lefschetz and the
dimension equality. The Hodge--Riemann relations give
signature \((1,\rho(W)-1)\) for the intersection pairing
on \(V(W)\). Thus a positive vector has negative definite
orthogonal complement, and any totally isotropic subspace
has dimension at most one. Pullbacks from the contraction
base give the vectors to which we apply these constraints.

\subsection{The intersection form and contractions}

\begin{lemma}[Surface fibres]\label{lem:census-surface-fibres}
Let \(f:W\to Z\) be a projective birational morphism from a smooth
projective fourfold to a normal projective variety. Suppose
\(h^{2,2}(W)=\rho(W)\) and that every exceptional divisor maps
onto a surface. Then every fibre has dimension at most one.
\end{lemma}

\begin{proof}
The positive-dimensional fibres lie over a locus of dimension
at most two since the target is normal and \(f\) is birational.
A curve of two-dimensional fibres would give an exceptional
divisor mapping to a curve. A three-dimensional fibre would
give one mapping to a point. Thus the locus of fibres of
dimension at least two is finite and \(f\) is semismall.

Suppose \(S\) is a surface component of one of these fibres.
The semismall intersection form on the surface components
over a point is positive definite in dimension four
\cite[Theorem~2.4.1]{deCataldoMigliorini}, so \([S]^2>0\).
On the other hand, the square \(h^2\) of an ample pullback
from \(Z\) has positive square since \(f\) is birational.
As \(S\) is contracted, \([S]\) is perpendicular to \(h^2\).
The signature of \(V(W)\) then gives \([S]^2<0\), a
contradiction.
\end{proof}

\begin{lemma}\label{lem:census-contractions}
Let \(X\) be a smooth Fano fourfold with \(h^{2,2}(X)=\rho(X)\).
\begin{enumerate}
\item There is no contraction onto a surface. A contraction onto a
      threefold has target of Picard number one. If elementary, it is
      a flat conic bundle over a smooth Fano threefold.
\item A birational elementary contraction sends a prime divisor
      to a point or is the blowup of a smooth surface in a smooth
      fourfold.
\item If \(\rho(X)\geq3\), some elementary contraction is a
      blowup along a smooth surface.
\item If \(\rho(X)=2\) and no elementary contraction is a
      blowup along a smooth surface,
      at least one ray gives a conic bundle.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Fibre type (1).}
Let \(f\) be a contraction, put \(h=f^*A\) for an ample
class \(A\) on the target, and let \(\ell\) be ample on \(X\).
If the target is a surface then \(h^3=0\) and \(h^2\ell^2>0\).
Thus the nonzero isotropic vector \(h^2\) is perpendicular
to the positive vector \(h\ell\), which the signature of
\(V(X)\) forbids.

If the target \(B\) is a threefold, the classes \(hf^*D\)
for \(D\) a divisor class on \(B\) span a totally isotropic
space because the product of four divisor classes on \(B\)
is zero. To see that \(D\mapsto hf^*D\) is injective, suppose
\(hf^*D=0\). Pairing with \(\ell f^*D'\) and using the projection
formula gives \(ADD'=0\) for every \(D'\), since \(\ell\)
has positive degree on the general fibre. Given a curve in \(B\),
take an integral divisor in \(|mA|\) through it for \(m\) large,
and resolve that divisor. The pullback of \(D\) to the resolution
has square zero and is perpendicular to the nef and big
pullback of \(A\). The surface Hodge index theorem makes the
pullback of \(D\) numerically trivial. Testing a curve on the
resolution dominating the chosen curve gives degree zero on
that curve in \(B\). This proves injectivity and hence
\(\rho(B)=1\).

If \(f\) is elementary in this case, then \(\rho(X)=2\).
The classes \(h^2,h\ell\) span \(V(X)\), since \(h^4=0\)
and \(h^3\ell>0\). A surface in a fibre would have a nonzero
class perpendicular to both, by contraction and its positive
degree against \(\ell^2\). Hence all fibres are curves.
Ando's theorem gives a flat conic bundle with smooth base
\cite[Theorem~3.1]{Ando}. The base is rationally connected
as an image of \(X\), so \(-K_B\) has positive degree on
a very free curve and is ample by \(\rho(B)=1\).

\emph{Birational contractions (2).}
For a birational elementary contraction \(h^2\) has positive
square. By the negativity lemma, a divisorial contraction
has a unique exceptional prime \(E\), negative on the ray,
and every contracted curve lies in \(E\). If \(E\) maps
onto a curve, the class \(hE\) is represented by a nonzero
effective surface cycle. It is isotropic and perpendicular
to \(h^2\), since two ample pullbacks already have zero
product on \(E\). This leaves a point or a surface as the
image of \(E\).

Lemma~\ref{lem:census-surface-fibres} applies to a small
contraction and to the surface-image divisorial case, and
gives fibres of dimension at most one. A small contraction
then has \(\dim\operatorname{Exc}(f)+\dim F\leq2+1\)
for a positive-dimensional fibre \(F\). The fibre locus
inequality makes this sum at least \(4\) for a \(K_X\)-negative
ray \cite{Wisniewski}. This rules out the small contraction.
In the divisorial case with surface image, Ando's theorem
now identifies the morphism as the blowup of a smooth
surface in a smooth fourfold \cite[Theorem~2.3]{Ando}.

\emph{Picard number at least three (3).}
A contraction onto a curve has target \(\PP^1\), by rational
connectedness. Hence for \(\rho(X)\geq3\) every elementary
contraction is birational. If all rays contracted divisors
to points, those divisors would be pairwise disjoint.
Any curve in the intersection of two of them would belong
to both rays. Write \([\ell^3]=\sum_j a_j[R_j]\) with \(a_j\geq0\),
using the description of the cone of curves. Each divisor \(E_i\)
has negative degree on its own ray and degree zero on the
others, giving \(E_i\cdot\ell^3=a_iE_i\cdot R_i\leq0\).
This contradicts the positivity of \(E_i\cdot\ell^3\). Thus a surface
blowup occurs in Picard number at least three.

\emph{Picard number two (4).}
We call a contraction onto \(\PP^1\) a pencil and a divisorial
contraction with point image a point blowdown.
The product map of the two contractions is
finite onto its image, since a curve in a common fibre
would lie in both rays. Two pencils would have
product target of dimension two. A pencil and a divisorial
contraction to a point would map its exceptional divisor
into a curve under the product map. Both pairs contradict
finiteness. Two point blowdowns are excluded by the same
disjointness argument as above. Thus if there is no
surface blowdown one of the rays gives a conic bundle.
\end{proof}

\begin{lemma}\label{lem:census-centre}
Suppose \(X\) is a smooth Fano fourfold with \(h^{2,2}(X)=\rho(X)\)
and \(X=\Bl_S Y\), with \(Y\) a smooth projective fourfold and
\(S\) a smooth connected surface. Then \(Y\) is Fano, \(h^{2,2}(Y)=\rho(Y)\),
and
\[
 b_2(S)=1,\quad q(S)=p_g(S)=0,\quad K_S^2=9,\qquad
 h^{3,1}(X)=h^{3,1}(Y).
\]
The centre \(S\) is \(\PP^2\) or a fake projective plane.
\end{lemma}

\begin{proof}
The blowup formula gives
\[
 h^{2,2}(Y)+h^{1,1}(S)=\rho(Y)+1,\qquad
 h^{3,1}(X)=h^{3,1}(Y)+p_g(S).
\]
Since \(h^{2,2}(Y)\ge\rho(Y)\) and \(h^{1,1}(S)\ge1\), the first
identity gives equality in both inequalities.

Let \(f:X\to Y\) denote the blowup, \(E\) its exceptional divisor,
and \(D=-K_Y\). Fix an ample class \(A\) on \(Y\), and write
\(D|_S\equiv cA|_S\). For small \(\epsilon>0\), the class
\(-K_X-\epsilon f^*A\) is ample. On the strict transform of any
curve outside \(S\) we can also add \(E\), which has nonnegative
degree there. Thus \(D-\epsilon A\) is positive on every curve
outside \(S\). If \(c\leq0\), the rational class \(M=D-cA\)
would be nef and would have degree zero exactly on curves
contained in \(S\). Its pullback is semiample by the base
point free theorem on the Fano variety \(X\). The sections of
its multiples descend because \(f_*\OO_X=\OO_Y\), so \(M\)
defines a contraction of \(Y\). This contraction is birational
with no exceptional divisor, since its positive-dimensional
fibres lie in \(S\). It sends all of \(S\) to a point since
\(M|_S\) is numerically trivial. The surface-fibre lemma
applies to \(Y\), which already satisfies \(h^{2,2}(Y)=\rho(Y)\),
and rules this out. Thus \(c>0\), and taking \(\epsilon<c\)
makes \(D-\epsilon A\) nef. It follows that \(D\) is ample.

For a nonzero holomorphic one-form \(\alpha\) on \(S\), the
class of \(\sqrt{-1}\alpha\wedge\bar\alpha\) is nonzero and
has square zero. The one-dimensional \((1,1)\)-space contains no
such class, so \(q(S)=0\).
The Euler characteristic and Noether's formula give
\(c_2(S)=3+2p_g(S)\) and \(K_S^2=9+10p_g(S)\).
If \(p_g(S)>0\), then the effective class \(K_S\) is ample
because \(\rho(S)=1\) and \(K_S^2>0\). The
Bogomolov--Miyaoka--Yau inequality would give
\(9+10p_g(S)\le9+6p_g(S)\). Thus \(p_g(S)=0\),
so \(b_2(S)=h^{1,1}(S)=1\) and the blowup preserves
\(h^{3,1}\).
If \(K_S\) is ample, then \(S\) has the Betti numbers of \(\PP^2\)
and is a fake projective plane. The other sign gives a smooth
del Pezzo surface of degree nine, hence \(\PP^2\).
\end{proof}

\subsection{Surface blowups and Picard number three}

Let \(W\) be a smooth projective fourfold and \(S\subset W\)
a smooth surface of Picard number one. If \(\Bl_S W\) is
Fano, every smooth curve \(C\not\subset S\) satisfies
\begin{equation}\label{eq:census-avoidance}
 0<(-K_{\Bl_S W})\cdot\widetilde C
   =(-K_W)\cdot C-\operatorname{length}(C\cap S).
\end{equation}
The equality follows by restricting the ideal of \(S\) to the
smooth curve. If \(p:W\to B\) has fibres of dimension at most one,
then \(p|_S\) is finite onto a surface. Indeed, the pullback of an
ample class on \(B\) is nonzero and nef on \(S\), hence ample.
In particular, a fibre covered by smooth curves of
anticanonical degree one is disjoint from \(S\), by
\eqref{eq:census-avoidance}.

\begin{lemma}\label{lem:census-rank-three}
Let \(X\) be a smooth Fano fourfold with \(h^{2,2}(X)=\rho(X)=3\).
Then \(b_4(X)=3\), and
\[
 X\simeq X_a=\Bl_{\Pi}\PP_{\PP^3}
       \bigl(\OO\oplus\OO(a)\bigr),\qquad a\in\{0,2,3\},
\]
where \(\Pi\) is a plane in the section of the quotient onto \(\OO(a)\).
The full range of Fano presentations is \(-2\leq a\leq3\),
with \(X_a\simeq X_{1-a}\).
All three models are Fano. No Fano blowup of \(X\) along a smooth
surface of Picard number one exists.
\end{lemma}

\begin{proof}
\emph{The conic bundle on the blowdown.}
By Lemmas~\ref{lem:census-contractions} and \ref{lem:census-centre}
there is a surface blowup \(X=\Bl_S Y\), with \(Y\) Fano and
\(h^{2,2}(Y)=\rho(Y)=2\). The centre has \(b_2(S)=1\) and
\(K_S^2=9\). If \(Y\) were a smooth surface blowup of \(Z\)
along \(T\), the map from \(S\) to \(Z\) would be finite,
since the blowdown has fibres of dimension at most one.
The exceptional fibres are lines of degree one in \(Y\),
so \eqref{eq:census-avoidance} would make \(S\) disjoint
from the exceptional divisor. Its image in \(Z\) would
therefore be a surface disjoint from \(T\). This is
impossible since \(V(Z)\) is generated by an ample square
and both surface classes are positive multiples of it.

Thus no elementary contraction of \(Y\) is a blowup along a
smooth surface.
Lemma~\ref{lem:census-contractions} gives an elementary conic
bundle \(p:Y\to B\) over a smooth Picard-number-one Fano
threefold.

\emph{The centre as a divisor on the base.}
Each point of a singular conic lies on a smooth line of degree
one in \(Y\). Hence \(p(S)\) is a surface disjoint from the
discriminant. Any nonempty discriminant is an ample effective
divisor on the Picard-number-one base \(B\), so it would meet
\(p(S)\). Thus \(p\) is smooth. Its fibres have degree two, and
\eqref{eq:census-avoidance} shows that each has intersection
length at most one with \(S\). The finite morphism \(p|_S\)
is a closed immersion. The unit map
\(\OO_B\to(p|_S)_*\OO_S\) is surjective by Nakayama's lemma on
the fibres. We identify \(S\) with its image \(\Sigma\), a
smooth ample divisor in \(B\).

\emph{Further blowups and the middle Betti number.}
Over every point of \(\Sigma\), the composite \(X\to B\) has a
fibre whose support is the strict transform of the conic and the
exceptional line. Both have anticanonical degree one in \(X\).
A further Fano surface blowup of the stated kind would have
centre finite onto a surface in \(B\) disjoint from \(\Sigma\)
by \eqref{eq:census-avoidance}. But \(\Sigma\) is ample
on the Picard-number-one base \(B\), so it meets every surface
in \(B\). This proves the last assertion.
Also Leray--Hirsch for \(p\), using half the relative
anticanonical class as the fibre generator, gives
\(b_4(Y)=b_4(B)+b_2(B)=2\). The blowup adds one to \(b_4\).

\emph{The base and the centre.}
Write \(\Sigma\sim m A\) and \(-K_B=iA\) for the ample
generator \(A\) of \(\Pic(B)\), using the
\hyperref[par:fano-picard]{Fano Picard group calculation}. Riemann--Roch and Kodaira vanishing give
\(h^0(B,A)>0\), using \(A c_2(B)=24/i\).
If \(m\geq i\), a nonzero section of \((m-i)A\)
restricts nontrivially to \(K_\Sigma\), since the kernel is
\(H^0(B,-iA)=0\). Thus \(m<i\) by \(p_g(\Sigma)=0\).
Adjunction gives \(m(i-m)^2A^3=9\). At index two the left side
is at most five. At index three, \(B=Q^3\) and the two values
are eight and four. At index four, \(B=\PP^3\) and the three
values are nine, eight and three, in order of \(m\)
\cite{KobayashiOchiai1973,IskovskikhProkhorov}. Consequently
\(B=\PP^3\) and \(\Sigma\) is a plane.

\emph{Splitting on the base.}
The Brauer group of \(\PP^3\) vanishes, so \(Y=\PP_{\PP^3}(F)\)
for a rank-two bundle \(F\). The section over the plane gives
a line quotient of \(F|_\Pi\). Its kernel is a line bundle, and
the extension splits on \(\Pi\) by the vanishing of \(H^1\) of
line bundles there. The restriction sequence gives surjections
\(H^1(F(t-1))\to H^1(F(t))\) for all \(t\). Serre duality and
vanishing give \(H^1(F(t))=0\) for \(t\ll0\), so both summand
inclusions lift to \(\PP^3\). Their determinant is a nonzero
constant, since its restriction to \(\Pi\) is nowhere zero.
After twisting, \(F=\OO\oplus\OO(a)\) and the centre is in the
quotient section onto \(\OO(a)\).

\emph{The range of the twists.}
On \(Y\) the anticanonical class is \(2\xi+(4-a)h\), with
\(h\) pulled back from the base and \(\xi\) tautological.
On the section onto \(\OO(a)\), the exceptional divisor of
the blowup restricts to the plane class. The other section
is disjoint from the centre. Hence \(-K_X\) restricts to
\(\OO(3+a)\) and \(\OO(4-a)\) on the two proper transforms,
so \(-2\leq a\leq3\).

\emph{The equivalent presentations.}
Let \(t\) be a local
equation of the plane. The inclusion
\(\OO\oplus\OO(a-1)\hookrightarrow\OO\oplus\OO(a)\)
gives the fibre map \([x:y]\mapsto[x:ty]\) in the quotient
convention. Its graph blows up the ideal \((x,t)\) in the
first bundle and the ideal \((y',t)\) in the second, as seen
from the inverse \([x':y']\mapsto[tx':y']\). The new centre
lies in the section onto \(\OO\). Twisting and exchanging
summands puts it in the second quotient section again and
replaces \(a\) by \(1-a\). The six integers give the pairs
\(\{-2,3\}\), \(\{-1,2\}\), \(\{0,1\}\).

\emph{Ampleness on the graph.}
Let \(\xi,\xi'\) be the two tautological
classes on the graph before twisting, and let \(E\) be
the first exceptional divisor. The inclusion above restricts
the tautological quotient and vanishes along \(E\), giving
\(\xi'=\xi-E\). Thus
\(-K_{X_a}=\xi+\xi'+(4-a)h\). For \(a=2,3\) both bundles are
globally generated. Adding any positive rational multiple of
the base hyperplane to either tautological class gives an ample
class, using the projective bundle embedding into the product
of the base and the projective space of sections. Divide the
positive base contribution between the two terms and restrict
their sum to the graph. For \(a=0\) use \(\xi'+h\) on the second
bundle and divide the remaining \(3h\) in the same way.
Thus all three blowups are Fano, and their cohomological dimensions
follow from the projective bundle and blowup formulas.
\end{proof}

\begin{corollary}\label{lem:census-rank-bound}
If \(X\) is a smooth Fano fourfold with \(h^{2,2}(X)=\rho(X)\),
then \(\rho(X)\le3\).
\end{corollary}

\begin{proof}
If \(\rho(X)\ge4\), successive surface blowdowns in
Lemmas~\ref{lem:census-contractions} and \ref{lem:census-centre}
give a Fano blowup of a model of Picard number three along a
surface of Picard number one. Lemma~\ref{lem:census-rank-three} excludes it.
\end{proof}

\subsection{Conic contractions in Picard number two}

For a conic bundle with \(h^{2,2}(X)=\rho(X)=2\), the
determinant of the fibrewise conic equation gives a
discriminant divisor on the base and suggests a choice
of divisor basis. The Hilbert polynomial of an ample pullback
is computed on the base, which determines \(c_2(X)\) in
\(V(X)\). The Todd--signature identity
\eqref{eq:todd-signature}, used in Section~\ref{sec:numerical}
for \(b_4=1\), now constrains the discriminant and the
intersection data of a second conic contraction.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:census-conic-numbers}
Let \(p:X\to B\) be an elementary conic bundle with \(X\)
a smooth Fano fourfold and \(h^{2,2}(X)=\rho(X)=2\).
Its base \(B\) is a smooth Fano threefold of Picard number one.
Write \(-K_B=iH\) for the ample generator \(H\), \(d=H^3\),
and \(\Delta_p\sim4aH\) for the determinant discriminant,
where \(4a\) is a nonnegative integer. Set \(h=p^*H\),
\(s=-K_{X/B}+ah\), and \(L=-K_X\).
Then \(h^2,hs\) form a basis of \(V(X)\) and \(s^2=kh^2\)
for some \(k\in\Q\). With \(F=p_*\omega_{X/B}^{-1}\),
\begin{equation}\label{eq:census-conic-integrality}
 Hc_2(F)=d(5a^2-k).
\end{equation}
Moreover,
\begin{equation}\label{eq:census-sign}
 -6h^{3,1}(X)=4a\left(\frac{48}{i}
                      +d(10a^2-i^2+6k)\right).
\end{equation}
For \(a>0\), this gives
\(\frac{48}{i}+d(10a^2-i^2+6k)\leq0\).
If \(p\) has a singular fibre then \(k<0\), and the product of
any two nonzero real divisor classes is nonzero.
\end{lemma}

\begin{proof}
\emph{The shifted relative class.}
The relative anticanonical embedding realizes \(X\) in
\(\PP_B(F)\), with \(\xi|_X=-K_{X/B}\) for the tautological
class \(\xi\). Adjunction gives hypersurface class
\(2\xi-c_1(F)\). The quadratic has determinant of class
\(-c_1(F)=4aH\) \cite[Theorem~3.2 and \S3.3]{ProkhorovConic}.
The shift \(s=\xi|_X+ah\) makes the second pushforward zero.
Indeed, multiplying by \(2\xi-c_1(F)\) in the projective
bundle gives
\[
 p_*s=2,\qquad p_*s^2=0,\qquad p_*s^3=10a^2H^2-2c_2(F).
\]
The classes \(h^2,hs\) form a basis since \(h^4=0\) and
\(h^3s=2d\). Also \(h^2s^2=0\), so the coefficient of \(hs\)
in \(s^2\) is zero. Pushing forward the resulting relation
\(s^3=kh^2s\) gives \eqref{eq:census-conic-integrality}.

\smallskip
\noindent\emph{The Todd--signature calculation.}
As \(Rp_*\OO_X=\OO_B\), Riemann--Roch gives
\(\chi(X,mh)=\chi(B,mH)\). The quadratic coefficients are
\(h^2(L^2+c_2(X))/24\) and \(id/4\), and the linear
coefficients are \(hLc_2(X)/24\) and \((i^2d+24/i)/12\).
Here \(Hc_2(B)=24/i\) follows from \(\chi(\OO_B)=1\).
Equating these coefficients gives
\[
 h^2(L^2+c_2(X))=6id,\qquad
 hLc_2(X)=2i^2d+48/i .
\]
Write \(b=i-a\), so \(L=s+bh\). Solving the two equations in the
basis \(h^2,hs\) gives
\[
 c_2(X)=\alpha h^2+\beta hs,\qquad
 \alpha=\frac{24}{id}-ia+2a^2,\qquad \beta=i+2a .
\]
Using \(s^2=kh^2\), the three numbers in the
Todd--signature identity are
\[
 \begin{aligned}
  L^4&=8bd(k+b^2),\\
  L^2c_2(X)&=2d\bigl(\beta(k+b^2)+2b\alpha\bigr),\\
  c_2(X)^2&=4d\alpha\beta .
 \end{aligned}
\]
The real \((2,2)\)-space has signature \((1,1)\).
The primitive \((3,1)\) and \((1,3)\) classes contribute
negatively by Hodge--Riemann. Thus the full signature is
\(-2h^{3,1}(X)\). Since \(\chi(X,\OO_X)=1\), the Todd--signature
identity reads \(-L^4+4L^2c_2(X)+3c_2(X)^2=672-6h^{3,1}(X)\).
Substitution gives \eqref{eq:census-sign}.

\smallskip
\noindent\emph{The sign for a singular conic bundle.}
Suppose \(a>0\) and \(k\geq0\). Equation~\eqref{eq:census-sign}
requires \(i^3d>48\). The threefold list gives \(d\leq22\)
for \(i=1\), \(d\leq5\) for \(i=2\), and
\((i,d)=(3,2),(4,1)\) for \(Q^3,\PP^3\), respectively
\cite{IskovskikhProkhorov,KPNodal}.
For \(Q^3\) we get \(10a^2+6k\leq1\), so \(a=1/4\)
and \(0\leq k\leq1/16\). Then \(2(5a^2-k)\) lies in
\([1/2,5/8]\), contrary to \eqref{eq:census-conic-integrality}.
For \(\PP^3\) the bound is \(10a^2+6k\leq4\).
The two values \(a=1/4,1/2\) give
\[
 \begin{array}{c|c|c}
  a&\text{range of }5a^2-k&\text{integral value}\\ \hline
  1/4&[-1/4,5/16]&0\\
  1/2&[1,5/4]&1 .
 \end{array}
\]
Thus \(k=5/16\) or \(1/4\), respectively. The first
pair gives \(h^{3,1}(X)=1/4\) in \eqref{eq:census-sign}.
The second would give a quadric discriminant in \(\PP^3\).

Over each component of the rank-two locus of the discriminant,
the choice of a line of the singular conic is an \'etale
double cover. If it split, the closure of one choice of line
would give a divisor \(G\) on \(X\). At the node of a general
fibre, the equation is \(xy=t\), with \(t\) a parameter
transverse to the discriminant. Thus \(G\) meets the other
line with degree one. The two divisors sum over a neighbourhood
in the base to a pullback, so \(G\) has degree \(-1\) on its
own line. This is impossible since both lines have \(L\)-degree
one and lie on the same extremal ray. The double cover is
therefore connected over each component.

At a rank-two conic the form \(xy=t\) makes the discriminant
smooth. At a double line its determinant has no linear term
in the base parameters. A divisor of double lines would,
at a general point, give a relative equation
\(x^2+tq_t(y,z)=0\). A root of the binary quadratic \(q_0\)
would make the total space singular. Thus the discriminant
is generically rank two on each component and is reduced,
with smooth locus equal to the rank-two locus.
Every component of the smooth locus of a reduced quadric
surface in \(\PP^3\) is simply connected. A smooth quadric
is \(\PP^1\times\PP^1\), the smooth locus of a quadric cone
is a line bundle over \(\PP^1\), and the smooth locus of a
pair of planes is a pair of disjoint affine planes. This
rules out the required connected double cover.

Thus \(k<0\). Multiplication by \(uh+vs\) from the
divisor space with basis \(h,s\) to \(V(X)\) with basis
\(h^2,hs\) has determinant \(u^2-kv^2\). It is invertible
for every nonzero real divisor class.
\end{proof}

We will also need the integral divisor lattice. A line bundle
of degree zero on every component of every fibre descends
to the base. It is trivial on a smooth conic and on two
lines meeting in one point. On a double line, triviality
on the reduced line lifts to triviality because the nilpotent
ideal is \(\OO_{\PP^1}(-1)\) and has vanishing \(H^1\).
Cohomology and base change give a line bundle on the base,
and evaluation is an isomorphism on every fibre. In particular
\(h\) is primitive in \(\Pic(X)\). For a singular elementary
conic bundle, evaluation on a line of a singular fibre tests
the degree-zero kernel, since contracted curves lie on one
ray. Since \(L\) has degree one on that line,
\begin{equation}\label{eq:conic-picard-basis}
                \Pic(X)=\Z L\oplus\Z h
        \qquad\text{for a singular elementary conic bundle.}
\end{equation}

\begin{lemma}\label{lem:census-two-conics}
Let \(X\) be a smooth Fano fourfold with
\(h^{2,2}(X)=\rho(X)=2\) admitting an elementary conic
bundle. If one ray gives a singular conic bundle, the other
ray is a surface blowdown or a smooth conic bundle.
If both rays give conic bundles \(p_1,p_2\), order them so
that \(p_2\) is smooth. The possibilities are
\[
\begin{array}{c|c|c|c}
 B_1&B_2&\Delta_{p_1}&L\\ \hline
 Q^3&\PP^3&0&2h_1+2h_2\\
 Q^3&Q^3&2H_1&2h_1+h_2\\
 \PP^3&V_4&4H_1&2h_1+h_2 .
\end{array}
\]
Here \(H_j\) is the ample generator on \(B_j\),
\(h_j=p_j^*H_j\), \(L=-K_X\), and \(V_4\) is a smooth
intersection of two quadrics in \(\PP^5\).
\end{lemma}

\begin{proof}
When one ray gives a singular conic bundle, the last
assertion of Lemma~\ref{lem:census-conic-numbers} rules
out a pencil, whose pullback from the curve has square
zero, and a point blowdown, for which the exceptional
divisor annihilates the ample pullback from the target.
It remains to analyze the case of two conic contractions.

\smallskip
\noindent\emph{Relations between the two fibrations.}
Use subscripts on the data of Lemma~\ref{lem:census-conic-numbers}.
Write \(2u\) for the degree of \(h_2\) on a \(p_1\)-fibre
and \(2v\) for the degree of \(h_1\) on a \(p_2\)-fibre.
Since \(L\) has degree two on either smooth fibre, evaluating
on both rays gives
\[
 h_2=uL-(u/v)h_1=u s_1+t_1h_1,\qquad
 t_1=u(i_1-a_1)-u/v,
\]
and the symmetric formulas. Put \(P=h_1^3h_2=2u d_1\),
\(Q=h_1h_2^3=2v d_2\), and \(C=h_1^2h_2^2\).
Nef log concavity gives \(C^2\geq PQ>0\).
Expanding with \(s_1^2=k_1h_1^2\) and its symmetric relation
gives
\[
 C=2Pt_1=2Qt_2,\qquad
 h_2^4=8d_1ut_1(u^2k_1+t_1^2)=0 .
\]
Thus \(t_1,t_2>0\). Expanding \(Q\) and using \(h_2^4=0\)
now gives \(Q=2Pt_1^2\). In particular,
\begin{equation}\label{eq:census-ray-ratios}
 t_1,t_2>0,\qquad t_1t_2=\tfrac12,\qquad
 Q/P=2t_1^2,\qquad u^2k_1=-t_1^2 .
\end{equation}

\smallskip
\noindent\emph{At least one singular conic bundle.}
Suppose \(a_1>0\). The integral basis \((L,h_1)\) and
primitivity of \(h_2\) give \(h_2=nL-bh_1\) with coprime
positive integers \(n=u\) and \(b=u/v\).
On a \(p_2\)-fibre this relation gives \(2bv=2n\), so
\(b\mid2\). If \(p_2\) is singular, a line of a singular
fibre gives \(b\mid n\), hence \(b=1\).

Set \(x=ni_1\) and \(t=t_1\). We have \(na_1=x-b-t>0\)
and \(n^2k_1=-t^2\). Multiplying the inequality from
\eqref{eq:census-sign} by \(n^2/d_1\) and substituting gives
\begin{equation}\label{eq:census-ray-inequality}
 0\geq\frac{48x^2}{i_1^3d_1}
       +9x^2-20(b+t)x+10(b+t)^2-6t^2 .
\end{equation}
If both bundles are singular, the integral bases from both
rays give \(4t_1,4t_2\in\Z_{>0}\). Their product is eight
by \eqref{eq:census-ray-ratios}, so order them with
\(t\leq1/2\). If \(p_2\) is smooth and \(b=1\), then
\(v=n\) and \(t_2=ni_2-1\) is a positive integer. Again
\(t\leq1/2\).

For \(b=1\) we have \(x>b+t>1\), so \(x\geq2\).
The right side of \eqref{eq:census-ray-inequality} decreases
with \(t\) on \(0<t\leq1/2\). Using \(i_1^3d_1\leq64\)
and taking \(t=1/2\) therefore bounds it below by
\[
   \frac{39}{4}x^2-30x+21
     =(x-2)\left(\frac{39}{4}x-\frac{21}{2}\right).
\]
Equality requires \(x=2\) and \(i_1^3d_1=64\).
The latter requires \(i_1=4\), which contradicts \(x=ni_1=2\).

It follows that \(b=2\) and \(p_2\) is smooth.
Now \(t_2=(ni_2-1)/2\), so \(t=1/(ni_2-1)\).
Also \(4t\in\Z\) from \(t=n(i_1-a_1)-2\), so
\(t=1/4,1/2,1\). The lower bounds in
\eqref{eq:census-ray-inequality}, using \(i_1^3d_1\leq64\),
are
\[
 \begin{array}{c|c|c}
  t&\text{lower bound}&\text{range from }x>2+t\\ \hline
  1/4&39x^2/4-45x+201/4&x\geq3\\
  1/2&39x^2/4-50x+61&x\geq3\\
  1&39x^2/4-60x+84&x\geq4 .
 \end{array}
\]
Each bound increases on its indicated range. The first is
positive at \(x=3\). The second forces \(x=3\), and the
exact inequality then gives \(432/(i_1^3d_1)\leq8\).
Thus \(i_1^3d_1\geq54\), \(i_1\mid3\), and \(B_1=Q^3\)
with \(n=1\). The last forces \(x=4\) with equality in the
volume bound, so \(B_1=\PP^3\) with \(n=1\).
In both cases \(i_2=1+1/t\), \(d_2=2bt^2d_1\), and
\(4a_1=4(x-b-t)\). These are the second and third rows.

\smallskip
\noindent\emph{Two smooth conic bundles.}
When \(a_1=a_2=0\), the relation \(t_1t_2=1/2\) reads
\[
                 (2vi_1-2)(2ui_2-2)=2 .
\]
The factors are positive integers, so after ordering we
have \(2vi_1=3\), \(2ui_2=4\). Then \(t_1=u/(2v)\) and
\(d_2/d_1=u^3/(2v^3)\) by \eqref{eq:census-ray-ratios},
giving \((i_2^3d_2)/(i_1^3d_1)=32/27\).
Thus \(i_1^3d_1\) is divisible by \(27\), and \(i_1\mid3\).
The degree bound for index one leaves \(B_1=Q^3\).
It follows that \(B_2=\PP^3\) and \(u=v=1/2\), giving
the first row.
\end{proof}

\begin{corollary}\label{cor:census-conic-or-blowup}
If \(X\) is a smooth Fano fourfold with \(h^{2,2}(X)=\rho(X)=2\),
then it admits a surface blowdown or a smooth conic contraction.
\end{corollary}

\begin{proof}
In the absence of a surface blowdown,
Lemma~\ref{lem:census-contractions} gives an elementary conic
bundle. If it has singular fibres,
Lemma~\ref{lem:census-two-conics} gives a smooth conic bundle
on the other ray.
\end{proof}

\subsection{The models of Picard number two}\label{subsec:rank-two-models}

We now impose \(b_4(X)=b_2(X)=2\). By
Corollary~\ref{cor:census-conic-or-blowup}, there is a
surface blowdown or a smooth conic contraction. In the
first case the blowdown target has \(b_4=1\), and the
middle lattice constrains the embedding of the centre.
In the second case the other ray determines the
projective bundle presentation.

\begin{lemma}\label{lem:census-veronese}
Let \(S\subset\PP^4\) be the image of the Veronese surface
under projection from a point off its secant variety.
Then \(\Bl_S\PP^4\) is Fano and is a rank-two projectivization
over \(V_5\), the smooth del Pezzo threefold of degree five.
For the bundle whose tautological class is the pullback
of the hyperplane of \(\PP^4\), one has \(c_1=H_B\) and
\(H_Bc_2=2\), with \(H_B\) the ample generator of the base.
\end{lemma}

\begin{proof}
The projection is given by a five-dimensional space of quadrics
on \(\PP^2\). The centre corresponds to a nondegenerate symmetric
form, so a change of coordinates makes the space of quadrics
\(\langle xy,xz,yz,x^2-y^2,y^2-z^2\rangle\).
Their pairwise products span all quartics. Products of the
mixed monomials give types \((2,2,0)\) and \((2,1,1)\).
Multiplying a mixed monomial by a difference of squares gives
type \((3,1,0)\) modulo type \((2,1,1)\). Squares of the three
differences then give the sums of pairs of fourth powers
modulo type \((2,2,0)\). Thus restriction of quadrics from
\(\PP^4\) to \(H^0(S,\OO_S(2))=H^0(\PP^2,\OO(4))\)
is surjective and \(H^1(\mathcal I_S(2))=0\).
The other vanishings for \(3\)-regularity follow from
\(\OO_S(1)=\OO_{\PP^2}(2)\) and the cohomology of line
bundles on \(\PP^2,\PP^4\). Consequently \(\mathcal I_S(3)\)
is globally generated.

On \(X=\Bl_S\PP^4\) write \(H\) for the hyperplane pullback
and \(E\) for the exceptional divisor. Cubics through \(S\)
give the globally generated class \(D=3H-E\).
It has degree one on the exceptional fibres, so the product
of the morphisms defined by \(D\) and \(H\) has finite fibres.
Hence \(-K_X=D+2H\) is ample. The tangent sequence on
\(S\) gives \(c_1(N_{S/\PP^4})=7c_1(\OO_{\PP^2}(1))\)
and \(\int_Sc_2(N_{S/\PP^4})=[S]^2=16\).
The blowup formula then gives \(H^2E^2=-4\),
\(HE^3=-14\), \(E^4=-33\), and
\[
 D^4=0,\qquad D^3H=D^2H^2=5,\qquad DH^3=3 .
\]
The first two identities show that the Stein factor
\(p:X\to B\) of the morphism defined by \(D\) has
three-dimensional base. It is an elementary conic bundle by
Lemma~\ref{lem:census-contractions}, since the blowup
formula gives \(b_4=\rho=2\). It is smooth because
\(-K_X=D+2H\) has even degree on every contracted curve
and a singular conic has a line of anticanonical degree one.
The class \(H\) has degree one on each fibre, so its
relative complete series gives \(X=\PP_B(p_*\OO_X(H))\).
Primitivity of \(D\) in the basis \(H,E\) gives \(D=p^*H_B\).
The three mixed products give \(H_B^3=5\),
\(c_1(p_*\OO_X(H))=H_B\), and \(H_Bc_2(p_*\OO_X(H))=2\).
Adjunction gives \(-K_B=2H_B\), hence \(B=V_5\) by the
threefold classification.

The projectivization is of type \(\mathrm D_3\) in
Mu\~noz--Occhetta--Sol\'a Conde
\cite[Proposition~4.8]{MOC}. Indeed, the exceptional
divisor is finite over \(B\). If it contained a fibre of
\(p\), the hyperplane class \(H\) of degree one on that
fibre would map it to a line in \(S\), whereas every
curve in \(S\) has even hyperplane degree. The Chern number
\(H_Bc_2=2\) also rules out a split bundle on \(V_5\), where
the corresponding number is a multiple of five.
\end{proof}

\begin{lemma}\label{lem:census-rank-two}
Let \(X\) be a smooth Fano fourfold with \(b_4(X)=\rho(X)=2\).
Then \(X\) is one of the models of Picard number two in Appendix~\ref{app:models}.
\end{lemma}

Table~\ref{tab:census-rank-two-pairs} records the two elementary
rays on each type of model. The smooth conic ray supplies the
projective bundle presentation whenever its fibres carry a
relative degree-one line bundle.

\begin{table}[htbp]\centering\small
\caption{The two elementary rays when \(b_4=\rho=2\).}
\label{tab:census-rank-two-pairs}
\begin{tabularx}{\linewidth}{@{}llX@{}}
\toprule
One ray & Other ray & Model\\
\midrule
Surface blowdown & Pencil & Blowup of \(\PP^4\) along a plane\\
Surface blowdown & Smooth conic & Blowup of \(\PP^4\) along a projected Veronese surface\\
Smooth conic & Pencil & \(\PP^1\times B\)\\
Smooth conic & Point blowdown & Split bundle with positive twist\\
Smooth conic & Smooth conic & Complete symplectic flag variety\\
Smooth conic & Singular conic & Null-correlation pullback over \(Q^3\) or
 spinor-bundle projectivization over \(V_4\)\\
\bottomrule
\end{tabularx}
\end{table}

\begin{proof}
\emph{The two surface blowups.}
Suppose \(X=\Bl_S Y\). By Lemma~\ref{lem:census-centre},
\(Y\) is Fano and \(c_2(S)=3\), \(K_S^2=9\). Put \(D=-K_Y\).
Writing \(D|_S=zv\) and \(K_S=\eta v\) in the positive free
generator \(v\) of \(H^2(S,\Z)\) modulo torsion, we have
\(v^2=1\) and \(\eta=\pm3\). Set \(w=[S]^2\). Then
\(c_1(N_{S/Y})=(z+\eta)v\) modulo torsion,
\(\int_S c_2(N_{S/Y})=w\), and the tangent sequence gives
\begin{equation}\label{eq:census-centre-c2}
 \int_S c_2(Y)=3-\eta(z+\eta)+w=w-\eta z-6 .
\end{equation}

Here the blowup formula gives \(b_4(Y)=1\), since \(b_2(S)=1\).
Write \(D^2=du,\ c_2(Y)=qu,\ [S]=\gamma u\) in the free
middle lattice, with \(\int_Y u^2=1\). Restricting \(D^2\)
to \(S\) and using \eqref{eq:census-centre-c2} now give
\begin{equation}\label{eq:census-centre-mod-five}
 z^2=d\gamma,\qquad \gamma^2=q\gamma+\eta z+6 .
\end{equation}
Proposition~\ref{prop:numerical-alternatives} leaves \(d=15,25\),
both with \(q=10\). For \(d=15\) the first equation gives
\(5\mid z,\gamma\), contradicting the second modulo five. Thus
\(Y=\PP^4\). Write \(\OO_{\PP^4}(1)|_S=bv\) modulo torsion.
The equations become \(b^4=10b^2+5\eta b+6\).
Thus \(b\) divides six, and testing \(b=1,2,3,6\) gives
\(b=1,2\) with \(\eta=-3\). Thus \(S\) is a degree-nine del Pezzo surface,
hence \(\PP^2\). For \(b=1\) it is a linear plane. For \(b=2\)
the embedding is a Veronese projection. Its centre is a point
off the secant hypersurface, since every positive-dimensional
linear space meets that hypersurface. The complement consists
of the nondegenerate ternary quadratic forms up to scalars,
so all resulting surfaces are projectively equivalent.
Lemma~\ref{lem:census-veronese} gives the asserted presentation.

\emph{A smooth conic contraction opposite a pencil or a point.}
In the absence of a surface blowdown,
Corollary~\ref{cor:census-conic-or-blowup} gives a smooth conic
bundle \(p:X\to B\). In the notation of
Lemma~\ref{lem:census-conic-numbers}, \(a=0\) and \(s=-K_{X/B}\).
If the other contraction is \(f:X\to\PP^1\), put
\(D=f^*\OO(1)\) and let \(r>0\) be its fibre degree for \(p\).
The equality \(D^2=0\) in the basis \(h^2,hs\) gives
\(D=(r/2)s\) and \(k=0\). The map \(g=(p,f)\) is finite, and
its ramification divisor has class \(-s+2D=(r-1)s\).
Its intersection against \(D\) and an ample square is zero.
A component dominating \(\PP^1\) would meet a general
fibre in an effective surface of positive degree against
that ample square. Thus the general smooth connected fibre
of \(f\) is a finite \'etale cover of \(B\) of degree \(r\).
Both are Fano, the fibre by adjunction, so
multiplicativity of \(\chi(\OO)\) gives \(r=1\).
Thus \(g\) is an isomorphism.

If the other ray contracts a divisor \(E\) to a point, let
\(A\) be an ample pullback for that ray. The map
\(p|_E:E\to B\) is finite because no curve lies in both rays.
Write \(r\) for its degree. In the basis \(h,s\), write
\(A=\lambda(s+\tau h)\) with \(\lambda>0\), by its positive
degree on a conic fibre. The fibre degree of \(E\) is \(r\),
so its \(s\)-coefficient is \(r/2\).
Since \(A|_E\) is trivial, setting the \(hs\)- and
\(h^2\)-coefficients of \(AE\) to zero gives
\(E=(r/2)(s-\tau h)\) and \(k=\tau^2\).
Since \(A^4=8d\lambda^4\tau(k+\tau^2)>0\), we have \(\tau>0\).
The restriction of \(s\) to \(E\) is numerically \(-\tau h|_E\).
Adjunction gives \(\omega_{E/B}\equiv(1-r)\tau h|_E\).
The finite map is flat since \(E\) is Cohen--Macaulay and \(B\)
smooth. Its trace gives a nonzero section of \(\omega_{E/B}\)
by finite duality. Since \(h|_E\) is ample, the formula for
\(\omega_{E/B}\) forces \(r=1\). Hence \(E\simeq B\) is a
section. The relative degree-one bundle \(\OO_X(E)\) gives a
projectivization, in which the section represents a rank-one
quotient \(F\twoheadrightarrow Q\) with kernel \(M\).
Its normal bundle \(Q\otimes M^{-1}\) is antiample by negativity
on the contracted ray. Kodaira vanishing gives
\(H^1(B,M\otimes Q^{-1})=0\), so \(F\) splits.
Including the product case, the Fano split bundles are those
with twist \(0\le a<i\), as in Appendix~\ref{app:models}.

\emph{Two conic contractions.}
In each row of Lemma~\ref{lem:census-two-conics}, \(p_2\)
is smooth and \(h_1\) has degree one on its fibres.
The ample generator on \(B_1\) is very ample. Thus \(p_1\)
embeds the fibres of \(p_2\) as lines in \(B_1\).
The family is classified by a map
\(j:B_2\to F_1(B_1)\) to the scheme of lines. Concretely,
\(F=(p_2)_*\OO_X(h_1)\) is the rank-two quotient of the
constant space \(H^0(B_1,H_1)\) by evaluation. Evaluation
is surjective since a generated linear system of degree
one on \(\PP^1\) is complete. Hence \(X\) pulls back the
universal line via \(j\). If \(L=2h_1+ch_2\), the canonical
bundle formula gives \(c_1(F)=(i_2-c)H_2\), which is the
pullback of the Pl\"ucker class.

\emph{The bases \(\PP^3,Q^3\) and \(Q^3,Q^3\).}
Realize \(Q^3\) as the Grassmannian of Lagrangian two-planes in a
four-dimensional symplectic space \(V\). A line on it is the
pencil of Lagrangian planes through a fixed line \(\ell\subset V\).
Indeed a Pl\"ucker line is the pencil between a common line and
a common three-space, which here must be \(\ell^\perp\).
Thus \(F_1(Q^3)=\PP(V)\). The determinant of the two-dimensional
Pl\"ucker subspace \(\ell\otimes(\ell^\perp/\ell)\) is \(\ell^2\),
since the symplectic form trivializes the determinant of
\(\ell^\perp/\ell\).
The Pl\"ucker class on the line space is therefore \(\OO_{\PP(V)}(2)\).
In the two rows with \(B_1=Q^3\), this gives
\(j^*\OO_{\PP(V)}(1)=H_2\). Hence \(j\) is finite.
For \(B_2=\PP^3\) it is an isomorphism, giving the complete
symplectic flag variety \(\operatorname{Sp}_4(\C)/B_{\mathrm{Bor}}\),
where \(B_{\mathrm{Bor}}\) is a Borel subgroup.
For \(B_2=Q^3\) it is a double cover,
branched along a quadric by the canonical bundle formula.
The resulting pullback and the flag itself are the
\(\mathrm C_3\) and \(\mathrm P_2/\mathrm P_3\) entries in
Table~\ref{tab:indecomposable-models}.

\emph{The bases \(\PP^3,V_4\).}
For \((B_1,B_2)=(\PP^3,V_4)\), the map \(j\) takes values in
\(\Gr(2,4)\) and pulls the Pl\"ucker class back to \(H_2\).
It is finite onto a divisor of class \(m\OO(1)\), where
\(4=2m\deg j\). If \(m=2\), the divisor spans the ambient
\(\PP^5\), so its six coordinate sections form the complete
series of \(H_2\). This realizes \(V_4\) as a smooth
quadric section of \(\Gr(2,4)\), giving type \(\mathrm C_6\).
If \(m=1\), the hyperplane
section comes from an alternating form on \(V\). A line
in its radical would give a plane of two-planes through
it in the hyperplane section, and hence a two-dimensional
fibre of \(p_1\). Thus the form is nondegenerate. The section
is \(Q^3\), and \(j\) is the double cover branched in
\(|2\OO_{Q^3}(1)|\) by the canonical bundle formula.
This gives type \(\mathrm C_2\). The two presentations over
\(V_4\) are deformation equivalent by Appendix~\ref{subsec:V4-presentations}.
\end{proof}

The geometric list is now complete. The proof of
Theorem~\ref{thm:census} is concluded in Section~\ref{sec:rings},
after Proposition~\ref{prop:model-separation} distinguishes
the model families.

\section{The Hodge-number equality}\label{sec:hodge}

\begin{theorem}\label{thm:hodge}
Let \(X\) be a smooth complex Fano fourfold with \(\rho(X)\geq2\).
Then \(h^{2,2}(X)=\rho(X)\) if and only if \(b_4(X)=b_2(X)\).
In particular, if \(\rho(X)\geq4\), then
\(h^{2,2}(X)\geq\rho(X)+1\), with equality attained at each Picard
number from \(4\) to \(10\).
\end{theorem}

\begin{proof}
For a smooth Fano fourfold, \(b_2=\rho\) and
\(b_4=h^{2,2}+2h^{3,1}\) by Fano vanishing and Hodge symmetry.
Together with \(h^{2,2}\geq\rho\), this gives the implication
from \(b_4=b_2\). For the converse, suppose \(h^{2,2}=\rho\)
and \(h^{3,1}>0\). The contraction results of
Section~\ref{sec:census} reduce this to a surface blowup in
Picard number two. Its target \(Y\) has \(h^{2,2}(Y)=1\)
and the same positive \(h^{3,1}\), so \(b_4(Y)>1\).
The exceptional divisor and the second extremal ray of \(X\)
will give incompatible restrictions on \(Y\).

\subsection{The blowdown target}

Suppose \(h^{2,2}(X)=\rho(X)\) and \(\nu=h^{3,1}(X)>0\).
Corollary~\ref{lem:census-rank-bound} gives \(\rho(X)\leq3\),
and Lemma~\ref{lem:census-rank-three} gives \(\nu=0\) in
Picard number three. Thus \(\rho(X)=2\). By
Corollary~\ref{cor:census-conic-or-blowup}, \(X\) has a
surface blowdown or a smooth conic contraction.
A smooth conic contraction would have \(a=0\) in
\eqref{eq:census-sign}, giving \(\nu=0\). We therefore have
a blowup \(f:X=\Bl_S Y\to Y\) of a smooth surface.
By Lemma~\ref{lem:census-centre}, \(Y\) is a smooth Fano
fourfold with \(\rho(Y)=h^{2,2}(Y)=1\) and \(h^{3,1}(Y)=\nu\).
Also \(b_2(S)=1\), \(q(S)=p_g(S)=0\), and \(K_S^2=9\).

Write \(D=-K_Y\), \(H=f^*D\), \(E\) for the exceptional
divisor and \(L=-K_X=H-E\). In the free part of \(H^2(S,\Z)\)
take the positive generator \(v\), with \(v^2=1\).
Use the numbers
\[
 \begin{gathered}
  D|_S=zv,\qquad K_S=\eta v,\qquad w=[S]^2,\\
  V=D^4,\qquad C=D^2c_2(Y),\qquad U=c_2(Y)^2 ,
 \end{gathered}
\]
where the restrictions are taken modulo torsion, \(z>0\)
and \(\eta=\pm3\). Since \(D^2\) spans the real \((2,2)\)-space
of \(Y\), pairing with \(D^2\) gives
\([S]=(z^2/V)D^2\) and \(w=z^4/V>0\).
The tangent-sequence identity \eqref{eq:census-centre-c2}
depends only on the centre and gives
\(e=\int_S c_2(Y)=w-\eta z-6\) here as well. The
proportionality in the real \((2,2)\)-space gives
\[
                   C=z^2 e/w,\qquad U=e^2/w .
\]
In particular, \(w\mid z^4\) and \(w\mid e^2\), so
\(w\mid\gcd(z^4,(\eta z+6)^2)\).

The exceptional divisor is \(\PP_S(N_{S/Y}^{\vee})\)
in the quotient convention. Its tautological class is
\(-E|_E\), so \(L|_E\) is the tautological class for
\(N_{S/Y}^{\vee}\otimes\OO_S(D)\). This rank-two bundle is
ample. Its first Chern class is \((z-\eta)v\) and its
second Chern number is \(w-\eta z\).
Positivity of the determinant and the second Chern number
\cite{FultonLazarsfeld}, and positivity of
\((L|_E)^3=(z-\eta)^2-(w-\eta z)\), give
\begin{equation}\label{eq:hodge-positivity}
             z>\eta,\qquad \eta z<w<z^2-\eta z+9 .
\end{equation}
Pushing down powers of the tautological class \(-E|_E\)
also gives
\begin{equation}\label{eq:hodge-blowup-products}
 H^3E=0,\qquad H^2E^2=-z^2,\qquad
 HE^3=-z(z+\eta),\qquad E^4=w-(z+\eta)^2 .
\end{equation}
Hence
\begin{equation}\label{eq:hodge-volume}
              L^4=V-3z^2+2\eta z-9+w>0 .
\end{equation}

By Hwang's bound for Picard-number-one Fano fourfolds,
\(V<625\), since equality would give \(Y=\PP^4\) and
\(\nu=0\) \cite[Theorem~1]{Hwang2003}.
The signature of \(Y\) is \(1-2\nu\) by Hodge--Riemann.
Using \(\chi(\OO_Y)=1\) in the Todd--signature identity
\eqref{eq:todd-signature}, and applying Riemann--Roch to
multiples of \(D\), gives
\[
 6\nu=675+V-4C-3U,\qquad
 \chi(Y,xD)=1+\frac{x(x+1)\bigl(Vx(x+1)+C\bigr)}{24}
 \quad (xD\in\Pic(Y)).
\]
Reducing the first identity modulo two gives \(V+U\) odd.
Taking \(x=1\) in the second gives \(12\mid2V+C\).

\subsection{The two numerical possibilities}

The integer variables satisfy
\[
 \begin{gathered}
 z>0,\quad w>0,\quad \eta=\pm3,\quad
 w\mid\gcd(z^4,(\eta z+6)^2),\quad V<625,\\
 V+U\text{ odd},\quad 12\mid2V+C,\quad
 \nu=(675+V-4C-3U)/6\geq1 .
 \end{gathered}
\]
We also impose the normal-bundle positivity inequalities
\eqref{eq:hodge-positivity} and the positive volume condition
\eqref{eq:hodge-volume}. These conditions reduce the enumeration
to two rows.

A prime dividing both \(z\) and \(\eta z+6\) divides \(6\).
Thus \(w=2^\alpha 3^\beta\). If \(3\mid z\), the integer
\(\eta z+6=3(\pm z+2)\) has exactly one factor of three,
so \(\beta\leq2\). If \(3\nmid z\) then \(\beta=0\).
The divisibility restrictions and the parity of \(V+U\)
also give the following restrictions at two.

\begin{itemize}
\item If \(z\) is odd then \(\alpha=0\).
\item If \(4\mid z\), then \(\eta z+6\equiv2\pmod4\),
      so \(\alpha\leq2\). For \(\alpha=1\), both \(V\) and
      \(U\) would be even since \(e\) is even. Thus
      \(\alpha=0\) or \(2\).
\item If \(z\equiv2\pmod4\), then \(\alpha\leq4\) by
      \(w\mid z^4\), and \(4\mid\eta z+6\).
      For \(0<\alpha<4\), \(V\) is even and \(U=e^2/w\)
      is also even. Indeed \(e\) is even for \(\alpha=1\)
      and is a multiple of four for \(\alpha=2,3\).
      For \(\alpha=4\), \(V\) is odd, so \(U\) must be even
      and \(8\mid\eta z+6\).
\end{itemize}

Combining these restrictions with \(z^4<625w\) gives the
following list. If \(3\nmid z\), use \(w=2^\alpha\).
If \(3\mid z\), use \(w\leq9\cdot2^\alpha\) and the
congruence on \(z\) for the indicated value of \(\alpha\).
\[
 \begin{array}{c|c|c}
 \alpha&z&w\\ \hline
 0&1,\,2,\,4&1\\
 0&3&1,\,3,\,9\\
 0&6&3,\,9\\
 2&4&4\\
 2&12&36\\
 4&2&16\\
 4&6&16,\,48,\,144
 \end{array}
\]
For \(\alpha=0\), the inequalities \(z>\eta\) and
\(w>\eta z\) force \(\eta=-3\). Formula~\eqref{eq:hodge-volume}
excludes \(z=1,2\) and leaves only \(w=1\) at \(z=3\).
That pair has \(2V+C=198\), which violates divisibility
by twelve. At \(z=6,w=9\), the anticanonical volume is zero.
The surviving pairs are therefore \((z,w)=(4,1),(6,3)\).

For \(\alpha=2\), the same positivity inequalities force
\(\eta=-3\). The pair \((4,4)\) gives \(L^4<0\).
The pair \((12,36)\) gives \((V,C,U)=(576,264,121)\),
hence \(\nu=-28\). For \(\alpha=4,z=2\), we have
\(\eta=-3,w=16\), giving \(L^4<0\). For \(\alpha=4,z=6\)
the requirement \(8\mid\eta z+6\) forces \(\eta=3\).
Then \(18<w<27\) by \eqref{eq:hodge-positivity}, which
excludes the three values of \(w\) in the table.

The two surviving rows, both with \(\eta=-3\), are
\begin{equation}\label{eq:hodge-surviving-rows}
 \begin{array}{c|rr|rr|r}
 V&z&w&C&U&\nu\\ \hline
 256&4&1&112&49&56\\
 432&6&3&180&75&27
 \end{array}
\end{equation}
In each row of \eqref{eq:hodge-surviving-rows}, \(D\) is primitive in \(\Pic(Y)\). Indeed, its
divisibility divides \(z\) and its fourth power divides
\(V\), so any nontrivial divisibility is even.
Riemann--Roch at \(x=1/2\) would give
\(\chi(Y,D/2)=21/2\) or \(67/4\), which is impossible for
a line bundle.

\subsection{The second ray}

In the basis \(H^2,HE\) of the real \((2,2)\)-space of \(X\)
the pairing is \(\operatorname{diag}(V,-z^2)\) by
\eqref{eq:hodge-blowup-products}. Pairing \(E^2\) with
these basis vectors gives
\begin{equation}\label{eq:hodge-quadratic}
              E^2=-\frac{z^2}{V}H^2+\frac{z-3}{z}HE .
\end{equation}
As in Lemma~\ref{lem:census-conic-numbers}, use multiplication
by a divisor to test for zero products. From the divisor space
to the real \((2,2)\)-space, multiplication by \(xH+yE\) has determinant
\[
                    x^2+\frac{z-3}{z}xy+\frac{z^2}{V}y^2 .
\]
Its discriminant multiplied by \(z^2\) is
\((z-3)^2-4w=-3\) in both rows.
Consequently no two nonzero real divisor classes have
zero product. This excludes a pencil, whose pullback of
a divisor from the curve has square zero, and a point
blowdown, for which the exceptional divisor annihilates
an ample pullback from the target. By
Lemma~\ref{lem:census-contractions}, the remaining
possibilities are a second surface blowdown or a conic
bundle. A smooth conic bundle gives \(\nu=0\) by
\eqref{eq:census-sign}, so only a singular one remains in
the conic case.

Let \(H'\) be the anticanonical pullback of a second surface
blowdown, or the primitive ample pullback from the base of a
singular conic bundle. On the first blowdown, \(H\) generates
the degree-zero part of the Picard group along the ray by
primitivity of \(D\) and the Picard group formula for a
blowup. Evaluation on an exceptional line has \(L\)-degree
one, so \((L,H)\) is an integral basis. For a second
blowdown the same argument gives \((L,H')\), using the
primitivity just proved for a blowdown target with \(\nu>0\).
For a singular conic bundle, \eqref{eq:conic-picard-basis}
gives \((L,H')\). Thus \((L,H')\) is an integral basis in
both cases.

Write \(H'=nL+bH\) with \(n,b\in\Z\). Evaluating on the
first ray gives \(n>0\). The change of integral basis gives
\(b=\pm1\), and evaluation on the second ray, where
\(H'=0\) and \(H,L\) have positive degree, gives \(b=-1\).
Thus
\[
                         H+H'=nL .
\]
If \(n=1\), then \(H'=-E\) has negative intersection
against \(L^3\), contrary to nefness. Hence \(n\geq2\).

\smallskip
\noindent\emph{A second surface blowdown.}
The two rows in \eqref{eq:hodge-surviving-rows} are distinguished
by \(\nu\),
which is preserved under each blowdown. Thus the second
target must give the same row as the first.
Formula~\eqref{eq:hodge-blowup-products} now gives
\(L^3H'=L^3H=V-2z^2-3z\).
Intersecting \(H+H'=nL\) with \(L^3\) yields
\[
                 n=\frac{2L^3H}{L^4}
                      \in\left\{\frac{53}{22},\frac{114}{47}\right\},
\]
contrary to integrality.

\smallskip
\noindent\emph{A singular conic bundle.}
Write \(h=H'=(n-1)H-nE\), the lift of the ample generator
on its threefold base. Its square is a nonzero rational
isotropic vector, since \(h^4=0\) and \(h^3L>0\).
The diagonal pairing above therefore forces \(V\) to
be a square, leaving \(V=256\), \(z=4\), \(w=1\).
By \eqref{eq:hodge-quadratic}, the coefficients of \(h^2\)
in the same basis are
\[
 \alpha_h=(n-1)^2-n^2/16>0,\qquad
 \beta_h=-2n(n-1)+n^2/4<0 .
\]
Isotropy gives \(4\alpha_h+\beta_h=0\), which is
\(2(n-1)(n-2)=0\). Thus \(n=2\) and \(h=H-2E\).
By \eqref{eq:hodge-blowup-products}, \(h^3L\) is
\(256-18\cdot16+20\cdot4=48\). Since the general conic
has \(L\)-degree two, the ample
generator of the base must have cube \(24\).
The Picard-number-one Fano threefold list bounds this
cube by \(22\) \cite{IskovskikhProkhorov,KPNodal}.

This excludes \(\nu>0\) and proves \(b_4=b_2\) under
the Hodge equality. The Picard number bound now gives
\(h^{2,2}\geq\rho+1\) in Picard number at least four. If \(S\)
is a del Pezzo surface of degree \(d=1,\ldots,7\),
then \(b_2(S)=10-d\). On \(\PP^2\times S\) the
K\"unneth formula gives \(\rho=b_2(S)+1\) and
\(h^{2,2}=b_2(S)+2\), yielding equality at each Picard number
from \(4\) to \(10\).
\end{proof}

\section{Recognition by the fourth intersection form}\label{sec:rings}

For a smooth complex Fano fourfold \(X\), put
\[
                   P_X(D)=\int_X D^4,\qquad D\in H^2(X,\Z).
\]
The exponential sequence and Fano vanishing identify \(H^2(X,\Z)\)
with \(\Pic(X)\), a free abelian group. We consider \(P_X\) up to
an integral change of basis and overall sign. A unital graded
ring isomorphism preserves this class of forms because it
identifies the degree-two lattices and maps an integral top-degree
generator to a generator up to sign.

For the models in Appendix~\ref{app:models}, we will distinguish
the families using just \(P_X\) and \(b_3(X)\). For Picard number
two the discriminant and content of the binary quartic supply the
integral invariants. For Picard number three we use the linear factors of
the Hessian determinant. The calculation concerns the listed
models and supplies the separation required in the census.

\begin{proposition}\label{prop:model-separation}
The model families in Appendix~\ref{app:models} have pairwise distinct
pairs \((P_X,b_3(X))\), with \(P_X\) taken up to integral change of
basis and sign.
\end{proposition}

The rank of the divisor lattice separates the three possible
Picard numbers. There is a single model of Picard number one.

\subsection{Projectivizations over threefolds}\label{subsec:bundle-rings}

Let \(\pi:X=\PP_B(E)\to B\) be a projectivization in
Appendix~\ref{app:models}, with \(E\) of rank two over a
smooth complex Fano threefold \(B\) of Picard number one. Write \(H\) for its
ample generator and let \(\lambda\in H^4(B,\Z)\) be the
integral dual generator with \(\int_B H\lambda=1\), as in
Appendix~\ref{subsec:base-cohomology}. Put
\[
 d=\int_BH^3,\qquad c_1(E)=cH,\qquad c_2(E)=z\lambda,\qquad
 h=\pi^*H,\qquad \xi=c_1(\OO_X(1)).
\]
We use the quotient convention and suppress pullbacks from \(B\).
The projective-bundle formula gives the integral basis \(h,\xi\)
and the relation \(\xi^2-ch\xi+z\lambda=0\). It also gives
\(b_3(X)=b_3(B)\), since \(b_1(B)=0\).

Set \(t=2\xi-ch\) and \(\mu=c^2d-4z\). The relation becomes
\(t^2=\mu\lambda\). In the fourth power of
\(xh+y\xi=((2x+cy)h+yt)/2\), only the terms containing
\(h^3t\) and \(ht^3\) contribute, since \(t^2\) comes from
the threefold base. Their integrals are \(2d\) and \(2\mu\),
using \(\pi_*t=2\). Thus
\begin{equation}\label{eq:bundle-fourth-power}
 P_X(xh+y\xi)=\frac d2\,y(2x+cy)
                  \left((2x+cy)^2+\frac{\mu}{d}y^2\right).
\end{equation}
The content is the positive greatest common divisor of the
coefficients. It is unchanged by an integral basis change,
since both the substitution and its inverse have integral
coefficients. The discriminant is also unchanged by a
unimodular substitution or an overall sign. In this case it is
\begin{equation}\label{eq:bundle-quartic-discriminant}
                  \operatorname{disc}(P_X)=-256(d\mu)^3 .
\end{equation}
Indeed, in \(p=2x+cy,\ q=y\) the four linear factors are
\(p,q,p+rq,p-rq\), with \(r^2=-\mu/d\). The product of
their squared pairwise determinants is \(4r^6=-4(\mu/d)^3\).
The change of variables contributes \(2^{12}\), and the
scalar \(d/2\) contributes \((d/2)^6\).
When \(\mu=0\) the form has a repeated factor and the
same discriminant formula gives zero.

\smallskip
\noindent\emph{Split bundles.}
For \(E=\OO_B\oplus\OO_B(aH)\) the allowed twists in
Appendix~\ref{subsec:split-models} satisfy \(0\leq a\leq3\).
Here \(\mu=a^2d\), and the quartic is
\[
             d(4x^3y+6a x^2y^2+4a^2xy^3+a^3y^4).
\]
If \(a>0\), the negative discriminant recovers \(ad\).
The content is \(d\) for odd \(a\) and \(4d\) for even \(a\).
Thus \(ad\) divided by the content is \(1,1/2,3\) for
\(a=1,2,3\), respectively. This recovers \(a\) and \(d\).
If \(a=0\), the form has discriminant zero and content
\(4d\), which again recovers \(d\). In either case the pair
\((d,b_3(B))\) identifies the base family by the degree
comparison in Table~\ref{tab:base-cohomology-degrees}.

\smallskip
\noindent\emph{Indecomposable bundles.}
For the four indecomposable families \(\mu<0\), so the
discriminant is positive and recovers \(d\mu\).
The Chern data in Table~\ref{tab:indecomposable-models} give
\[
\begin{array}{l|rr}
 \text{Model} & d\mu & b_3(X)\\ \hline
 \text{Complete symplectic flag variety} & -4 &0\\
 \text{Null-correlation pullback over }Q^3 & -16 &0\\
 \text{Blowup of }\PP^4\text{ along a projected Veronese surface} & -15 &0\\
 \text{Spinor-bundle projectivization over }V_4 & -16 &4
\end{array}
\]
Thus the two rows with \(d\mu=-16\) are separated by \(b_3\),
and the other two by their discriminants.

The remaining model of Picard number two is the blowup of a linear
plane in \(\PP^4\). In its projective-bundle presentation
over \(\PP^1\), let \(u,v\) be the integral base and
tautological classes. The relations \(u^2=0\), \(v^4=uv^3\)
and \(\int_Xuv^3=1\) give \(P_X(xu+yv)=y^3(4x+y)\).
It has discriminant zero and content one. The products
\(\PP^1\times B\) also have discriminant zero, and their
contents are \(4d\) with \(d\geq1\).

\subsection{Picard number three}

For \(X_a\), with \(a\in\{0,2,3\}\), let \(h\) be the pullback
of the hyperplane on \(\PP^3\), and let \(u,v\) be the proper
transforms of the quotient sections onto \(\OO\) and \(\OO(a)\).
Appendix~\ref{subsec:blowup-cohomology} gives the integral bases
\(h,u,v\) in degree two and \(h^2,hu,hv\) in degree four, with
\[
               uv=0,\qquad u^2=-ahu,\qquad v^2=(a-1)hv .
\]
The divisor-to-middle multiplication map, used to test
for zero products in Section~\ref{sec:hodge}, also controls
the quartic. For \(D=xh+yu+zv\), multiplication by \(D\)
in these bases has matrix
\[
  M_D=\begin{pmatrix}x&0&0\\ y&x-ay&0\\ z&0&x+(a-1)z\end{pmatrix}.
\]
The second derivative of \(P_X\) in the basis
\((e_i)=(h,u,v)\) has entries \(12\int_X(De_i)(De_j)\).
Thus, with \(J\) the middle intersection matrix,
\[
                         \operatorname{Hess}P_X(D)=12M_D^{\top}JM_D .
\]
Since \(J\) is nonsingular by Poincar\'e duality, the
Hessian determinant is a nonzero
constant times \((x(x-ay)(x+(a-1)z))^2\).

By the chain rule, a change of basis acts on the Hessian
determinant by unimodular substitution and an overall constant.
It preserves the multiplicities of the linear factors and
the index of the sublattice of the dual lattice generated by
their primitive representatives. When \(a=0\), the factors
have multiplicities four and two. When \(a=2,3\), the
three factors all have multiplicity two, and the primitive
covectors \(x,x-ay,x+(a-1)z\) generate a sublattice of index
\(a(a-1)\), the absolute determinant of their coefficient matrix. The indices are \(2\) and \(6\), respectively.
This completes the proof of Proposition~\ref{prop:model-separation}.

\subsection{The census and the recognition theorem}

\Needspace{12\baselineskip}
\begin{mainproof}{Theorem}{thm:census}
Let \(X\) be a smooth complex Fano fourfold with
\(b_4(X)=b_2(X)\). For \(\rho=1\), Theorem~\ref{thm:rigidity}
gives \(\PP^4\). Corollary~\ref{lem:census-rank-bound} excludes
\(\rho\geq4\). Lemmas~\ref{lem:census-rank-two}
and~\ref{lem:census-rank-three} give the lists in Picard numbers
two and three.

The models and their deformations are described in
Appendix~\ref{app:models}, using the type names of
Mu\~noz, Occhetta and Sol\'a Conde for the indecomposable
bundles \cite{MOC}. The projective bundle and blowup formulas
give \(b_4=b_2\) for each model. The appendix establishes
existence and deformation connectedness for each listed
family, including the two presentations over \(V_4\) in one
family. Proposition~\ref{prop:model-separation} compares the
models using their fourth intersection forms and third Betti
numbers. These invariants are constant in smooth deformation,
so distinct entries give distinct families. There are \(27\) split
bundles, four indecomposable families and one linear plane
blowup in Picard number two. The model of Picard number one and
the three models of Picard number three bring the total to \(36\).
\end{mainproof}

\begin{theorem}[Recognition of the deformation family]\label{thm:ring}
Let \(X\) and \(Y\) be smooth complex Fano fourfolds, each
satisfying \(b_4=b_2\). The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The forms \(P_X\) and \(P_Y\) agree up to integral change of basis
      and sign, and \(b_3(X)=b_3(Y)\).
\item \(X\) and \(Y\) are Fano deformation equivalent.
\item Their underlying smooth manifolds are diffeomorphic.
\item Their underlying topological spaces are homeomorphic.
\item Their underlying topological spaces are homotopy equivalent.
\item \(H^*(X,\Z)\) and \(H^*(Y,\Z)\) are isomorphic as unital graded rings.
\end{enumerate}
\end{theorem}

\begin{proof}
The geometric census places both \(X\) and \(Y\) in the list.
Proposition~\ref{prop:model-separation} then gives
\textup{(i)}\(\Rightarrow\)\textup{(ii)}. For
\textup{(ii)}\(\Rightarrow\)\textup{(iii)}, restrict a smooth
projective family over a connected base to a chain of integral
curves joining the parameters. Pullback to their normalizations
gives smooth proper families over smooth curves. Ehresmann's
theorem identifies the smooth fibres along each curve.
A chain of such families gives the diffeomorphism.

Diffeomorphism implies homeomorphism, which implies homotopy
equivalence, and integral cohomology with cup product is a
homotopy invariant. Finally, \textup{(vi)} implies
\textup{(i)} by taking fourth powers on the degree-two lattice
and comparing ranks in degree three.
\end{proof}

\section{Rationality and quantum cohomology}\label{sec:applications}

\subsection{Pointwise rationality}

For eight of the twelve irrational families, the assertion
for \emph{every} smooth member uses Rudd's theorem on the
irrationality of \(B\times\PP^1\) for
\(B\) in \(V_1,V_2,F_2,F_3,F_4,F_5\)
\cite[Theorem~1.2, p.~2]{Rudd}.
Remark~\ref{rem:irrationality-sources} gives independent arguments
for the other four families and explains what is known for very
general bases in these eight.

\begin{corollary}[Pointwise rationality]\label{cor:rationality}
Let \(X\) be a smooth complex Fano fourfold with \(b_4(X)=b_2(X)\).
Then \(X\) is rational if and only if
\[
                         b_3(X)\in\{0,4,6,14\}.
\]
Every member of \(24\) deformation families is rational, and every
member of the other \(12\) families is irrational.
\end{corollary}

\begin{proof}
First consider \(X=\PP_B(E)\) for a rank-two bundle \(E\) over a
smooth complex Fano threefold \(B\) of Picard number one.
Trivializing \(E\) over a dense open subset of \(B\) shows that
\(X\) is birational to \(B\times\PP^1\).
Every smooth member of
\[
            \PP^3,\quad Q^3,\quad V_4,\quad V_5,\quad
            F_7,\quad F_9,\quad F_{10},\quad F_{12}
\]
is rational over \(\C\), so its product with \(\PP^1\) is rational
\cite[\S1.1]{KPRationality}. For every smooth member \(B\) of
\(V_1,V_2,F_2,F_3,F_4,F_5\), Rudd's first-stabilization theorem
gives irrationality of \(B\times\PP^1\)
\cite[Theorem~1.2, p.~2]{Rudd}.
The same conclusion holds for every smooth \(B\) in \(V_3,F_6,F_8\)
by the independent arguments in Remark~\ref{rem:irrationality-sources}.
The other models in Theorem~\ref{thm:census} are \(\PP^4\) and the four blowups
along planes. Each blowup is birational to its source,
which is either \(\PP^4\) or a projective bundle over
\(\PP^3\). These five models are rational and have \(b_3=0\)
by the projective-bundle and blowup formulas.

For a bundle over \(B\), the projective-bundle formula gives
\(b_3(X)=b_3(B)\) because \(b_1(B)=0\). Each base of index \(i\)
contributes \(i\) split families. The bases \(\PP^3,Q^3,V_4,V_5\)
each contribute one more family from an indecomposable bundle,
including the single family with two presentations over \(V_4\)
(Tables~\ref{tab:split-models} and~\ref{tab:indecomposable-models}).
The five models described above are included in the row
with \(b_3=0\). This gives the distribution
in Table~\ref{tab:pointwise-rationality}. The rational rows have
\(18+4+1+1=24\) families, leaving \(12\) irrational families.
\end{proof}

\begin{table}[htbp]
\centering
\begin{tabular}{@{}rlrl@{}}
\toprule
\(b_3(X)\) & Threefold bases \(B\) & Families & Every smooth member\\
\midrule
\(0\)   & \(\PP^3,Q^3,V_5,F_{12}\) & \(18\) & Rational\\
\(4\)   & \(V_4,F_{10}\)            & \(4\)  & Rational\\
\(6\)   & \(F_9\)                   & \(1\)  & Rational\\
\(10\)  & \(V_3,F_8\)               & \(3\)  & Irrational\\
\(14\)  & \(F_7\)                   & \(1\)  & Rational\\
\(20\)  & \(V_2,F_6\)               & \(3\)  & Irrational\\
\(28\)  & \(F_5\)                   & \(1\)  & Irrational\\
\(40\)  & \(F_4\)                   & \(1\)  & Irrational\\
\(42\)  & \(V_1\)                   & \(2\)  & Irrational\\
\(60\)  & \(F_3\)                   & \(1\)  & Irrational\\
\(104\) & \(F_2\)                   & \(1\)  & Irrational\\
\bottomrule
\end{tabular}
\caption{Rationality in the census of smooth complex Fano fourfolds
with \(b_4=b_2\). The first row includes the five models other than
projectivizations of rank-two bundles over threefolds.}
\label{tab:pointwise-rationality}
\end{table}

\Needspace{8\baselineskip}
\begin{remark}[Independent proofs and very general irrationality]\label{rem:irrationality-sources}
Gong and Xu prove that \(Y\times\PP^1\) is irrational for every
smooth cubic threefold \(Y\) \cite[Theorem~1.1]{GongXu}.
For \(B\) in \(F_8\), Kuznetsov's birational correspondence
between rank-two projectivizations makes \(B\times\PP^1\)
birational to \(Y\times\PP^1\) for a smooth Pfaffian cubic \(Y\)
\cite[Theorems~2.2 and~2.18]{KuznetsovCubics}.
For \(B\) in \(F_6\), the Gushel--Mukai family, Debarre and
Kuznetsov keep its Lagrangian and choose a Pl\"ucker hyperplane
giving a smooth ordinary period partner \(B'\) birational to \(B\)
\cite[Theorem~4.7 and the proof of Theorem~4.20, using Lemma~B.5]{DebarreKuznetsovGM}.
For every such \(B'\), Carazolli et al.\ exhibit a rank-two
cyclic generic Hodge factor with exponents \(0,0\). Their
criterion gives the irrationality of \(B'\times\PP^1\)
\cite[Example~5.3 and Proposition~5.5]{CarazolliEtAl}, hence
also that of \(B\times\PP^1\).

For a very general \(B\) in any of \(V_1,V_2,F_2,F_3,F_4,F_5\),
Hassett and Tschinkel prove that \(B\) is stably irrational
\cite[\S\S5.1--5.4 and 6.1--6.2]{HassettTschinkel}.
In particular \(B\times\PP^1\) is irrational. Each of \(V_1,V_2\)
gives two split bundle families, and each of \(F_2,F_3,F_4,F_5\)
gives one. Thus the same count of \(24\) rational and \(12\)
irrational families follows independently of Rudd's theorem
if we take a very general base in these eight families.
\end{remark}

\Needspace{11\baselineskip}
\subsection{Exceptional collections and generic semisimplicity}

Both properties in Dubrovin's conjecture
\cite[Conjecture~4.2.2(1)]{DubrovinICM} force Hodge--Tate
cohomology. Under \(h^{2,2}=\rho\), the census then reduces the
converse to \(18\) families. We take the big even quantum
product over the fraction field of its formal parameter ring,
retaining the Novikov variables.

\begin{corollary}[Exceptional collections and generic semisimplicity]\label{cor:dubrovin}
Let \(X\) be a smooth complex Fano fourfold satisfying
\(h^{2,2}(X)=\rho(X)\). The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\Db(X)\) admits a full exceptional collection.
\item The big even quantum cohomology of \(X\) is generically semisimple.
\item \(b_4(X)=b_2(X)\) and \(b_3(X)=0\).
\end{enumerate}
These conditions hold in precisely \(18\) deformation families.
Every full exceptional collection has length \(2+3\rho(X)\).
\end{corollary}

\begin{proof}
A full exceptional collection gives \(HH_k(X)=0\) for \(k\ne0\)
by additivity. The Hochschild--Kostant--Rosenberg decomposition
\[
                  HH_k(X)\simeq\bigoplus_{p-q=k}H^q(X,\Omega_X^p)
\]
then gives \(h^{p,q}(X)=0\) for \(p\ne q\)
\cite[Proposition~2.1]{GKMS}. Generic semisimplicity of the big
even product gives the same vanishing by Hertling, Manin and
Teleman \cite[Theorem~1.3]{HMT}. In either case
\(b_3=0\) and \(b_4=h^{2,2}\). Since \(X\) is Fano,
\(b_2=\rho(X)\). The hypothesis \(h^{2,2}=\rho(X)\) now gives
\textup{(iii)} in every Picard number.

Suppose \textup{(iii)} holds. By Theorem~\ref{thm:census},
if \(X=\PP_B(E)\) with \(E\) of rank two over a threefold, then
\(B\) belongs to one of the four families with \(b_3(B)=0\),
namely \(\PP^3,Q^3,V_5,F_{12}\)
(Appendix~\ref{app:models}). These bases have full exceptional
collections by Beilinson, Kapranov, Orlov and Kuznetsov,
respectively \cite[\S2]{GKMS}. Orlov's projective-bundle
formula for \(\Db(X)\) has two components equivalent to
\(\Db(B)\), so a full collection on \(B\) gives one on \(X\)
\cite{Orlov1993}.

For these four bases the small quantum cohomology is generically
semisimple. For \(\PP^3\) this follows from \(H^4=q\).
Ciolli proves it for \(Q^3,V_5\) and the degree-\(22\)
threefold \(F_{12}\) \cite[p.~515]{Ciolli2004}.
To pass to the big product, use the trace pairing
\((a,b)\mapsto\operatorname{Tr}(m_{ab})\), where \(m_{ab}\)
is multiplication by \(ab\) in the quantum algebra. A finite
commutative algebra over a field of characteristic zero is
semisimple exactly when this pairing is nondegenerate. At zero
big parameters the pairing specializes to that of the small
quantum product, whose determinant is nonzero over the
Novikov fraction field. The formal determinant for the big
product is therefore nonzero. Iritani and Koto's
projective-bundle theorem transfers generic semisimplicity
from the big quantum cohomology of \(B\) to that of \(\PP_B(E)\)
\cite[Corollary~1.8]{IritaniKoto}. In their convention of lines
one uses \(V=(E(mH))^\vee\) for \(m\) large, so \(V^\vee\) is
globally generated and the projectivization is the same.

The other five models are smooth projective toric. For the
plane blowups, use a coordinate plane in \(\PP^4\) or in the
quotient section of the split toric bundle. Iritani's theorem
gives generic semisimplicity \cite[Theorem~1.3]{Iritani2007}.
The bases and centres are projective spaces, so Beilinson's
theorem and Orlov's bundle and blowup formulas give full
exceptional collections \cite{Beilinson1978,Orlov1993}.

The four threefold bases contribute \(4+3+2+1=10\) split
families and three indecomposable families. With the five
other models, these are the \(18\) families in the \(b_3=0\)
row of Table~\ref{tab:pointwise-rationality}. Finally each
exceptional object
contributes one dimension to \(HH_0(X)\). For these fourfolds,
Hodge--Tate cohomology, \textup{(iii)} and Poincar\'e duality give
\(\dim HH_0(X)=\sum_{p=0}^4 b_{2p}(X)=2+3\rho(X)\).
\end{proof}

\appendix
\counterwithin{table}{section}
\section{The models and their deformation classes}\label{app:models}

The models are \(\PP^4\) in Picard number one, the split bundles,
indecomposable bundles and linear-plane blowup of \(\PP^4\)
in Picard number two, and the blowups \(X_a\) in Picard number
three. Each entry gives one deformation family. We verify
this and give the data used in Section~\ref{sec:rings}.

In the bundle cases \(B\) is a smooth complex Fano threefold of
Picard number one. Write \(-K_B=iH\), \(d=\int_B H^3\), and
\(\int_B H\lambda=1\) for the ample generator \(H\) and its
integral dual \(\lambda\) in degree four. For \(E\) of rank two
set \(c_1(E)=cH\), \(c_2(E)=z\lambda\). On the quotient
projectivization \(X=\PP_B(E)\), use \(h\) for the pullback
of \(H\) and \(\xi\) for the tautological class. The bundle
formula gives \(b_3(X)=b_3(B)\), since \(b_1(B)=0\), and
\(-K_X=2\xi+(i-c)h\). We use the ampleness criterion
\begin{equation}\label{eq:bundle-ampleness}
        \xi\text{ nef and }i>c\quad\Longrightarrow\quad -K_X\text{ ample}.
\end{equation}
Indeed, relative ampleness makes \(\xi+mh\) ample for \(m\)
sufficiently large, and \(2\xi+(i-c)h\) is a sum of a positive
multiple of that ample class and a nonnegative multiple of \(\xi\).

Put \(t=2\xi-ch\). As in Section~\ref{subsec:bundle-rings},
\(t^2=(c^2d-4z)\lambda\), with pullbacks understood.
In \((-K_X)^4=(t+ih)^4\), only the monomials \(h^3t\) and
\(ht^3\) can contribute. Since \(\pi_*t=2\) for \(\pi:X\to B\),
their integrals are \(2d\) and \(2(c^2d-4z)\), respectively.
The binomial coefficients give
\begin{equation}\label{eq:census-projective-volume}
                     (-K_X)^4=8i(i^2d+c^2d-4z).
\end{equation}

\subsection{The split bundles}\label{subsec:split-models}

After twisting by a line bundle and exchanging the summands,
a split projectivization has the form
\[
       X=\PP_B\bigl(\OO_B\oplus\OO_B(aH)\bigr),\qquad a\geq0.
\]
Here \(c=a\) and \(z=0\). Restricting \(-K_X\) to the section
of the quotient onto \(\OO_B\) gives \((i-a)H\), so ampleness
requires \(a<i\). Conversely, the direct sum of the two nef
line bundles is nef, and hence so is \(\xi\). Thus \(a<i\)
suffices by \eqref{eq:bundle-ampleness}.

Write \(V_d\) for a del Pezzo threefold of degree \(d\) and
\(F_g\) for a prime Fano threefold of genus \(g\).
Table~\ref{tab:split-models} gives the twists and \(b_3(X)\). The list of
bases and their Hodge numbers are given in
\cite[Section~1 and Table~5]{KPNodal}.

\begin{table}[!htbp]\centering\small
\begin{tabular}{@{}lcccl@{}}
\toprule
\(B\)&\(i\)&\(d\)&\(a\)&\(b_3(X)\)\\
\midrule
\(\PP^3\)&\(4\)&\(1\)&\(0,1,2,3\)&\(0\)\\
\(Q^3\)&\(3\)&\(2\)&\(0,1,2\)&\(0\)\\
\(V_d,\ d=1,2,3,4,5\)&\(2\)&\(d\)&\(0,1\)&\(42,20,10,4,0\)\\
\(F_g,\ g=2,3,4,5,6,7,8,9,10,12\)&\(1\)&\(2g-2\)&\(0\)&
\(104,60,40,28,20,14,10,6,4,0\)\\
\bottomrule
\end{tabular}
\caption{The split projective bundles. The entries for \(V_d\) and \(F_g\)
list the third Betti numbers in the order of the displayed degrees and genera.}
\label{tab:split-models}
\end{table}

For each base family and each allowed twist, all the fourfolds
deform together. In a smooth family of Fano threefolds the
primitive ample generator on a fibre extends to a line bundle
after passage to an \'etale neighbourhood of its parameter:
\(H^1(B,\OO_B)=H^2(B,\OO_B)=0\), so the relative Picard functor
is \'etale there and a representative exists \'etale locally.
The extended bundle is ample and primitive on nearby fibres.
Using its \(a\)-th power gives the same projectivization on any
common fibre. This lifts a chain of deformations of the bases
to a chain of Fano deformations of the fourfolds. The number
of split families is \(4+3+2\cdot5+10=27\).

\subsection{The indecomposable bundles}\label{subsec:indecomposable-models}

The type names are those of \cite[Theorem~1.1]{MOC}.
The Chern data in Table~\ref{tab:indecomposable-models}
are for the bundle representatives described below,
and the volumes are given by \eqref{eq:census-projective-volume}.
The two type names in each of the first and last rows are
accounted for below.
\begin{table}[!htbp]\centering\small
\begin{tabularx}{\linewidth}{@{}lXcrr@{}}
\toprule
Type & Model & \((d,c,z)\) & \(b_3(X)\) & \((-K_X)^4\)\\
\midrule
\(\mathrm P_2/\mathrm P_3\) & Complete symplectic flag variety
   & \((1,0,1)\) & \(0\) & \(384\)\\
\(\mathrm C_3\) & Null-correlation pullback over \(Q^3\)
   & \((2,0,2)\) & \(0\) & \(240\)\\
\(\mathrm D_3\) & Blowup of \(\PP^4\) along a projected Veronese surface
   & \((5,1,2)\) & \(0\) & \(272\)\\
\(\mathrm C_2/\mathrm C_6\) & Spinor-bundle projectivization over \(V_4\)
   & \((4,1,2)\) & \(4\) & \(192\)\\
\bottomrule
\end{tabularx}
\caption{The four indecomposable bundle families. The Chern data for the
complete symplectic flag variety use its bundle presentation over \(\PP^3\).}
\label{tab:indecomposable-models}
\end{table}

For \(V_4\) and \(V_5\) the bundles in the table are restrictions
or pullbacks of globally generated dual tautological bundles,
and \(c=1<i=2\). For the other two rows, one can use the
null-correlation bundle twisted by \(H\), which is a quotient
of the globally generated \(\Omega_{\PP^3}^1(2)\), or its
pullback. For these twists \(c=2<i\). These changes of twist
leave the projectivization unchanged. In each case the chosen
tautological class is nef and \eqref{eq:bundle-ampleness} applies.

Types \(\mathrm P_2\) and \(\mathrm P_3\) are the two projections
of the complete symplectic flag variety. Over \(\PP^3\) its
null-correlation bundle \(N\) is given by
\[
 0\longrightarrow\OO_{\PP^3}(-1)
 \longrightarrow\Omega_{\PP^3}^1(1)
 \longrightarrow N\longrightarrow0 .
\]
This gives \(c_1(N)=0\) and \(c_2(N)=H^2\). The nondegenerate
alternating forms defining the sequence are projectively
equivalent. A type \(\mathrm C_3\) bundle is the pullback of
\(N\) by a double cover \(Q^3\to\PP^3\) branched over a smooth
quadric. Fix \(N\), and write the covers as \(w^2=q(x)\) as
\(q\) varies over the connected open set of nondegenerate
quadratic forms. Pulling back \(N\) in this family and
projectivizing connects all these models. The cover pulls
back the ample generator to the ample generator, so
\(c_2=H^2=2\lambda\) on \(Q^3\).

For type \(\mathrm D_3\), realize \(V_5\) as a smooth linear
section of \(\operatorname{Gr}(2,5)\). The dual tautological
bundle has determinant \(\OO(H)\), and the zero locus of a
nonzero section on the Grassmannian is \(\operatorname{Gr}(2,4)\),
of Pl\"ucker degree two. Intersecting its class with four
hyperplane classes on \(\operatorname{Gr}(2,5)\) gives
\(\int_{V_5}Hc_2(E)=2\), as \(V_5\) has codimension three.
The smooth linear sections vary in a connected open set of
the parameter Grassmannian. The projectivization is also the
blowup of \(\PP^4\) along a projected Veronese surface
(Lemma~\ref{lem:census-veronese} and \cite[Proposition~4.8]{MOC}).

\subsection{The spinor-bundle presentations over \(V_4\)}\label{subsec:V4-presentations}

Let \(G=\operatorname{Gr}(2,4)\subset\PP(W)\) be the
Pl\"ucker quadric with equation \(q=0\), and let \(\mathcal U\)
be its dual tautological bundle. Type \(\mathrm C_6\) is the
restriction of \(\mathcal U\) to a smooth quadric section of
\(G\). Grassmannian duality exchanges the two positive spinor
bundles on \(G\). The determinant of \(\mathcal U\) is \(\OO_G(1)\),
and a nonzero section has zero locus a plane. Its class on a
quadric section has degree two, giving \((c,z)=(1,2)\).
The smooth quadric sections of \(G\) vary in a connected open
set, so their projectivizations give one family.

For type \(\mathrm C_2\), let \(Q^3\) be a smooth hyperplane
section of \(G\). The base \(B_0\) is a double cover of \(Q^3\)
branched along a smooth divisor of class \(2H\). The bundle on
\(B_0\) is the pullback of \(\mathcal U\) under projection to
\(Q^3\subset G\) \cite[Example~3.3(a)]{MOC}. To join this
presentation to type \(\mathrm C_6\), we deform the map to
\(G\) from a projection to a linear embedding.

Take homogeneous coordinates \([y:w]\) on \(\PP(V)\), where
\(V\) is six dimensional and \(y\) gives the coordinates of
the hyperplane containing \(Q^3\). Write
\[
 B_0=\{q(A_0x)=r(x)=0\}\subset\PP(V),\qquad
       r(y,w)=w^2-b(y).
\]
Here \(A_0:V\to W\) projects onto the five-dimensional
hyperplane, and \(b(y)=0\) gives the branch divisor on \(Q^3\).
The vertex \([0:1]\) lies outside \(B_0\) because
\(r(0,1)=1\). Choose an isomorphism \(A_1:V\to W\) and set
\(A_t=A_0+tA_1\). For general \(t\), \(A_t\) is invertible.
Keep \(r\) fixed and consider the complete intersections
\[
                         q(A_tx)=r(x)=0.
\]

The relative Jacobian has full rank along \(B_0\). Both the
rank-drop locus of this Jacobian and the incidence
\(A_tx=0\) are closed in the projective family and avoid
\(B_0\). By properness we can remove their images in the
parameter line. Over the resulting open neighbourhood of
\(0\), the family is smooth and projective and \([x]\mapsto[A_tx]\)
defines a morphism to \(G\). The pullback of \(\mathcal U\)
is a bundle on the total family. On each fibre it is globally
generated with determinant \(\OO(1)\), so its projectivization
is Fano by the criterion above.

At \(t=0\) we recover the pullback defining type \(\mathrm C_2\).
When \(A_t\) is invertible
the image is a smooth quadric section of \(G\), and we obtain
type \(\mathrm C_6\). The two presentations therefore give
one deformation family, with the Chern data computed on the
\(\mathrm C_6\) presentation.

\subsection{The plane blowups}

The blowup of a plane in \(\PP^4\) resolves projection from
that plane to \(\PP^1\). Over each projection direction, the
corresponding vector subspace is the sum of a fixed
three-dimensional space and the line in that direction. These
are the fibres of \(\OO^{\oplus3}\oplus\OO(-1)\) on \(\PP^1\).
The graph of the projection is therefore
\(\PP_{\PP^1}(\OO^{\oplus3}\oplus\OO(1))\) in the quotient
convention. With base class \(u\) and tautological class \(v\),
the anticanonical class is \(4v+u\), ample and primitive.
The relations \(u^2=0\), \(v^4=uv^3\) and \(\int_X uv^3=1\)
give \((-K_X)^4=512\), and the bundle formula gives \(b_3=0\).
All choices of the plane are projectively equivalent.

In Picard number three the models from \cite[Table~2]{Secci} are
\[
 X_a=\operatorname{Bl}_{\PP^2}
      \PP_{\PP^3}(\OO\oplus\OO(a)),\qquad a=0,2,3.
\]
The plane is in the section of the quotient onto \(\OO(a)\).
For each \(a\), automorphisms of the base lift to the split
bundle and carry any such plane to any other. In the notation
of Appendix~\ref{app:ring-checks}, the blowup formula for the
canonical divisor gives \(-K_{X_a}=2\xi+(4-a)h-e=4h+u+v\).
Using the relations there and \(\int_{X_a}h^3u=\int_{X_a}h^3v=1\)
gives the volumes \(431,489,605\), respectively.

For the bundles of rank two over \(B\) one has
\(b_2(X)=1+b_2(B)\) and \(b_4(X)=b_2(B)+b_4(B)\), so \(b_4=b_2=2\). The plane
blowups add one to both Betti numbers, since the centre has
codimension two and \(b_0(\PP^2)=b_2(\PP^2)=1\). Thus every
model satisfies \(b_4=b_2\). The count in
Theorem~\ref{thm:census} uses the pairwise separation of these
entries in Proposition~\ref{prop:model-separation}.

\section{Integral cohomology calculations}\label{app:ring-checks}

The recognition argument uses integral bases of the divisor
and middle cohomology lattices. We give the base rings and the
products needed to compute in these lattices.

\subsection{Cohomology of the threefold bases}\label{subsec:base-cohomology}

Let \(B\) be a smooth complex Fano threefold of Picard number one,
with ample generator \(H\). The exponential sequence and Fano
vanishing identify \(H^2(B,\Z)=\Pic(B)=\Z H\). Both \(H^3(B,\Z)\)
and \(H_2(B,\Z)\) are torsion-free by
\cite[Lemma~A.12]{KuznetsovShinder}. Poincar\'e duality gives
\(H^4(B,\Z)\simeq\Z\), and we choose its generator \(\lambda\)
by \(\int_B H\lambda=1\). Simple connectedness gives
\(H^1(B,\Z)=H^5(B,\Z)=0\).

With \(d=\int_B H^3\), one has \(H^2=d\lambda\) and
\(H\lambda=[\mathrm{pt}]\). The product of \(x,y\in H^3(B,\Z)\) is
\(\langle x,y\rangle[\mathrm{pt}]\), where
\(\langle-,-\rangle\) is the alternating unimodular intersection
pairing. Products of odd classes with positive-degree even
classes vanish since \(H^5(B,\Z)=0\) and \(\dim_\R B=6\). This specifies the integral base ring
up to isomorphism, since the pairing has an integral symplectic
basis and is determined by its rank.

For \(X=\PP_B(E)\) in the quotient convention with \(E\) of
rank two, write \(c_1(E)=cH\), \(c_2(E)=z\lambda\) and
\(\xi=c_1(\OO_X(1))\). Suppressing pullbacks, the full ring is
\[
             H^*(X,\Z)=H^*(B,\Z)[\xi]/(\xi^2-cH\xi+z\lambda).
\]
It is torsion-free and additively free over \(H^*(B,\Z)\) on
\(1,\xi\). In particular all degree-five classes are of the
form \(\xi y\) for \(y\in H^3(B,\Z)\), and
\(x(\xi y)=\langle x,y\rangle\,\xi[\mathrm{pt}]\).

In Appendix~\ref{app:models}, only the degrees \(1,2,4\) occur in
more than one threefold family. Table~\ref{tab:base-cohomology-degrees}
shows that the pair \((d,b_3(B))\) distinguishes all seventeen
bases up to deformation.

\begin{table}[!htbp]\centering\small
\begin{tabular}{@{}cl@{}}
\toprule
\(d\) & \((B,b_3(B))\)\\
\midrule
\(1\) & \((\PP^3,0),\ (V_1,42)\)\\
\(2\) & \((Q^3,0),\ (V_2,20),\ (F_2,104)\)\\
\(4\) & \((V_4,4),\ (F_3,60)\)\\
\bottomrule
\end{tabular}
\caption{Threefold bases of the same degree.}
\label{tab:base-cohomology-degrees}
\end{table}

\subsection{Integral bases for the blowups}\label{subsec:blowup-cohomology}

For \(\operatorname{Bl}_{\PP^2}\PP^4\), let \(u,v\) be the
base and tautological classes in the bundle presentation
over \(\PP^1\) from Appendix~\ref{app:models}. The full ring is
\(\Z[u,v]/(u^2,v^4-uv^3)\), with \(\int_X uv^3=1\).

For \(X_a=\operatorname{Bl}_{\Pi}
\PP_{\PP^3}(\OO\oplus\OO(a))\), the centre \(\Pi\) is a linear
plane in the section of the quotient onto \(\OO(a)\).
Write \(h,\xi\) for the pullbacks of the hyperplane and
tautological classes, and \(e\) for the exceptional divisor.
The integral blowup formula adds \(H^{*-2}(\Pi,\Z)\) to the
cohomology of the source. If \(j\) is the exceptional divisor
inclusion and \(p\) its projection to \(\Pi\), the new
generators in degrees two and four are \(j_*1=e\) and
\(j_*p^*(h|_\Pi)=he\), since \(h|_\Pi\) is the primitive
hyperplane class of \(\Pi\). Thus the bases in these degrees
are \(h,\xi,e\) and \(h^2,h\xi,he\).

Let \(u\) and \(v\) be the classes of the proper transforms of
the sections of the quotients onto \(\OO\) and \(\OO(a)\),
respectively. The two sections in the source are the zero
divisors of the maps from the other summand to the
tautological line bundle. Their classes there are \(\xi-ah\)
and \(\xi\). The centre lies on the second with multiplicity one,
so \(u=\xi-ah\) and \(v=\xi-e\). The changes of basis to
\(h,u,v\) and \(h^2,hu,hv\) have determinant \(\pm1\).

The sections remain disjoint, giving \(uv=0\). The restriction
of \(u\) to the first section is \(-ah\), since its tautological
quotient is trivial. The second proper transform is still
\(\PP^3\) because the centre is a Cartier divisor on that
section. The class \(\xi\) has restriction \(ah\) there and
the exceptional divisor cuts out the plane \(h\). Thus \(v\)
restricts to \((a-1)h\). The self-intersection formula for
these divisors gives
\[
                         u^2=-ahu,\qquad v^2=(a-1)hv .
\]
These are the products used for multiplication by a divisor
in Section~\ref{sec:rings}.

\section*{Acknowledgments}
The author used ChatGPT and Claude to explore proof strategies, review
arguments, and develop and revise the manuscript. The author is responsible
for its mathematical claims and final text.


\medskip
{\small\noindent\textsc{Nuno Filipe Cardoso}\par}
\noindent\textit{Email address.}\ \href{mailto:nuno.cardoso@gmail.com}{\nolinkurl{nuno.cardoso@gmail.com}}
\end{document}